\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=2.7cm,right=2.7cm,top=2.9cm,bottom=2.9cm]{geometry}
\usepackage{booktabs,graphicx,enumitem,verbatim}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Gradient regularity for the p-Laplace equation}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}

\def\eqn#1$$#2$${\begin{equation}\label#1#2\end{equation}}
\def\rif#1{(\ref{#1})}
\def\trif#1{\textnormal{(\ref{#1})}}
\def\mint{\mathop{\int\hskip -1,05em -\, \!\!\!}\nolimits}
\newcommand{\snr}[1]{\lvert #1\rvert}
\newcommand{\nr}[1]{\lVert #1\rVert}
\newcommand{\dx}{\,{\rm d}x}
\newcommand{\dy}{\,{\rm d}y}
\newcommand{\dz}{\,{\rm d}z}
\newcommand{\ds}{\,{\rm d}s}
\newcommand{\dth}{\,{\rm d}\theta}
\newcommand{\dR}{\,{\rm d}R}

\newcommand{\eps}{\varepsilon}
\newcommand{\ro}{\varrho}
\newcommand{\er}{\mathbb{R}}
\newcommand{\ern}{\mathbb{R}^n}
\newcommand{\erN}{\mathbb{R}^N}
\newcommand{\loc}{\operatorname{loc}}
\newcommand{\divo}{\operatorname{div}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\osc}{\operatorname*{osc}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\ti}[1]{\tilde{#1}}
\newcommand{\Id}{\mathbb{I}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cV}{\mathcal{V}}

\newcommand{\fa}{\mathfrak{a}}
\newcommand{\bV}{\mathbb{V}}
\newcommand{\bP}{\mathbb{P}}
\newcommand{\bL}{\mathbb{L}}
\newcommand{\bC}{\mathbb{C}}
\newcommand{\tx}{\mathtt{x}}
\newcommand{\tv}{\mathtt{v}}
\newcommand{\trr}{\mathtt{r}}
\newcommand{\tb}{\mathtt{b}}
\newcommand{\thh}{\mathtt{h}}
\newcommand{\tl}{\mathtt{l}}
\newcommand{\tL}{\mathtt{L}}
\newcommand{\tA}{\mathtt{A}}
\newcommand{\tB}{\mathtt{B}}
\newcommand{\tC}{\mathtt{C}}
\newcommand{\tD}{\mathtt{D}}
\newcommand{\tE}{\mathtt{E}}
\newcommand{\tF}{\mathtt{F}}
\newcommand{\tG}{\mathtt{G}}
\newcommand{\tH}{\mathtt{H}}
\newcommand{\tI}{\mathtt{I}}
\newcommand{\pg}{\mathtt{g}}
\newcommand{\pq}{\mathtt{q}}
\newcommand{\pt}{\mathtt{t}}
\newcommand{\pv}{\mathtt{v}}
\newcommand{\pa}{\mathtt{a}}
\newcommand{\pw}{\mathtt{w}}
\newcommand{\pp}{\mathtt{p}}
\newcommand{\ab}{\mathsf{b}}
\newcommand{\ar}{\mathsf{r}}
\newcommand{\al}{\mathsf{l}}
\newcommand{\sg}{\varsigma}

\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\medintinrigo}{-\kern -,315cm\int}

\allowdisplaybreaks[1]
\begin{document}

\title[The $C^{p'}$-conjecture]{The $C^{p'}$-conjecture}


\date{December 13, 2026}
\subjclass[2020]{35J92, 35B65, 35J70}
\keywords{$p$-Laplacean, $C^{p'}$-regularity conjecture, optimal gradient regularity, Liouville theorems, computer-assisted proofs}

\begin{abstract}
A proposed AI-generated, computer-assisted proof of the $C^{p'}$-conjecture.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{intro}
The aim of this paper is to settle the so-called $C^{p'}$-regularity conjecture, in every dimension $n\geq 2$. This is concerned with the optimal regularity of weak solutions $w\in W^{1,p}_{\loc}(\Omega)$ to the $p$-Poisson equation
\eqn{pp}
$$
-\divo\, (\snr{Dw}^{p-2}Dw)=f\qquad \mbox{in} \ \Omega\subset \ern
$$
in the degenerate case $p>2$, when the right-hand side $f$ is merely bounded; here, as in the rest of the paper, $\Omega$ denotes an open subset. The origin of the problem is easily explained. In one variable, integrating \rif{pp} on intervals yields that $\snr{w'}^{p-2}w'$ is Lipschitz continuous, and, since the inverse of $z\mapsto \snr{z}^{p-2}z$ is H\"older continuous with exponent $1/(p-1)$, so is $w'$. This cannot be improved, not even in several variables. Indeed, with $p':=p/(p-1)$ denoting the conjugate exponent of $p$, the function
\eqn{model}
$$
w(x):=\frac{\snr{x_1}^{p'}}{p'}\qquad \mbox{satisfies}\qquad \snr{Dw}^{p-2}Dw=x_1e_1\,,
$$
so that \rif{pp} holds with $f\equiv -1$, while $Dw$ is not H\"older continuous with any exponent larger than $1/(p-1)=p'-1$ in any neighbourhood of the origin. In more than one variable equation \rif{pp} only prescribes the divergence of the flux $\snr{Dw}^{p-2}Dw$, and the elementary argument above breaks down. That the same regularity nevertheless holds, i.e.,
$$
f\in L^{\infty}_{\loc}(\Omega)\ \Longrightarrow \ w\in C^{1,\frac{1}{p-1}}_{\loc}(\Omega)\equiv C^{p'}_{\loc}(\Omega)\,,
$$
is a longstanding open problem, known as the $C^{p'}$-regularity conjecture \cite{ATU1, ATU2, LiLi}. Up to now, this was known to hold in the plane \cite{ATU1} and, in higher dimensions, when $p$ is sufficiently close to $2$ \cite{LL}, or sufficiently large \cite{MWZ1}, in both cases depending on $n$; see Section \ref{backsec} below for a more complete account. Our first main result is
\begin{theorem}\label{t.1}
Let $w\in W^{1,p}_{\loc}(\Omega)$ be a weak solution to \trif{pp}, with $2<p<\infty$ and $f\in L^{\infty}_{\loc}(\Omega)$. Then $Dw$ is locally H\"older continuous in $\Omega$ with exponent $1/(p-1)$, that is, $w\in C^{p'}_{\loc}(\Omega)$. Moreover, the estimate
\eqn{mainest1}
$$
\ro^{\frac{1}{p-1}}[Dw]_{0,\frac{1}{p-1};B_{\ro}}\leq c\left(\mint_{B_{2\ro}}\snr{Dw-(Dw)_{B_{2\ro}}}^{p}\dx\right)^{1/p}+c\,\ro^{\frac{1}{p-1}}\nr{f}_{L^{\infty}(B_{2\ro})}^{\frac{1}{p-1}}
$$
holds whenever $B_{2\ro}\Subset \Omega$ is a ball, where $c\equiv c(n,p)$. The exponent $1/(p-1)$ is optimal.
\end{theorem}
Optimality follows from \rif{model}, and it already occurs for constant right-hand sides. Note that the first term in the right-hand side of \rif{mainest1} features the oscillations of the gradient rather than its size, as it is natural to expect, since affine functions are $p$-harmonic. As first realised in \cite{ATU1, ATU2}, the validity of Theorem \ref{t.1} is tightly linked to a gap phenomenon for solutions $u \in W^{1,p}_{\loc}(\Omega)$ to the homogeneous equation
\eqn{ph}
$$
-\divo\, (\snr{Du}^{p-2}Du)=0\qquad \mbox{in} \ \Omega\,,
$$
that is, for $p$-harmonic functions. The point is the following. When replacing a solution $w$ to \rif{pp} on a ball $B_{r}$ by the $p$-harmonic function $h$ sharing the same boundary values, the error made on the gradients, when measured in $L^p$-average, is of order $(r\nr{f}_{L^\infty})^{1/(p-1)}$. This is exactly the order of magnitude of the oscillations of $Dw$ predicted by the conjecture, and it leaves no room to sum up the errors along a sequence of shrinking balls, unless the gradient of $h$ oscillates \emph{strictly} less. In other words, one needs to know that gradients of $p$-harmonic functions are H\"older continuous with some exponent larger than $1/(p-1)$. This is known to be the case in two dimensions, by the classical work of Iwaniec \& Manfredi \cite{IM}, but in higher dimensions the optimal exponent is unknown, and the existence of such a gap has been the real obstruction to the conjecture ever since. Our second main result closes this gap, and it is actually the core of the paper.
\begin{theorem}\label{t.2}
Let $u\in W^{1,p}_{\loc}(\Omega)$ be a weak solution to \trif{ph}, with $2<p<\infty$. There exists an absolute constant $c_0\in (0,1)$, in particular independent of $n$ and $p$, such that, with
\eqn{sigp}
$$
\sigma_p:=\frac{1+c_0\min\{p-2,1\}}{p-1}\,,
$$
it holds that $Du \in C^{0,\sigma_p}_{\loc}(\Omega;\ern)$, and the estimate
\eqn{mainest2}
$$
\ro^{\sigma_p}[Du]_{0,\sigma_p;B_{\ro}}\leq c\left(\mint_{B_{2\ro}}\snr{Du}^{p}\dx\right)^{1/p}
$$
holds whenever $B_{2\ro}\Subset \Omega$ is a ball, where $c\equiv c(n,p)$. One can take $c_0=2^{-30}$. Moreover, when $2<p\leq 239/100$, estimate \trif{mainest2} holds with $\sigma_p$ replaced by some exponent $\sigma\equiv \sigma(n,p)$ such that
\eqn{beta}
$$
1>\sigma>\beta(p-2)\,,\qquad \beta(t):=1-t\min\left\{\frac{7193}{10000}\,,\ \frac{\sqrt{5}-1}{2}+\frac{6}{5}\,t^2\right\}\,.
$$
\end{theorem}
A few remarks are in order. The exponent in \rif{sigp} is larger than $1/(p-1)$ for every $p>2$, and the relative gain $c_0\min\{p-2,1\}$ over the critical exponent is uniform with respect to the dimension. For $p=2$ estimate \rif{mainest2} obviously holds with $\sigma_2=1$, by harmonicity; the strict gain, and the consequences for the flux described below, are instead specific to the case $p>2$. We make no claim of optimality as far as \rif{sigp} is concerned. The value $c_0=2^{-30}$ comes from a verification made at a single, prescribed exponent (see Appendix \ref{appJ}); for $p$ close to $2$ the lower bound in \rif{beta} is much better, since $(p-1)\beta(p-2)-1\geq 173\cdot 10^{-6}(p-2)$ holds in the whole range $2<p\leq 239/100$, with $\beta(t)= 1-(\sqrt{5}-1)t/2+\texttt{o}(t)$ as $t\to 0$. Finally, the constant $c$ appearing in \rif{mainest2} is obtained via compactness arguments and we have no control on its dependence on $n$ and $p$.

Theorem \ref{t.2} has immediate consequences on the regularity of the flux of $p$-harmonic functions, that is, of the vector field $\snr{Du}^{p-2}Du$. This is the natural object in the theory, as it is the divergence free one; see for instance \cite{AKM, BDW, BCDKS, CM3, DKM} for related results in the nonhomogeneous case. If $x_0$ is a critical point of $u$, i.e., $Du(x_0)=0$, then \rif{mainest2} gives
$$
\snr{Du(x)}^{p-1}\leq c\snr{x-x_0}^{1+c_0\min\{p-2,1\}}
$$
for $x$ close to $x_0$, so that the flux is differentiable at $x_0$ and its derivative vanishes there. The same estimate tells on which scale the gradient stays away from zero around a noncritical point $x$: up to normalization, this is $\snr{Du(x)}^{1/\sigma_p}$. Matching the two pieces of information leads to
\begin{corollary}\label{c.1}
Let $u\in W^{1,p}_{\loc}(\Omega)$ be a weak solution to \trif{ph}, with $2<p<\infty$, and let $c_0$ be the constant appearing in Theorem \ref{t.2}. With
$$
\cA:=\snr{Du}^{p-2}Du\qquad \mbox{and}\qquad \theta_p:=c_0\min\{p-2,1\}\,,
$$
it holds that $\cA\in C^{1,\theta_p}_{\loc}(\Omega;\ern)$ and $D\cA=0$ on $\{Du=0\}$. Moreover, the estimate
\eqn{fluxest}
$$
\ro\nr{D\cA}_{L^{\infty}(B_{\ro})}+\ro^{1+\theta_p}[D\cA]_{0,\theta_p;B_{\ro}}\leq c\left(\mint_{B_{2\ro}}\snr{Du}^{p}\dx\right)^{\frac{p-1}{p}}
$$
holds whenever $B_{2\ro}\Subset \Omega$ is a ball, where $c\equiv c(n,p)$.
\end{corollary}
In particular, the flux of a $p$-harmonic function is locally Lipschitz continuous, in every dimension. While this would already follow from a homogeneous estimate at the critical exponent $1/(p-1)$, it is the strict gap in Theorem \ref{t.2} that makes $D\cA$ continuous, and vanishing, across the critical set. Estimate \rif{fluxest} is stable under the usual elliptic regularization of \rif{ph}, see Section \ref{unisec}. Another consequence of Theorem \ref{t.2} is the following Liouville type theorem. As for its last assertion, the restriction $p>2$ is necessary: when $p=2$ quadratic harmonic polynomials have growth of order $p'=2$.
\begin{corollary}\label{c.2}
Let $u\in W^{1,p}_{\loc}(\ern)$ be a weak solution to \trif{ph} in $\ern$, with $2<p<\infty$, such that
$$
\sup_{B_{R}(0)}\snr{u}=\textnormal{\texttt{o}}(R^{1+\sigma_p})\qquad \mbox{as} \ R\to \infty\,,
$$
where $\sigma_p$ is defined in \trif{sigp}. Then $u$ is affine. In particular, entire $p$-harmonic functions such that $\snr{u(x)}\leq c(1+\snr{x}^{p'})$ are affine.
\end{corollary}
The proofs of Theorems \ref{t.1}-\ref{t.2} are computer-assisted. More precisely, Theorem \ref{t.1} follows from Theorem \ref{t.2} via arguments that are by now standard in this setting, while the proof of Theorem \ref{t.2} is reduced, via three different arguments covering three different ranges of $p$, to the verification of a finite number of explicit inequalities. In the first range these are sign conditions on the coefficients of seven polynomials, that can be checked in exact arithmetic. In the remaining two ranges they are positivity conditions for matrices depending on four parameters, that we verify on closed parameter sets via rigorous numerics. The situation is summarized in the following table; we refer to Sections \ref{tecsec} and \ref{compsec} below for a description of the arguments.
\begin{center}
\small
\begin{tabular*}{.9\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Range of $p$ & Liouville argument & Finite verification\\
\midrule
$2<p\le 2.39$ & Gaussian averages & Seven polynomial tests\\
$2.39\le p\le 9$ & Two-point function, Euclidean distance & Twelve interpolation intervals\\
$9\le p<\infty$ & Two-point function, adapted distance & Three profiles on two charts\\
\bottomrule
\end{tabular*}
\end{center}

\subsection{Background and related results}\label{backsec}
The regularity theory of $p$-harmonic functions is a classical chapter of nonlinear analysis. That gradients of solutions to \rif{ph} are locally H\"older continuous, for some exponent depending on $n$ and $p$, goes back to the fundamental work of Ural'tseva \cite{Ur} and Uhlenbeck \cite{Uh} for $p\geq 2$, the latter in the vectorial case, of Evans \cite{Ev}, who gave a new proof for $p\geq 2$, and of Lewis \cite{Le3}, DiBenedetto \cite{DiB} and Tolksdorf \cite{To2}, who also covered the singular case $1<p<2$ and more general equations; see also \cite{Lie, Ma1} and the notes \cite{Lin}. In general, this is the best possible type of regularity, since $p$-harmonic functions need not be of class $C^2$ around their critical points when $p>2$ \cite{IM}. What is the best exponent is instead a delicate issue. The answer is known in the plane, by the celebrated work of Iwaniec \& Manfredi \cite{IM}, who proved that gradients of planar $p$-harmonic functions are locally H\"older continuous with exponent
\eqn{IMexp}
$$
\frac16\left(\frac{p}{p-1}+\sqrt{1+\frac{14}{p-1}+\frac{1}{(p-1)^2}}\right)
$$
and that this is optimal. The exponent in \rif{IMexp} is larger than $1/(p-1)$ whenever $p>2$. The proof in \cite{IM} rests on the quasiregularity of the complex gradient and on the hodograph transform, and it is therefore confined to two dimensions; quantitative versions, based on the estimates of Baernstein \& Kovalev \cite{BK}, are in \cite{ATU1}, uniform estimates for every exponent smaller than the one in \rif{IMexp} have been recently obtained in \cite{STU}, and higher order estimates, in the singular range $1<p<2$, are in \cite{MSTU}. In higher dimensions very little is known on the optimal exponent, the available information essentially coming from explicit, homogeneous solutions; see \cite{KS} and, for the vectorial case, \cite{BBDS}.

As for the nonhomogeneous equation \rif{pp}, gradient H\"older continuity for some exponent holds when $f\in L^{q}$ and $q>n$ \cite{DiB, Lie, To2}, while sharp conditions on $f$ for the boundedness and the continuity of the gradient, of Lorentz or potential theoretic type, have been found in \cite{CM1, DuM2, KM3}; see \cite{KM4} for an overview. The case of bounded $f$ is a borderline one as far as quantified regularity is concerned, and the conjecture that solutions are of class $C^{p'}$ has been around for a long time; see \cite{ART, ATU1, ATU2, LiLi}. In the plane, almost optimal results were obtained by Lindgren \& Lindqvist \cite{LiLi}, and the conjecture was eventually proved by Ara\'ujo, Teixeira \& Urbano \cite{ATU1}, who exploited the gap between \rif{IMexp} and $1/(p-1)$ in a quantitative way, via \cite{BK}; see also \cite{dS} for a different proof, based on a priori estimates. The same authors clarified in \cite{ATU2} the role of the homogeneous estimate in higher dimensions, and treated a few special situations. The expected growth of solutions at critical points was obtained earlier in \cite{Te2}, see also \cite{Te3}; the analogous issue for equations in nondivergence form is treated in \cite{ART}, and the evolutionary case in \cite{LLYZ}. Further partial results are in \cite{AZ, GuMo, MRS, PRS}, where solutions are for instance considered in a regime close to the uniformly elliptic one.

The last months have witnessed a burst of activity on the subject. Lee \& Lee \cite{LL} proved the conjecture in every fixed dimension, provided $p>2$ is sufficiently close to $2$, and determined the first-order behaviour of the optimal exponent for $p$-harmonic functions as $p\to 2$. Oh \cite{Oh2} then showed that, again for $p>2$ sufficiently close to $2$ depending on the dimension, the planar exponent \rif{IMexp} is the optimal one in every dimension, with consequences on a conjecture of Balci, Diening \& Weimar \cite{BDW} concerning the so-called natural gradient $\snr{Du}^{(p-2)/2}Du$, see also \cite{KS} for the case $p<2$; the case of axially symmetric solutions is treated in \cite{Oh1}. At the other end of the range, Ma, Wang \& Zhu \cite{MWZ1} proved that, for $n\geq 3$ and every $B>0$, entire $p$-harmonic functions with growth of order $1+B/(p-1)$ are affine, provided $p$ is large enough in terms of $n$ and $B$; this implies the conjecture for $p\geq p_0(n)$. In \cite{MWZ2} they also show that the conjecture is in fact equivalent to the existence of the strict gap discussed above, and that the set of exponents $p$ for which it holds is open. Here we follow a different path and look for a single lower bound on the gap that works in the whole range $2<p<\infty$ and in all dimensions at once.

Finally, the regularity of the flux, and more in general of nonlinear expressions of the gradient that are natural for the equation, is a classical theme, that starts with the nonlinear Calder\'on-Zygmund theory of Iwaniec \cite{Iw}. For equations with right-hand side in divergence form, limiting estimates in BMO and pointwise estimates for the flux are due to Diening, Kaplick\'y \& Schwarzacher \cite{DKS} and to Breit, Cianchi, Diening, Kuusi \& Schwarzacher \cite{BCDKS}, respectively, while the differentiability of the flux in terms of $f$ is studied in \cite{AKM, CM3, DKM, GuMo}. Balci, Diening \& Weimar \cite{BDW} proved higher order Calder\'on-Zygmund estimates, transferring Besov and Triebel-Lizorkin regularity of any order $s\in (0,1)$ from the datum to the flux, in the plane and for $p\geq 2$; in higher dimensions, and for systems, a smallness restriction on $s$ is needed. The threshold is dictated by the decay properties of the flux of $p$-harmonic functions; in the plane this is of class $C^1$ when $p\geq 2$, as a consequence of \cite{IM}, see also \cite{MSTU} for uniform higher order estimates. Second-order regularity of $p$-harmonic functions for $p$ close to $2$ goes back to \cite{MW}, and has been recently revisited in \cite{DPZZ, Sar}. In this respect, Corollary \ref{c.1} adds the information that, in every dimension, the derivatives of the flux of $p$-harmonic functions are H\"older continuous, including across the critical set, where the equation degenerates.

\subsection{Techniques}\label{tecsec}
The starting point is a Liouville problem. We fix $\gamma\in (0,1)$ and consider $p$-harmonic functions $U$ defined on the whole $\erN$, such that $DU$ is globally $\gamma$-H\"older continuous; the question is whether all such functions are affine. A blow-up argument (Proposition \ref{p.1} below) shows that such a rigidity property at the exponent $\gamma$ self-improves to interior estimates of the type in \rif{mainest2}, with an exponent which is strictly larger than $\gamma$. Two features of this reduction are worth pointing out. First, the Liouville theorem is used in $n+1$ variables in order to get estimates in $n$ variables: this allows to work with smooth, nondegenerate solutions before passing to the limit, at the expense of one more independent variable. Second, the slope of the blown-up solutions is not assumed to stay bounded; when it does not, we subtract an affine function and end up with a linear equation with constant coefficients. In order to prove Theorem \ref{t.2} we are therefore left to prove rigidity for some $\gamma>1/(p-1)$, in every dimension. We do this via two different arguments.

\emph{Gaussian averages, $2<p\leq 239/100$}. Here we actually prove rigidity under a growth condition on $DU$ only, with exponent $\beta(p-2)$ as in \rif{beta}. Away from the critical set, equation \rif{ph} reads as
$$
\Delta U=-(p-2)D^2U[e,e]\,,\qquad e:=\frac{DU}{\snr{DU}}\,.
$$
We consider the dilations $y \mapsto e^{-s}U(e^{s}y)$, we take averages in $y$ with respect to the Gaussian measure, and we integrate over the logarithmic scales $s$ against suitable weights. The last integration allows to retain the growth rate of the solution without assuming that any of its rescalings is homogeneous, the role of the homogeneity exponent being played by an abscissa of convergence. Expanding in Hermite polynomials, a first, direct estimate shows that the whole difficulty is concentrated on the component of degree two. At that degree the trivial bound $\snr{D^2U[e,e]}\leq \snr{D^2U}$ loses too much, and the information that $e$ is the direction of the gradient must be exploited. We do this by testing with a symmetric matrix field which is itself a Hessian, so that its derivative is symmetric in all three indices; a further improvement comes from parity. Eventually, everything reduces to the positivity of seven explicit polynomials, that can be checked by inspecting the signs of their coefficients. The whole argument takes place at the level of the spectral decomposition of the Ornstein-Uhlenbeck operator \cite{Bo}.

\emph{A two-point function, $p\geq 239/100$}. Here we compare the directions of the gradient at two different points $x_+, x_-$, by maximizing a quantity of the type
$$
\log\left(\snr{DU(x_+)}\snr{DU(x_-)}\right)+L\left(\frac{DU(x_+)}{\snr{DU(x_+)}},\frac{DU(x_-)}{\snr{DU(x_-)}},\frac{x_+-x_-}{\snr{x_+-x_-}}\right)-2\gamma\log\snr{x_+-x_-}\,,
$$
where $L$ is a function at our disposal. Maximum principles for functions of two points have a long history, that goes back to Kruzhkov \cite{Kru}, and their probabilistic counterpart is the coupling of diffusions \cite{LR}; see \cite{LP} for coupling arguments in connection with the $p$-Laplacean. Doubling of variables also appears in \cite{MWZ1}. At a maximum point we move the two points along random displacements. Equation \rif{ph} prescribes the covariance of the displacement at each point, if all the third derivatives of $U$ are to cancel in the second variation, but it leaves us free to correlate the two displacements. We take the same displacement at both points in the directions that are orthogonal to the space spanned by the two gradients and by the line joining the two points. The remaining freedom is a matrix of order three, regardless of the dimension, and it is chosen \emph{after} taking the maximum, so that no derivative of the correlation enters the argument. This is the reason why the final gain does not depend on the dimension. For large $p$ the displacement in the direction of the gradient is of order $\sqrt{p-1}$, and the Euclidean distance between the two points must be replaced by an anisotropic one, adapted to the two gradient directions. In both cases, the outcome is that the second variation is positive, and this contradicts maximality, provided three explicit matrices, depending on four real parameters, are positive definite for a suitable choice of the correlation.

\subsection{The computer-assisted part}\label{compsec} The function $L$ appearing in the two-point argument is given by an explicit profile, whose coefficients have been found numerically and are listed in Appendix \ref{appB}. What must then be proved is a family of strict inequalities on closed sets of four parameters; in particular, at any given point the \emph{same} correlation must work in two distinct quadratic forms. Sections \ref{bousec} and \ref{larsec} specify the forms, and Section \ref{versec} describes the verification, which is carried out by subdividing the parameter sets in boxes, by enclosing all the relevant quantities via Taylor models with rigorous remainders, and by certifying positivity at the vertices; for an overview of computer-assisted proofs in the analysis of partial differential equations we refer to \cite{GS}. The programs contained in the accompanying supplement are part of the proof. In the appendices we give the data, the correspondence between the forms and the variables of the programs, and the bounds for the arithmetic errors. Appendix \ref{appH} contains a second verification of the final matrix inequalities based on integer arithmetic, and in Appendix \ref{appJ} the second variations and their enclosures are recomputed, by an independent implementation, at a larger exponent; this is where the value $c_0=2^{-30}$ comes from.

\subsection{Organization of the paper} Section \ref{presec} contains notation and preliminary material. In Section \ref{blosec} we reduce interior estimates to Liouville theorems. Section \ref{gausec} is devoted to the Gaussian argument. The two-point argument is developed in Sections \ref{twosec}-\ref{larsec}, and the related verifications are in Section \ref{versec}. Theorem \ref{t.2} and Corollaries \ref{c.1}-\ref{c.2} are finally proved in Section \ref{homsec}, while Section \ref{forsec} contains the proof of Theorem \ref{t.1}. Appendices \ref{appA}-\ref{appJ} contain the data and the details concerning the computer-assisted part.

\section{Preliminaries}\label{presec}
\subsection{Notation}\label{notsec}
In the following we denote by $c$ a general constant larger than one. Different occurrences from line to line will be still denoted by $c$, while special occurrences will be denoted by $c_*, \ti c$ or the like. Relevant dependencies on parameters will be emphasized by putting them in parentheses; for instance, $c\equiv c(n,p)$ means that $c$ depends on $n$ and $p$. We denote by $B_{r}(x_0):=\{x\in \ern\colon \snr{x-x_0}<r\}$ the open ball with centre $x_0$ and radius $r>0$; we omit denoting the centre when it is clear from the context, i.e., $B_r\equiv B_r(x_0)$, and this especially happens when several balls in the same context share the same centre. The same notation is used for balls in different Euclidean spaces. With $\mathcal B\subset \ern$ being a measurable subset with bounded positive measure $0<\snr{\mathcal B}<\infty$, and with $g\colon \mathcal B\to \er^k$, $k\geq 1$, being an integrable map, we denote by
$$
(g)_{\mathcal B}\equiv \mint_{\mathcal B}g(x)\dx:=\frac{1}{\snr{\mathcal B}}\int_{\mathcal B}g(x)\dx
$$
its integral average. Moreover, with $\sigma \in (0,1]$, we set
$$
[g]_{0,\sigma;\mathcal B}:=\sup_{x,y\in \mathcal B,\, x\not=y}\frac{\snr{g(x)-g(y)}}{\snr{x-y}^{\sigma}}\qquad \mbox{and}\qquad \osc_{\mathcal B}\, g:=\sup_{x,y\in \mathcal B}\snr{g(x)-g(y)}\,.
$$
Whenever $B\subset \ern$ is a ball and $w\in W^{1,p}(B)$, the excess functional is defined by
\eqn{defexc}
$$
\cE(w;B):=\left(\mint_{B}\snr{Dw-(Dw)_{B}}^p\dx\right)^{1/p}
$$
and, as usual, it turns out that
\eqn{excmin}
$$
\cE(w;B)\leq 2\left(\mint_{B}\snr{Dw-z}^p\dx\right)^{1/p}\qquad \mbox{holds for every $z\in \ern$}\,.
$$
As for vectors and matrices, $a\cdot b$ denotes the scalar product of $a,b \in \er^k$, while $a\otimes b$ is their tensor product and $a\odot b:=a\otimes b+b\otimes a$. Unless otherwise stated, the norm $\snr{X}$ of a matrix (or of a higher order tensor) $X$ is the Euclidean one, and $X:Y$ denotes the corresponding scalar product; $\Id$ is the identity matrix, in any dimension, and, when $e$ is a unit vector, $P_e:=\Id-e\otimes e$ denotes the orthogonal projection onto the hyperplane orthogonal to $e$. Finally, $X\succ 0$ means that the symmetric matrix $X$ is positive definite, and $X\succeq Y$ that $X-Y$ is positive semidefinite. Throughout the paper $p>2$, and the results of this section hold in any dimension $n\geq 2$: they will be used both in $\ern$ and in $\erN$, with $N=n+1$.

\subsection{The vector field $A(\cdot)$ and weak solutions} We set
\eqn{defA}
$$
A(z):=\snr{z}^{p-2}z\qquad \mbox{for every $z\in \ern$}\,.
$$
Since $p>2$, this is a $C^1$-regular vector field, with
\eqn{ellA}
$$
\partial A(z)=\snr{z}^{p-2}\left(\Id+(p-2)\frac{z\otimes z}{\snr{z}^2}\right)\ \ \mbox{for $z\not=0$}\,,\quad \snr{z}^{p-2}\snr{\xi}^2\leq \partial A(z)\xi\cdot \xi \leq (p-1)\snr{z}^{p-2}\snr{\xi}^2\,,
$$
for every $\xi\in \ern$, and $\partial A(0)=0$. Note that $\partial A(\cdot)$ is positively homogeneous of degree $p-2$ and smooth outside the origin. A function $w\in W^{1,p}_{\loc}(\Omega)$ is a weak solution to \rif{pp} with $f\in L^{\infty}_{\loc}(\Omega)$ if
$$
\int_{\Omega}A(Dw)\cdot D\varphi\dx=\int_{\Omega}f\varphi\dx\qquad \mbox{holds for every $\varphi \in C^{\infty}_{c}(\Omega)$}\,,
$$
and, when $f\equiv 0$, we say that $w$ is $p$-harmonic in $\Omega$. By density, test functions can be taken in $W^{1,p}$ with compact support in $\Omega$. Gradients of solutions are continuous by the classical theory, and we shall always deal with their continuous representatives. The next lemma provides the usual monotonicity inequality, with an explicit constant.
\begin{lemma}\label{l.1}
The inequality
\eqn{mon}
$$
(A(z_1)-A(z_2))\cdot(z_1-z_2)\geq \frac{2^{2-p}}{p-1}\snr{z_1-z_2}^{p}
$$
holds whenever $z_1,z_2\in \ern$.
\end{lemma}
\begin{proof}
We can assume $z_1\not=z_2$ and set $\omega:=(z_1-z_2)/\snr{z_1-z_2}$. By \rif{ellA} we have
\begin{flalign*}
(A(z_1)-A(z_2))\cdot(z_1-z_2)&=\int_0^1\partial A(z_2+s(z_1-z_2))(z_1-z_2)\cdot (z_1-z_2)\ds\\
&\geq \snr{z_1-z_2}^2\int_0^1\snr{z_2+s(z_1-z_2)}^{p-2}\ds\\
&\geq \snr{z_1-z_2}^2\int_0^1\snr{z_2\cdot \omega+s\snr{z_1-z_2}}^{p-2}\ds\,.
\end{flalign*}
The last integral is the integral of $\tau\mapsto \snr{\tau}^{p-2}$ over an interval of length $\snr{z_1-z_2}$, and this is smallest when the interval is centred at the origin. Therefore
$$
\int_0^1\snr{z_2\cdot \omega+s\snr{z_1-z_2}}^{p-2}\ds\geq \snr{z_1-z_2}^{p-2}\int_{-1/2}^{1/2}\snr{s}^{p-2}\ds=\frac{2^{2-p}}{p-1}\snr{z_1-z_2}^{p-2}
$$
and \rif{mon} follows.
\end{proof}
\subsection{Regularization and lifting}\label{regsec} Let $B\subset \ern$ be a ball and let $u\in W^{1,p}(B)$ be $p$-harmonic in $B$. For $\eps\in (0,1]$ we define $v_{\eps}\in u+W^{1,p}_0(B)$ as the unique solution to
\eqn{regfun}
$$
v_{\eps}\mapsto \min_{w\in u+W^{1,p}_0(B)}\int_{B}(\eps^2+\snr{Dw}^2)^{p/2}\dx\,.
$$
Existence and uniqueness follow by direct methods and strict convexity, and $v_{\eps}$ solves the Euler-Lagrange equation
\eqn{regeq}
$$
-\divo\left((\eps^2+\snr{Dv_{\eps}}^2)^{\frac{p-2}{2}}Dv_{\eps}\right)=0\qquad \mbox{in} \ B\,.
$$
The next lemma collects the properties of $v_{\eps}$ we are going to use. The third one is a simple but crucial observation: adding one variable turns the nondegenerate equation \rif{regeq} into the original, degenerate one, and yet the gradient of the new solution stays away from zero. This will allow us to work with smooth $p$-harmonic functions in the next sections.
\begin{lemma}\label{l.2}
Let $u\in W^{1,p}(B)$ be $p$-harmonic in the ball $B\subset \ern$, and let $v_{\eps}$ be defined in \trif{regfun}. Then
\begin{itemize}
\item[(i)] $\displaystyle \int_{B}(\eps^2+\snr{Dv_{\eps}}^2)^{p/2}\dx\leq \int_{B}(\eps^2+\snr{Du}^2)^{p/2}\dx$ holds for every $\eps\in (0,1]$.
\item[(ii)] $v_{\eps}\to u$ strongly in $W^{1,p}(B)$ as $\eps\to 0$.
\item[(iii)] The function
\eqn{lift}
$$
U_{\eps}(x,z):=v_{\eps}(x)+\eps z\,,\qquad (x,z)\in B\times \er\subset \er^{n+1}
$$
is $p$-harmonic in $B\times \er$. Moreover, $\snr{DU_{\eps}}=(\eps^2+\snr{Dv_{\eps}}^2)^{1/2}\geq \eps$ and $U_{\eps}\in C^{\infty}(B\times \er)$.
\end{itemize}
\end{lemma}
\begin{proof}
Assertion (i) follows by minimality, as $u$ is a competitor in \rif{regfun}. As for (ii), by (i) the family $\{v_{\eps}\}$ is bounded in $W^{1,p}(B)$, so that, up to not relabelled subsequences, $v_{\eps}\rightharpoonup \bar u$ weakly in $W^{1,p}(B)$ for some $\bar u\in u+W^{1,p}_0(B)$. Lower semicontinuity and (i) give
$$
\int_{B}\snr{D\bar u}^p\dx\leq \liminf_{\eps\to 0}\int_{B}\snr{Dv_{\eps}}^p\dx\leq \limsup_{\eps\to 0}\int_{B}(\eps^2+\snr{Dv_{\eps}}^2)^{p/2}\dx\leq \int_{B}\snr{Du}^p\dx\,.
$$
Since $u$ is the unique minimizer of the $p$-Dirichlet energy in its Dirichlet class, it follows that $\bar u=u$ and that $\nr{Dv_{\eps}}_{L^p(B)}\to \nr{Du}_{L^p(B)}$. Weak convergence and convergence of the norms imply strong convergence by uniform convexity of $L^p$; Poincar\'e inequality, applied to $v_{\eps}-u\in W^{1,p}_0(B)$, then gives (ii) for the whole family. For (iii), we obviously have $U_{\eps}\in W^{1,p}_{\loc}(B\times \er)$ and $DU_{\eps}=(Dv_{\eps},\eps)$, so that, whenever $\varphi\in C^{\infty}_c(B\times \er)$, Fubini's theorem gives
\begin{flalign*}
\int_{B\times \er}\snr{DU_{\eps}}^{p-2}DU_{\eps}\cdot D\varphi\dx \dz&=\int_{\er}\int_{B}(\eps^2+\snr{Dv_{\eps}}^2)^{\frac{p-2}{2}}Dv_{\eps}\cdot D_x\varphi\dx\dz\\
&\quad +\eps \int_{B}(\eps^2+\snr{Dv_{\eps}}^2)^{\frac{p-2}{2}}\int_{\er}\partial_z\varphi \dz\dx =0\,.
\end{flalign*}
Indeed, the first integral in the right-hand side vanishes by \rif{regeq}, as $x\mapsto \varphi(x,z)$ is an admissible test function for every $z$, and the second one vanishes since $z\mapsto \varphi(x,z)$ has compact support. Finally, $DU_{\eps}$ is locally H\"older continuous by the classical theory (see Lemma \ref{l.3} below) and $\snr{DU_{\eps}}\geq \eps$, so that smoothness follows from Lemma \ref{l.4} below, applied, after scaling, on balls compactly contained in $B\times \er$.
\end{proof}
\subsection{Classical estimates} The following local bounds are the outcome of the classical regularity theory of $p$-harmonic functions \cite{DiB, Ev, Le3, Ma1, To2, Uh, Ur}; for the form given here we refer to \cite[(3.5)-(3.7)]{KM5}.
\begin{lemma}\label{l.3}
Let $h\in W^{1,p}(B_r)$ be $p$-harmonic in the ball $B_r\subset \ern$. There exist constants $c\geq 1$ and $\eta \in (0,1)$, both depending only on $n$ and $p$, such that
\eqn{classical}
$$
\nr{Dh}_{L^{\infty}(B_{r/2})}+r^{\eta}[Dh]_{0,\eta;B_{r/2}}\leq c\mint_{B_{r}}\snr{Dh}\dx
$$
and
\eqn{classical2}
$$
\osc_{B_{\delta r}}\, Dh\leq c\delta^{\eta}\mint_{B_{r}}\snr{Dh}\dx\qquad \mbox{for every $\delta \in (0,1/2]$}\,.
$$
\end{lemma}
\noindent The supremum bound and \rif{classical2} are in \cite{KM5}. As for the seminorm in \rif{classical}, take $x,y\in B_{r/2}$. If $\snr{x-y}<r/4$ we apply \rif{classical2} on $B_{r/2}(x)\subset B_r$ with $\delta=2\snr{x-y}/r$, while if $\snr{x-y}\geq r/4$ we simply estimate $\snr{Dh(x)-Dh(y)}\leq 2\nr{Dh}_{L^{\infty}(B_{r/2})}$ and use the supremum bound.

When the gradient stays away from zero the equation is uniformly elliptic and solutions are smooth. We need a quantified version of this fact, in which the dependence on the oscillations of the gradient is made explicit; this will be used several times in the sequel.
\begin{lemma}\label{l.4}
Let $h\in W^{1,p}(B_1)$ be $p$-harmonic in $B_1\subset \ern$, and assume that
\eqn{away0}
$$
0<\iota \leq \snr{Dh}\leq M \quad \mbox{in} \ B_1\qquad \mbox{and}\qquad [Dh]_{0,\beta;B_1}\leq M
$$
hold for some $\beta \in (0,1)$ and constants $0<\iota\leq M$. Then $h\in C^{\infty}(B_1)$ and the estimates
\eqn{away1}
$$
\nr{D^2h}_{L^{\infty}(B_{1/2})}+[D^2h]_{0,\beta;B_{1/2}}\leq c\nr{Dh-b}_{L^2(B_1)}\qquad \mbox{and}\qquad \nr{D^3h}_{L^{\infty}(B_{1/4})}\leq c
$$
hold for every $b\in \ern$, where $c\equiv c(n,p,\beta,\iota,M)$.
\end{lemma}
\begin{proof} \emph{Step 1: Difference quotients.} We fix $i\in \{1,\ldots,n\}$ and a number $\tau$ such that
\eqn{sceltatau}
$$
0<\snr{\tau}\leq \tau_0:=\min\left\{\frac18\,,\left(\frac{\iota}{2M}\right)^{1/\beta}\right\}\,,
$$
and for $x\in B_{7/8}$ we define
$$
v_{\tau}(x):=\frac{h(x+\tau e_i)-h(x)}{\tau}-b_i\,,\qquad \mathbb{A}_{\tau}(x):=\int_0^1\partial A\big((1-s)Dh(x)+sDh(x+\tau e_i)\big)\ds\,.
$$
Taking the difference between the weak formulations of the equations satisfied by $h(\cdot+\tau e_i)$ and $h$, and observing that
$$
A(Dh(x+\tau e_i))-A(Dh(x))=\mathbb{A}_{\tau}(x)[Dh(x+\tau e_i)-Dh(x)]=\tau\mathbb{A}_{\tau}(x)Dv_{\tau}(x)\,,
$$
we see that $v_{\tau}$ is a weak solution to the linear equation
\eqn{lineq}
$$
\divo\, (\mathbb{A}_{\tau}Dv_{\tau})=0\qquad \mbox{in} \ B_{7/8}\,.
$$
By \rif{away0} and \rif{sceltatau} we have $\snr{Dh(x+\tau e_i)-Dh(x)}\leq M\snr{\tau}^{\beta}\leq \iota/2$, and therefore the whole segment appearing in the definition of $\mathbb{A}_{\tau}(x)$ lies in the set $\{z\in \ern\colon \iota/2\leq \snr{z}\leq M\}$, where $\partial A(\cdot)$ is smooth. By \rif{ellA} it follows that
$$
\left(\frac{\iota}{2}\right)^{p-2}\snr{\xi}^2\leq \mathbb{A}_{\tau}(x)\xi\cdot \xi\,, \qquad \snr{\mathbb{A}_{\tau}(x)}\leq c(n,p)M^{p-2}\,,\qquad [\mathbb{A}_{\tau}]_{0,\beta;B_{7/8}}\leq c(n,p,\iota,M)\,,
$$
that is, $\mathbb{A}_{\tau}$ is uniformly elliptic and H\"older continuous, uniformly with respect to $\tau$. Moreover, since
$$
v_{\tau}(x)=\int_0^1\left[\partial_ih(x+s\tau e_i)-b_i\right]\ds\,,
$$
Jensen's inequality and Fubini's theorem give
\eqn{L2tau}
$$
\nr{v_{\tau}}_{L^2(B_{7/8})}\leq \nr{Dh-b}_{L^2(B_1)}\,.
$$
We now apply to \rif{lineq} the local boundedness estimate for weak solutions \cite[Theorem 8.17]{GT}, to both $v_{\tau}$ and $-v_{\tau}$, and then the interior Schauder estimates for equations in divergence form \cite[Theorem 8.32]{GT}. Using also \rif{L2tau} we obtain
\eqn{uniftau}
$$
\nr{Dv_{\tau}}_{L^{\infty}(B_{1/2})}+[Dv_{\tau}]_{0,\beta;B_{1/2}}\leq c\nr{v_{\tau}}_{L^{\infty}(B_{3/4})}\leq c\nr{v_{\tau}}_{L^2(B_{7/8})}\leq c\nr{Dh-b}_{L^2(B_1)}
$$
with $c\equiv c(n,p,\beta,\iota,M)$, in particular independent of $\tau$.

\emph{Step 2: Passage to the limit.} As $\tau \to 0$ we have $v_{\tau}\to \partial_ih-b_i$ uniformly in $B_{1/2}$, since $Dh$ is uniformly continuous. By \rif{uniftau} and Ascoli-Arzel\`a theorem, $Dv_{\tau}$ converges uniformly in $B_{1/2}$, up to subsequences, and the limit is necessarily $D\partial_ih$. Therefore $\partial_ih\in C^{1,\beta}(B_{1/2})$ and letting $\tau\to 0$ in \rif{uniftau} yields the first estimate in \rif{away1}, since $i$ is arbitrary. The same argument works on every ball compactly contained in $B_1$, after scaling, so that $h\in C^{2,\beta}_{\loc}(B_1)$.

\emph{Step 3: Higher regularity.} Since $h$ is now of class $C^2$ and its gradient does not vanish, we can write the equation in nondivergence form, that is
\eqn{nondiv}
$$
\left(\Id+(p-2)e\otimes e\right):D^2h=0\qquad \mbox{in} \ B_1\,, \qquad e:=\frac{Dh}{\snr{Dh}}\,.
$$
By Step 2, used with $b=0$, and \rif{away0}, the coefficients of \rif{nondiv} belong to $C^{1,\beta}(B_{1/2})$, with norm bounded by a constant depending on $n,p,\beta,\iota,M$. Standard regularity theory for linear equations \cite[Theorem 6.17]{GT} then gives $h\in C^{3,\beta}_{\loc}(B_{1/2})$, and the interior Schauder estimates \cite[Theorem 6.2]{GT}, applied to the equations obtained by differentiating \rif{nondiv}, yield the second estimate in \rif{away1}. Iterating, and using again that the argument can be repeated on every interior ball, we conclude with $h\in C^{\infty}(B_1)$.
\end{proof}
\subsection{Second derivatives when $p<3$} The Gaussian argument of Section \ref{gausec} requires information on second derivatives. Hessians of $p$-harmonic functions are locally square integrable when $p$ is not too far from $2$; this is a classical fact \cite{MW}, see also \cite{DPZZ, Sar} for sharp ranges and estimates. In the range we are interested in there is a short proof, that we include since we need to keep track of the constants and of the pointwise form of the equation.
\begin{lemma}\label{l.5}
Let $u\in W^{1,p}_{\loc}(\Omega)$ be $p$-harmonic in $\Omega\subset \ern$, with $2<p<3$. Then $u\in W^{2,2}_{\loc}(\Omega)$ and
\eqn{hess1}
$$
\int_{B_{R}}\snr{D^2u}^2\dx\leq \frac{16}{(3-p)^2R^2}\int_{B_{2R}}\snr{Du}^2\dx
$$
holds whenever $B_{2R}\Subset \Omega$. Moreover, $D^2u=0$ almost everywhere on $\{Du=0\}$, while $u$ is smooth on the open set $\{Du\not=0\}$, where it satisfies
\eqn{hess2}
$$
\Delta u=-(p-2)D^2u[e,e]\,,\qquad e:=\frac{Du}{\snr{Du}}\,.
$$
\end{lemma}
\begin{proof}
Let $B\Subset \Omega$ be a ball with $B_{2R}\Subset B$ and let $v\equiv v_{\eps}$ be defined in \rif{regfun}. By Lemma \ref{l.2}(iii) the function $v$ is smooth in $B$, and expanding the divergence in \rif{regeq} we find
\eqn{regnondiv}
$$
\Delta v=-(p-2)\frac{D^2v[Dv,Dv]}{\eps^2+\snr{Dv}^2}\,,\qquad \mbox{so that}\qquad \snr{\Delta v}\leq (p-2)\snr{D^2v}\,.
$$
We now use the elementary identity
$$
\divo\left(D^2v\,Dv-\Delta v\,Dv\right)=\snr{D^2v}^2-(\Delta v)^2\,.
$$
We multiply it by $\eta^2$, where $\eta \in C^{\infty}_c(B)$, and integrate by parts; using \rif{regnondiv} and H\"older's inequality we get
\begin{flalign*}
[1-(p-2)^2]\nr{\eta D^2v}_{L^2(B)}^2&\leq \int_{B}\eta^2\left[\snr{D^2v}^2-(\Delta v)^2\right]\dx\\
&=-2\int_{B}\eta D\eta\cdot \left(D^2v\,Dv-\Delta v\,Dv\right)\dx\\
&\leq 2(p-1)\nr{\eta D^2v}_{L^2(B)}\nr{\snr{D\eta}\snr{Dv}}_{L^2(B)}\,.
\end{flalign*}
Recalling that $1-(p-2)^2=(3-p)(p-1)$, we conclude with
\eqn{hessv}
$$
(3-p)\nr{\eta D^2v_{\eps}}_{L^2(B)}\leq 2\nr{\snr{D\eta}\snr{Dv_{\eps}}}_{L^2(B)}\,.
$$
By Lemma \ref{l.2}(ii), and since $p>2$, we have $Dv_{\eps}\to Du$ in $L^2(B)$. Therefore \rif{hessv} implies that $\{D^2v_{\eps}\}$ is bounded in $L^2(B')$ for every ball $B'\Subset B$, so that $u\in W^{2,2}_{\loc}(B)$ and $D^2v_{\eps}\rightharpoonup D^2u$ weakly in $L^2_{\loc}(B)$. By lower semicontinuity, \rif{hessv} holds for $u$ as well, and \rif{hess1} follows by taking $\eta$ such that $\eta\equiv 1$ on $B_{R}$, $\eta\equiv 0$ outside $B_{2R}$ and $\snr{D\eta}\leq 2/R$. As for the last assertion, on the open set $\{Du\not=0\}$ smoothness follows from Lemmas \ref{l.3} and \ref{l.4}, applied after scaling on small balls where $\snr{Du}$ stays away from zero, and \rif{hess2} is just the equation written in nondivergence form. On the other hand, since $\partial_iu\in W^{1,2}_{\loc}(\Omega)$, we have $D\partial_iu=0$ almost everywhere on $\{\partial_iu=0\}$ for every $i$, and therefore $D^2u=0$ almost everywhere on $\{Du=0\}$.
\end{proof}
\subsection{Gaussian measure and Hermite polynomials}\label{hersec} We denote by $\nu$ the standard Gaussian probability measure on $\erN$, i.e., ${\rm d}\nu(y)=(2\pi)^{-N/2}e^{-\snr{y}^2/2}{\rm d}y$, and by $\EE$ the corresponding expectation. For a multi-index $a\in \mathbb{N}_0^N$ of length $\snr{a}=a_1+\ldots+a_N$ we denote by $h_a$ the normalized Hermite polynomial of index $a$, defined via the generating function
$$
\exp\left(y\cdot z-\frac{\snr{z}^2}{2}\right)=\sum_{a\in \mathbb{N}_0^N}\frac{z^a}{\sqrt{a!}}\,h_a(y)\,, \qquad y,z\in \erN\,.
$$
We also consider the Ornstein-Uhlenbeck operator (with the sign convention making it nonnegative)
\eqn{defOU}
$$
\cN:=y\cdot D_y-\Delta_y\,.
$$
The following facts are classical; see for instance \cite[Chapter 1]{Bo}. They can be verified by differentiating the generating function, and by integrating the product of two generating functions against $\nu$; completeness follows since a function in $L^2(\nu)$ which is orthogonal to all polynomials has identically vanishing Gaussian Laplace transform. In the statement, $W^{k,2}(\nu)$ denotes the space of functions having weak derivatives up to order $k$ in $L^2(\nu)$.
\begin{lemma}\label{l.6} The family $\{h_a\}_{a\in \mathbb{N}_0^N}$ is an orthonormal basis of $L^2(\nu)$ and
\eqn{her1}
$$
\partial_ih_a=\sqrt{a_i}\, h_{a-e_i}\,,\qquad \cN h_a=\snr{a}h_a\,,\qquad h_a(-y)=(-1)^{\snr{a}}h_a(y)\,.
$$
For $f\in L^2(\nu)$ and $k\geq 0$ denote by $f_k$ the orthogonal projection of $f$ onto the linear span of $\{h_a\colon \snr{a}=k\}$, so that $f=\sum_{k\geq 0}f_k$ and $f_0=\EE f$. Then
\begin{itemize}
\item[(i)] If $f\in W^{1,2}(\nu)$, then $(\partial_if)_{k-1}=\partial_i(f_k)$ for every $k\geq 1$ and
$$
\EE\snr{Df}^2=\sum_{k\geq 1}k\, \EE\snr{f_k}^2\,,\qquad \EE\snr{f-\EE f}^2\leq \EE\snr{Df}^2\,.
$$
Moreover, $y_if\in L^2(\nu)$ with $\nr{y_if}_{L^2(\nu)}\leq \nr{f}_{L^2(\nu)}+2\nr{\partial_if}_{L^2(\nu)}$.
\item[(ii)] If $f\in W^{2,2}(\nu)$, then $(D^2f)_{k-2}=D^2(f_k)$ for every $k\geq 2$, $\cN f\in L^2(\nu)$ with $(\cN f)_k=kf_k$, and
$$
\EE\snr{D^2f}^2=\sum_{k\geq 2}k(k-1)\EE\snr{f_k}^2\,,\qquad \EE\snr{\cN f}^2=\sum_{k\geq 1}k^2\EE\snr{f_k}^2=\EE\snr{Df}^2+\EE\snr{D^2f}^2\,.
$$
\item[(iii)] If $f\in W^{2,2}(\nu)$ and $g\in W^{1,2}(\nu)$, then $\EE[g\,\cN f]=\EE[Dg\cdot Df]$.
\end{itemize}
Finally, the even and the odd part of $f\in L^2(\nu)$ are $\sum_{k \ {\rm even}}f_k$ and $\sum_{k \ {\rm odd}}f_k$, respectively, and they are orthogonal in $L^2(\nu)$.
\end{lemma}
\noindent For the weighted bound in (i) note that Gaussian integration by parts gives
$$
\EE[y_i^2f^2]=\EE[\partial_i(y_if^2)]=\EE[f^2]+2\EE[y_if\partial_if]\leq \nr{f}_{L^2(\nu)}^2+2\nr{y_if}_{L^2(\nu)}\nr{\partial_if}_{L^2(\nu)}
$$
for smooth, compactly supported $f$, and the general case follows by density. Tensor valued functions are treated componentwise, and the projections are still denoted by a subscript.

\section{From Liouville theorems to a priori estimates}\label{blosec}
In this section we show that rigidity of entire $p$-harmonic functions with globally H\"older continuous gradient self-improves to interior estimates with a larger exponent. This is the only point where compactness is used, and it is the reason why the constants in Theorems \ref{t.1}-\ref{t.2} are not explicit.
\begin{proposition}\label{p.1}
Let $p>2$, $\gamma\in (0,1)$ and $N:=n+1$. Assume that every $p$-harmonic function $U\in C^1(\erN)$ in $\erN$ such that
\eqn{liou}
$$
[DU]_{0,\gamma;\erN}<\infty
$$
is affine. Then there exist $\sigma \in (\gamma,1)$ and $c\geq 1$, both depending only on $n,p,\gamma$, such that
\eqn{apriori}
$$
\ro^{\sigma}[Du]_{0,\sigma;B_{\ro}}\leq c\left(\mint_{B_{2\ro}}\snr{Du}^p\dx\right)^{1/p}
$$
holds whenever $u\in W^{1,p}(B_{2\ro})$ is $p$-harmonic in the ball $B_{2\ro}\subset \ern$.
\end{proposition}
\begin{proof} The proof is by contradiction and goes in six steps.

\emph{Step 1: Scaling and approximation.} Let $B_{2\ro}\equiv B_{2\ro}(x_0)$. If the right-hand side of \rif{apriori} vanishes, then $u$ is constant and there is nothing to prove. Otherwise, with $E:=(\medintinrigo_{B_{2\ro}}\snr{Du}^p\dx)^{1/p}>0$, the function
$$
x\mapsto \frac{u(x_0+2\ro x)-u(x_0)}{2\ro E}
$$
is $p$-harmonic in $B_1\equiv B_1(0)$, its gradient has unitary $L^p$-average on $B_1$, and its gradient seminorm on $B_{1/2}$ equals $(2\ro)^{\sigma}[Du]_{0,\sigma;B_{\ro}}/E$. Therefore it is sufficient to prove that there exist $\sigma$ and $c$ as in the statement such that
\eqn{apriori2}
$$
[Du]_{0,\sigma;B_{1/2}}\leq c \qquad \mbox{holds for every} \ u\in \mathcal K:=\left\{u \ \mbox{is $p$-harmonic in $B_1$}\,, \ \mint_{B_1}\snr{Du}^p\dx=1\right\}\,.
$$
With $u\in \mathcal K$ and $\eps\in (0,1]$, we consider the function $v_{\eps}$ defined in \rif{regfun} with $B\equiv B_1$, and its lifting $U_{\eps}$ in \rif{lift}; we denote by $\mathcal F$ the family of all the functions $U_{\eps}$ obtained in this way when $u$ varies in $\mathcal K$ and $\eps$ in $(0,1]$. Recall that, by Lemma \ref{l.2}, each $U_{\eps}\in \mathcal F$ is a smooth $p$-harmonic function in $B_1\times \er\subset \erN$ and $DU_{\eps}(x,z)=(Dv_{\eps}(x),\eps)$ does not depend on $z$. We claim that there exist $\sigma \in (\gamma,1)$ and $c\geq 1$, depending only on $n,p,\gamma$, such that
\eqn{apriori3}
$$
[Dv_{\eps}]_{0,\sigma;B_{1/2}}\leq c\qquad \mbox{holds whenever} \ U_{\eps}\in \mathcal F\,.
$$
Once \rif{apriori3} is proved, \rif{apriori2} follows by letting $\eps\to 0$. Indeed, by \rif{apriori3} and \rif{unifF} below, the functions $Dv_{\eps}$ are equibounded and equicontinuous in $B_{1/2}$, while $Dv_{\eps}\to Du$ in $L^p(B_1)$ by Lemma \ref{l.2}(ii); therefore $Dv_{\eps}\to Du$ uniformly in $B_{1/2}$ and \rif{apriori3} is inherited by $u$.

\emph{Step 2: Uniform bounds.} Let $U\equiv U_{\eps}\in \mathcal F$. By Lemma \ref{l.2}(i) and $\eps\leq 1$ we have
$$
\int_{B_1}\snr{DU(x,0)}^p\dx=\int_{B_1}(\eps^2+\snr{Dv_{\eps}}^2)^{p/2}\dx\leq \int_{B_1}(1+\snr{Du}^2)^{p/2}\dx\leq 2^{p/2}\snr{B_1}\,.
$$
If $x\in B_{3/4}$, the $N$-dimensional ball with centre $(x,0)$ and radius $1/4$ is contained in $B_1\times (-1/4,1/4)$. Applying \rif{classical} on such a ball, and recalling that $DU$ does not depend on the last variable, we obtain
\eqn{unifF}
$$
\snr{DU(x,z)}=(\eps^2+\snr{Dv_{\eps}(x)}^2)^{1/2}\leq c_1\qquad \mbox{for every $x\in B_{3/4}$ and $z\in \er$}\,,
$$
where $c_1\equiv c_1(n,p)$.

\emph{Step 3: The contradiction assumption.} Assume that \rif{apriori3} fails for every choice of $\sigma$ and $c$. Then we can find a decreasing sequence $\{\sigma_i\}\subset (\gamma,1)$ such that $\sigma_i\to \gamma$, and a sequence $\{U_i\}\subset \mathcal F$, with corresponding $v_i\equiv v_{\eps_i}$, such that $[Dv_i]_{0,\sigma_i;B_{1/2}}\geq 4i$. With $\textnormal{d}(x):=3/4-\snr{x}$ denoting the distance of $x\in B_{3/4}$ from $\partial B_{3/4}$, we set
$$
\Lambda_i:=\sup_{x,y\in B_{3/4},\, x\not=y}\, \min\{\textnormal{d}(x),\textnormal{d}(y)\}^{\sigma_i}\frac{\snr{Dv_i(x)-Dv_i(y)}}{\snr{x-y}^{\sigma_i}}\,.
$$
Since $\textnormal{d}\geq 1/4$ on $B_{1/2}$, we have $\Lambda_i\geq 4^{-\sigma_i}[Dv_i]_{0,\sigma_i;B_{1/2}}\geq i$, so that $\Lambda_i\to \infty$. On the other hand, for each fixed $i$ the function $v_i$ is smooth in $B_1$, hence $Dv_i$ is Lipschitz continuous on $\overline{B_{3/4}}$ and, as $\sigma_i<1$, the quantity under the supremum sign extends by zero, in a continuous way, to the diagonal $\{x=y\}$ and to the points where either $x$ or $y$ belongs to $\partial B_{3/4}$. It follows that the supremum is attained at a pair of distinct points $x_i,y_i\in B_{3/4}$. We set
$$
r_i:=\snr{x_i-y_i}\,,\qquad d_i:=\min\{\textnormal{d}(x_i),\textnormal{d}(y_i)\}\,,\qquad \mu_i:=\snr{Dv_i(x_i)-Dv_i(y_i)}\,,
$$
so that $\Lambda_i=d_i^{\sigma_i}\mu_ir_i^{-\sigma_i}$. By \rif{unifF} we have $\mu_i\leq 2c_1$, and therefore
\eqn{ratio}
$$
\left(\frac{d_i}{r_i}\right)^{\sigma_i}=\frac{\Lambda_i}{\mu_i}\geq \frac{\Lambda_i}{2c_1}\to \infty\,,\qquad \mbox{so that}\qquad \frac{d_i}{r_i}\to \infty\,.
$$

\emph{Step 4: Blow-up.} We let $X_i:=(x_i,0)\in \erN$, $P_i:=((y_i-x_i)/r_i,0)\in \erN$, and define
$$
V_i(X):=\frac{U_i(X_i+r_iX)-U_i(X_i)}{r_i\mu_i}\,,\qquad b_i:=DV_i(0)=\frac{DU_i(X_i)}{\mu_i}\,.
$$
In the following $\mathrm{B}_L$ denotes the ball of $\erN$ centred at the origin with radius $L$. The functions $V_i$ are $p$-harmonic in $\mathrm{B}_{d_i/r_i}$, as $X_i+r_iX\in B_{3/4}\times \er$ whenever $\snr{X}<d_i/r_i$, and $DV_i(X)=DU_i(X_i+r_iX)/\mu_i$. We claim that
\eqn{blowup}
$$
V_i(0)=0\,,\qquad [DV_i]_{0,\sigma_i;\mathrm{B}_{d_i/(2r_i)}}\leq 2^{\sigma_i}\,,\qquad \snr{DV_i(P_i)-b_i}=1\,,\qquad \snr{P_i}=1\,.
$$
Only the second assertion requires a proof. Let $X=(x',z)$ and $Y=(y',z')$ belong to $\mathrm{B}_{d_i/(2r_i)}$, and set $x:=x_i+r_ix'$, $y:=x_i+r_iy'$. Then $\textnormal{d}(x)\geq \textnormal{d}(x_i)-r_i\snr{x'}\geq d_i/2$, and similarly $\textnormal{d}(y)\geq d_i/2$. Using the maximality of the pair $(x_i,y_i)$, and that $DU_i$ does not depend on the last variable, we find
\begin{flalign*}
\snr{DV_i(X)-DV_i(Y)}&=\frac{\snr{Dv_i(x)-Dv_i(y)}}{\mu_i}\leq \frac{\Lambda_i\snr{x-y}^{\sigma_i}}{\mu_i\min\{\textnormal{d}(x),\textnormal{d}(y)\}^{\sigma_i}}\\
&\leq \frac{d_i^{\sigma_i}}{r_i^{\sigma_i}}\left(\frac{2}{d_i}\right)^{\sigma_i}r_i^{\sigma_i}\snr{x'-y'}^{\sigma_i}\leq 2^{\sigma_i}\snr{X-Y}^{\sigma_i}\,,
\end{flalign*}
that is \rif{blowup}. We now distinguish two cases, according to the behaviour of the slopes $b_i$.

\emph{Step 5: Bounded slopes.} Assume that, up to a not relabelled subsequence, $\{b_i\}$ is bounded. By \rif{ratio} and \rif{blowup} the sequence $\{V_i\}$ is then bounded in $C^{1,\gamma}(\mathrm{B}_L)$ for every $L>0$; recall that $\sigma_i>\gamma$. By Ascoli-Arzel\`a theorem and a diagonal argument, up to subsequences we have $V_i\to V$ in $C^1_{\loc}(\erN)$ and $P_i\to P$, with $\snr{P}=1$. Passing to the limit in the weak formulation, the function $V$ is $p$-harmonic in $\erN$. Moreover, whenever $X,Y\in \erN$, by \rif{blowup} we have
$$
\snr{DV(X)-DV(Y)}=\lim_{i}\snr{DV_i(X)-DV_i(Y)}\leq \lim_{i}2^{\sigma_i}\snr{X-Y}^{\sigma_i}=2^{\gamma}\snr{X-Y}^{\gamma}\,,
$$
so that $V$ satisfies \rif{liou} and it is therefore affine. On the other hand, the uniform convergence of the gradients and \rif{blowup} give $\snr{DV(P)-DV(0)}=1$, a contradiction.

\emph{Step 6: Unbounded slopes.} We are left with the case $\snr{b_i}\to \infty$, and we can assume that $b_i/\snr{b_i}\to e$, with $\snr{e}=1$. Here the blown-up functions become flat at the scale of their slope and the equation linearizes. We set
$$
W_i(X):=V_i(X)-b_i\cdot X\,,
$$
so that $W_i(0)=0$, $DW_i(0)=0$ and $DW_i$ satisfies the same H\"older bound of $DV_i$ in \rif{blowup}. As in Step 5 we get that, up to subsequences, $W_i\to W$ in $C^1_{\loc}(\erN)$ and $P_i\to P$, where
\eqn{propW}
$$
DW(0)=0\,,\qquad [DW]_{0,\gamma;\erN}\leq 2^{\gamma}\,,\qquad \snr{DW(P)}=1\,.
$$
In order to identify the equation solved by $W$ we observe that $A(b_i+DW_i)=A(DV_i)$ is divergence free, and so is the constant vector $A(b_i)$. Therefore, whenever $\varphi\in C^{\infty}_c(\erN)$ and $i$ is large enough, we have
\eqn{lineq2}
$$
\int_{\erN}\frac{A(b_i+DW_i)-A(b_i)}{\snr{b_i}^{p-2}}\cdot D\varphi\, {\rm d}X=0\,.
$$
Since $\partial A(\cdot)$ is positively homogeneous of degree $p-2$, we can write
\begin{flalign*}
\frac{A(b_i+DW_i)-A(b_i)}{\snr{b_i}^{p-2}}&=\left[\int_0^1\partial A\left(\frac{b_i+\theta DW_i}{\snr{b_i}}\right)\dth\right] DW_i\\
&\longrightarrow \partial A(e)DW=\left(\Id+(p-2)e\otimes e\right)DW
\end{flalign*}
uniformly on compact subsets of $\erN$; here we have used that $\partial A(\cdot)$ is continuous and that $(b_i+\theta DW_i)/\snr{b_i}\to e$ uniformly on compact subsets and with respect to $\theta\in [0,1]$, since $\{DW_i\}$ is locally bounded and $\snr{b_i}\to \infty$. Letting $i\to \infty$ in \rif{lineq2} we conclude that
$$
\divo\left((\Id+(p-2)e\otimes e)DW\right)=0\qquad \mbox{in} \ \erN\,.
$$
This is a linear elliptic equation with constant coefficients; in particular, $W$ is smooth and each derivative $\partial_jW-\partial_jW(X_0)$ solves the same equation, for every $X_0\in \erN$. The standard interior estimates for the derivatives, used on balls of radius $L$, and \rif{propW}, then give
$$
\snr{D^2W(X_0)}\leq \frac{c}{L}\sup_{\mathrm{B}_L(X_0)}\snr{DW-DW(X_0)}\leq c(n,p)L^{\gamma-1}
$$
and, letting $L\to \infty$, we find $D^2W\equiv 0$. Therefore $DW\equiv DW(0)=0$, which contradicts the last relation in \rif{propW}. In both cases we have reached a contradiction; this proves \rif{apriori3}, and the proof is complete.
\end{proof}
\begin{remark}\label{r.1}
The lifting in Lemma \ref{l.2} is the reason why rigidity is required in $\erN$ with $N=n+1$. Since we are going to prove Liouville theorems in every dimension $N\geq 3$, this causes no loss. Also note that \rif{liou} implies $\snr{DU(X)}\leq c(1+\snr{X}^{\gamma})$ for every $X\in \erN$. Therefore the assumption of Proposition \ref{p.1} is satisfied whenever entire $p$-harmonic functions whose gradient has such a growth are affine.
\end{remark}

\section{Rigidity via Gaussian averages}\label{gausec}
This section is devoted to the proof of the following Liouville type theorem, that covers the range $2<p\leq 239/100$. Here $N\geq 2$ is arbitrary and $\beta(\cdot)$ is the function defined in \rif{beta}.
\begin{proposition}\label{p.2}
Let $0<t:=p-2\leq 39/100$ and let $u\in W^{1,p}_{\loc}(\erN)$ be a $p$-harmonic function in $\erN$ such that
\eqn{gaussgrowth}
$$
\snr{Du(X)}\leq c_u(1+\snr{X}^{\beta(t)})\qquad \mbox{holds for every $X\in \erN$}\,,
$$
for some constant $c_u\geq 1$. Then $u$ is affine.
\end{proposition}
Note that Proposition \ref{p.2} only requires a growth condition at infinity; in particular, it applies when $[Du]_{0,\gamma;\erN}$ is finite with $\gamma=\beta(t)$. Also note that
\eqn{betagap}
$$
(1+t)\beta(t)-1\geq t\left(1-\frac{139}{100}\cdot\frac{7193}{10000}\right)=\frac{173}{10^6}\, t\qquad \mbox{for every $t\in (0,39/100]$}\,,
$$
so that $\beta(p-2)>1/(p-1)$ in the whole range considered. The proof of Proposition \ref{p.2} takes the rest of the section and goes in eight steps, that are developed in Sections \ref{gau1}-\ref{gau8} below. The number $t$ is fixed throughout. We argue by contradiction, assuming that $u$ is not affine.

\subsection{Step 1: Dilations and the scale of growth}\label{gau1} For $s\in \er$ and $y\in \erN$ we set
\eqn{defstar}
$$
U^*(s,y):=e^{-s}[u(e^sy)-u(0)]\,,\qquad g^*:=D_yU^*\,,\qquad H^*:=D^2_yU^*\,,\qquad M(s):=\EE\snr{g^*(s,\cdot)}^2\,,
$$
where, according to the notation of Section \ref{hersec}, $\EE$ denotes the expectation in the variable $y$ with respect to the Gaussian measure $\nu$. Thus $g^*(s,y)=Du(e^sy)$ and $s$ plays the role of a logarithmic scale. For every $s$ the function $U^*(s,\cdot)$ is $p$-harmonic in $\erN$, and Lemma \ref{l.5} applies, as $p<3$. In particular, $H^*$ is well defined and \rif{hess1} gives
\eqn{hessstar}
$$
\int_{B_R}\snr{H^*(s,y)}^2\dy\leq \frac{c}{R^2}\int_{B_{2R}}\snr{g^*(s,y)}^2\dy
$$
for every $R>0$, where $c\equiv c(t)$ and the balls are centred at the origin. Note that $M(\cdot)$ is finite and continuous by \rif{gaussgrowth}. We now derive the Gaussian counterpart of \rif{hessstar}, that is
\eqn{hessgauss}
$$
\EE\snr{H^*(s,\cdot)}^2\leq cM(s+\log 2)\qquad \mbox{for every $s\in \er$}\,,
$$
with $c\equiv c(N,t)$. Indeed, writing $e^{-\snr{y}^2/2}=\int_{\snr{y}}^{\infty}Re^{-R^2/2}\dR$, using Fubini's theorem and then \rif{hessstar}, with radius $\max\{R,1\}$ and discarding the factor $R^{-2}$ when $R\geq 1$, we have
\begin{flalign*}
\int_{\erN}\snr{H^*(s,y)}^2e^{-\snr{y}^2/2}\dy&=\int_0^{\infty}Re^{-R^2/2}\int_{B_R}\snr{H^*(s,y)}^2\dy\dR\\
&\leq c\int_0^{\infty}Re^{-R^2/2}\int_{B_{2\max\{R,1\}}}\snr{g^*(s,y)}^2\dy\dR\\
&=c\int_{\erN}\snr{g^*(s,y)}^2\exp\left(-\frac{\max\{1,\snr{y}/2\}^2}{2}\right)\dy\\
&\leq c\int_{\erN}\snr{g^*(s,y)}^2e^{-\snr{y}^2/8}\dy=c\,2^N\int_{\erN}\snr{g^*(s,2z)}^2e^{-\snr{z}^2/2}\dz\,.
\end{flalign*}
Since $g^*(s,2z)=Du(2e^sz)=g^*(s+\log 2,z)$, \rif{hessgauss} follows.

We do not know whether the growth in \rif{gaussgrowth} is attained. Therefore, in order to detect the actual growth rate of $u$, we introduce the abscissa of convergence
\eqn{defgamma}
$$
\gamma:=\inf\left\{a\in \er \colon \int_0^{\infty}e^{-2as}M(s)\ds<\infty\right\}\,.
$$
The integral in \rif{defgamma} is finite when $a>\gamma$ and infinite when $a<\gamma$. We claim that
\eqn{gammabounds}
$$
0<\gamma\leq \beta(t)<1\,.
$$
The upper bound follows from \rif{gaussgrowth}, which gives $M(s)\leq c(1+e^{2\beta(t)s})$, with $c$ depending on $c_u$ and $N$. As for the lower one, since $u$ is not affine we can find $r_0>0$ such that $Du$ has positive oscillation on $B_{r_0}$. By \rif{classical2}, for every $R\geq 2r_0$ we have
$$
0<\osc_{B_{r_0}}\, Du\leq c\left(\frac{r_0}{R}\right)^{\eta}\mint_{B_R}\snr{Du}\dx\,,
$$
where $\eta\equiv \eta(N,p)>0$. On the other hand, since the Gaussian density is bounded from below on the unit ball, by Jensen's inequality we have, with $c\equiv c(N)$
$$
M(\log R)=\EE\snr{Du(R\,\cdot)}^2\geq \frac{1}{c}\mint_{B_1}\snr{Du(Ry)}^2\dy\geq \frac1c\left(\mint_{B_R}\snr{Du}\dx\right)^2\,.
$$
Connecting the last two displays yields $M(\log R)\geq R^{2\eta}/c$ for $R\geq 2r_0$, where now $c$ depends also on $u$; therefore the integral in \rif{defgamma} diverges when $a\leq \eta$. This means that $\gamma\geq \eta>0$ and \rif{gammabounds} is proved.

\subsection{Step 2: Integration in the scale variable}\label{gau2} We fix a nondecreasing function $\chi\in C^{\infty}(\er)$ such that $\chi\equiv 0$ on $(-\infty,0]$ and $\chi\equiv 1$ on $[1,\infty)$. With $\eps\in (0,1]$ and $s_0>1$ being parameters, we define
\eqn{defweight}
$$
\omega(s):=\chi(s)^2\exp\left(-2\gamma s-\eps\sqrt{1+(s-s_0)^2}\right)\,,\qquad I:=\int_{\er}\omega M\ds\,,\qquad \xi:=\sqrt{\frac{\omega}{I}}\,.
$$
Since $\omega(s)\leq e^{\eps s_0}e^{-(2\gamma+\eps)s}$, the integral $I$ is finite by the very definition of $\gamma$, and it is positive as $u$ is not constant. The weights $\xi$ are essentially of the form $e^{-\gamma s}$, but they are slightly damped at infinity; the parameters will be chosen in such a way that the damping is not felt.
\begin{lemma}\label{l.7}
There exist sequences $\{\eps_i\}\subset (0,1]$ and $\{s_i\}\subset (1,\infty)$ such that the corresponding weights $\xi\equiv \xi_i$, defined via \trif{defweight}, satisfy
\eqn{weight}
$$
\int_{\er}\xi^2M\ds=1\,,\qquad \int_{\er}\xi^2\, \EE\snr{H^*}^2\ds\leq c\,,\qquad \lim_{i\to \infty}\, \int_{\er}\snr{\xi'+\gamma \xi}^2M\ds=0\,,
$$
where $c\equiv c(N,t)$ is independent of $i$.
\end{lemma}
\begin{proof}
The first relation in \rif{weight} holds for every choice of the parameters, by the definition of $\xi$. For the second one, by \rif{hessgauss} and a change of variable we have
$$
\int_{\er}\xi(s)^2\, \EE\snr{H^*(s,\cdot)}^2\ds\leq c\int_{\er}\xi(s-\log 2)^2M(s)\ds\,.
$$
Since $\chi$ is nondecreasing and $s\mapsto \sqrt{1+(s-s_0)^2}$ is $1$-Lipschitz, we have $\omega(s-\log 2)\leq 2^{2\gamma+\eps}\omega(s)\leq 8\, \omega(s)$ for every $s$, and the second relation in \rif{weight} follows from the first one, again for every choice of the parameters. We pass to the third relation. Writing $\psi(s):=\sqrt{1+(s-s_0)^2}$, so that $\snr{\psi'}\leq 1$, and differentiating $\xi=I^{-1/2}\chi \exp(-\gamma s-\eps\psi/2)$ as a product, we find
$$
\xi'+\gamma\xi=I^{-1/2}\chi'\exp\left(-\gamma s-\frac{\eps\psi}{2}\right)-\frac{\eps\psi'}{2}\,\xi\,.
$$
Note that no division by $\chi$ occurs. Since $\chi'$ is supported in $[0,1]$, where $\psi(s)\geq s_0-s$, and $\eps\leq 1$, using the first relation in \rif{weight} we obtain
\eqn{weight3}
$$
\int_{\er}\snr{\xi'+\gamma \xi}^2M\ds\leq \frac{\eps^2}{2}+\frac{2e^{-\eps s_0}}{I}\int_0^1\snr{\chi'}^2e^{(1-2\gamma)s}M(s)\ds\,.
$$
We now keep $\eps$ fixed and let $s_0\to \infty$. Then $e^{\eps s_0}\omega(s)\to \chi(s)^2e^{-(2\gamma-\eps)s}$ for every $s$, and the integral of the limit against $M$ diverges, by the definition of $\gamma$ in \rif{defgamma}. Fatou's lemma then gives $e^{\eps s_0}I\to \infty$, so that the last term in \rif{weight3} tends to zero as $s_0\to \infty$. Therefore, taking $\eps_i:=1/i$ and then $s_i$ large enough to make the last term in \rif{weight3} smaller than $1/i$, the proof is complete.
\end{proof}
From now on $\xi\equiv \xi_i$ denotes a weight from Lemma \ref{l.7}, and all the quantities built on it depend on $i$, although this is not indicated in the notation. We shall denote by $\texttt{o}(1)$ any quantity that tends to zero as $i\to \infty$; all the constants denoted by $c$ are independent of $i$.

\subsection{Step 3: Hermite expansion and the scale identity}\label{gau3} We define the mean-free function
\eqn{defU}
$$
U:=\xi\left(U^*-\EE U^*\right)\,,\qquad \mbox{so that}\qquad g:=D_yU=\xi g^*\,,\qquad H:=D^2_yU=\xi H^*\,.
$$
From now on, and until the end of Section \ref{gausec}, $\nr{\cdot}$ and $\langle \cdot,\cdot\rangle$ denote the norm and the scalar product of $L^2(\er\times \erN;{\rm d}s\otimes \nu)$, the Euclidean scalar product being used for tensor valued functions. By \rif{weight} we have
\eqn{norms}
$$
\nr{g}=1\qquad \mbox{and}\qquad \nr{H}\leq c\,.
$$
Where $g\not=0$ we let $e:=g/\snr{g}$, and elsewhere we let $e$ be any fixed unit vector; we then set
\eqn{defPZ}
$$
P:=e\cdot He\,,\qquad Z:=\cN U=y\cdot g-\tr\, H\,,
$$
where $\cN$ is the Ornstein-Uhlenbeck operator in \rif{defOU}, acting in the variable $y$. Lemma \ref{l.5}, applied to $U^*(s,\cdot)$, yields that $H=0$ almost everywhere on $\{g=0\}$ and that $\tr\, H=-tP$ on $\{g\not=0\}$; this is \rif{hess2}. Therefore
\eqn{normeq}
$$
\tr\, H=-tP\,,\qquad y\cdot g=Z-tP\qquad \mbox{hold almost everywhere}\,,
$$
and, in particular, both $H$ and $Z$ vanish almost everywhere on $\{g=0\}$. The second identity in \rif{normeq} is the form of the equation we are going to use. In the linear case $t=0$ it says that $U$ is harmonic exactly when $y\cdot D_yU$ equals $\cN U$, and the argument that follows is a quantified, perturbed version of the fact that the two operators $y\cdot D_y$ and $\cN$ act as the multiplication by the degree on homogeneous polynomials and on Hermite polynomials, respectively.

According to Lemma \ref{l.6}, at each fixed $s$ a subscript $k$ denotes the orthogonal projection in $L^2(\nu)$ onto the Hermite polynomials of total degree $k$ in $y$; for instance, $U^*_k(s,\cdot)$ is the projection of $U^*(s,\cdot)$ and $U_k=\xi U^*_k$ for $k\geq 1$, while $U_0=0$. By \rif{gaussgrowth} and \rif{hessgauss} we have $U^*(s,\cdot)\in W^{2,2}(\nu)$ for every $s$, and Lemma \ref{l.6} and \rif{norms} then give
\eqn{pars}
$$
\left\{
\begin{array}{c}
\displaystyle Z_k=kU_k \,, \qquad H_{k-2}=D^2_yU_k\,,\qquad \nr{g}^2=\sum_{k\geq 1}k\nr{U_k}^2=1\,, \\ [16pt]\displaystyle
\nr{H}^2=\sum_{k\geq 2}k(k-1)\nr{U_k}^2\leq c\,,\qquad \nr{Z}^2=\sum_{k\geq 1}k^2\nr{U_k}^2=\nr{g}^2+\nr{H}^2\,.
\end{array}\right.
$$
In particular, $U$ and $Z$ belong to $L^2$ with bounds independent of $i$, and so does $P$, since $\snr{P}\leq \snr{H}$.

We now differentiate with respect to the scale. From the definition in \rif{defstar} we have
$$
\partial_sU^*=y\cdot D_yU^*-U^*\,.
$$
By \rif{gaussgrowth} we can differentiate under the expectation sign, so that projections commute with $\partial_s$. Using also the second identity in \rif{normeq} and \rif{pars}, for every $k\geq 1$ we find
$$
\partial_sU_k=\xi'U^*_k+(y\cdot g)_k-U_k=\xi'U^*_k+(k-1)U_k-tP_k\,.
$$
Note that the mean subtracted in \rif{defU} only contributes to degree zero. Reorganizing the terms, we arrive at the basic identity
\eqn{scale}
$$
tP_k=(k-1-\gamma)U_k-\partial_sU_k+E_k\,,\qquad E_k:=(\xi'+\gamma\xi)U^*_k\,,\qquad k\geq 1\,.
$$
The functions $E_k$ are error terms. Indeed, the Gaussian Poincar\'e inequality in Lemma \ref{l.6}(i) and the last relation in \rif{weight} give
\eqn{errors}
$$
\sum_{k\geq 1}\nr{E_k}^2=\int_{\er}\snr{\xi'+\gamma\xi}^2\, \EE\snr{U^*-\EE U^*}^2\ds\leq \int_{\er}\snr{\xi'+\gamma\xi}^2M\ds=\texttt{o}(1)\,.
$$
By \rif{pars} and \rif{errors}, identity \rif{scale} implies that $\sum_k\nr{\partial_sU_k}^2\leq c$. In particular, for every $k\geq 1$ the function $s\mapsto \nr{U_k(s,\cdot)}_{L^2(\nu)}^2$ belongs to $W^{1,1}(\er)$, with derivative $2\EE[U_k\partial_sU_k]$; hence it has zero limits at $\pm \infty$ and its derivative has zero integral. This means that
\eqn{orth}
$$
\langle U_k,\partial_sU_k\rangle =0\qquad \mbox{holds for every $k\geq 1$}\,.
$$

\subsection{Step 4: A first estimate}\label{gau4} Here we record the information that can be obtained from \rif{scale} by simply taking norms. By \rif{orth}, for every $k\geq 1$ we have
\eqn{normsk}
$$
(k-1-\gamma)^2\nr{U_k}^2\leq (k-1-\gamma)^2\nr{U_k}^2+\nr{\partial_sU_k}^2=\nr{tP_k-E_k}^2\,.
$$
Moreover, by \rif{pars}, \rif{errors} and $\snr{P}\leq \snr{H}$, we have
\eqn{sumPE}
$$
\sum_{k\in \mathcal I}\nr{tP_k-E_k}^2\leq t^2\sum_{k\in \mathcal I}\nr{P_k}^2+\texttt{o}(1)\qquad \mbox{for every set of indices $\mathcal I\subset \mathbb N$}\,.
$$
Since $k\mapsto k(k-1)/(k-1-\gamma)^2$ is decreasing for $k\geq 3$, and $\gamma<1$ by \rif{gammabounds}, from \rif{normsk} and \rif{sumPE} we obtain
$$
\sum_{k\geq 3}k(k-1)\nr{U_k}^2\leq \frac{6}{(2-\gamma)^2}\sum_{k\geq 3}\nr{tP_k-E_k}^2\leq 6t^2\sum_{k\geq 3}\nr{P_k}^2+\texttt{o}(1)\,.
$$
Using this last inequality together with $\nr{P}^2\leq \nr{H}^2$ and \rif{pars}, we conclude with
\eqn{lowP}
$$
\sum_{k=0}^2\nr{P_k}^2+(1-6t^2)\sum_{k\geq 3}\nr{P_k}^2\leq 2\nr{U_2}^2+\texttt{o}(1)\,.
$$
Note that $6t^2<1$, as $t\leq 39/100$. Two consequences follow. First
\eqn{U2low}
$$
\liminf_{i\to \infty}\, \nr{U_2}>0\,.
$$
Indeed, if $\nr{U_2}\to 0$ along a subsequence, then \rif{lowP} gives $\nr{P}\to 0$ and the inequality in the last but one display gives $\nr{H}\to 0$. Taking $k=1$ in \rif{normsk}, and using \rif{sumPE} and $\gamma>0$, we also get $\nr{U_1}\to 0$. But then $\nr{g}^2\leq \nr{U_1}^2+\nr{H}^2\to 0$ by \rif{pars}, and this contradicts \rif{norms}. Second, taking $k=2$ in \rif{normsk} and using \rif{sumPE} and \rif{lowP} we have
$$
(1-\gamma)^2\nr{U_2}^2\leq t^2\nr{P_2}^2+\texttt{o}(1)\leq 2t^2\nr{U_2}^2+\texttt{o}(1)\,,
$$
so that, dividing by $\nr{U_2}^2$ and using \rif{U2low}, we conclude with
\eqn{coarse}
$$
\gamma\geq 1-\sqrt{2}\, t\,.
$$
This is a first, coarse lower bound on the growth rate of nonaffine solutions. It is not sufficient for our purposes, since the loss $\sqrt{2}\,t$ is larger than $1-1/(1+t)$, which is the largest loss we can afford in view of \rif{betagap}. On the other hand, \rif{lowP} shows that the components of degree at least three are harmless, and that the remaining difficulty is concentrated in the quadratic part. To proceed, we have to exploit the fact that $P$ is the Hessian evaluated in the direction of the gradient, rather than using the bound $\snr{P}\leq \snr{H}$.

\subsection{Step 5: A matrix test retaining the gradient direction}\label{gau5} We consider a symmetric matrix valued field $B\equiv B(s,y)$ such that both $B$ and $D_yB$ are square integrable with respect to ${\rm d}s\otimes \nu$. In the next step we shall require $D_yB$ to be symmetric in all three indices, and eventually $B$ will be chosen in terms of $H$; for the moment we write $D\equiv D_y$ and set
\eqn{defW}
$$
W:=e\cdot Be\,,\qquad \Theta:=\snr{g}\, e\otimes e\otimes e\,,\qquad c_{X}:=P_eXe\,,\qquad S_{X}:=P_eXP_e\,,
$$
where $X$ is any symmetric matrix and, we recall, $P_e=\Id-e\otimes e$. Thus $\Theta=0$ where $g=0$, and
\eqn{decomp}
$$
\snr{X}^2=(e\cdot Xe)^2+2\snr{c_X}^2+\snr{S_X}^2\,,\qquad Xe\cdot Ye=(e\cdot Xe)(e\cdot Ye)+c_X\cdot c_Y
$$
hold for symmetric matrices $X,Y$. The integration by parts formula we need is
\eqn{contr}
$$
\langle W,Z\rangle =2\langle c_B,c_H\rangle +\langle \Theta,DB\rangle\,.
$$
Formally, this follows from Lemma \ref{l.6}(iii), which gives $\langle W,Z\rangle =\langle DW,g\rangle$: when differentiating $W$, the two copies of $e$ produce the first term in the right-hand side of \rif{contr}, as $De=P_eH/\snr{g}$ where $g\not=0$, and differentiating $B$ gives the second one. To justify the computation we first take $B$ smooth and compactly supported in $y$, and consider, for $\epsilon>0$
$$
W_{\epsilon}:=\frac{g\cdot Bg}{\snr{g}^2+\epsilon}\,,\qquad DW_{\epsilon}\cdot g=\frac{2Bg\cdot Hg+DB[g,g,g]}{\snr{g}^2+\epsilon}-\frac{2(g\cdot Bg)(g\cdot Hg)}{(\snr{g}^2+\epsilon)^2}\,.
$$
Lemma \ref{l.6}(iii) gives $\langle W_{\epsilon},Z\rangle =\langle DW_{\epsilon},g\rangle$. As $\epsilon\to 0$, by \rif{decomp} the right-hand side in the last display converges to $2c_B\cdot c_H+\Theta:DB$ on $\{g\not=0\}$, and it vanishes almost everywhere on $\{g=0\}$, where $H=0$. Moreover, the terms in which $g$ is differentiated are bounded by $4\snr{B}\snr{H}$ and the one in which $B$ is differentiated by $\snr{g}\snr{DB}$, and all these functions are integrable. Finally, $W_{\epsilon}\to W$ on $\{g\not=0\}$ with $\snr{W_{\epsilon}}\leq \snr{B}$, and the possible lack of convergence on $\{g=0\}$ is immaterial, since $Z$ vanishes there. Dominated convergence then gives \rif{contr} for smooth $B$, and the general case follows by density, as all the terms in \rif{contr} are continuous with respect to the norm $\nr{B}+\nr{DB}$ by \rif{norms} and \rif{pars}.

Next, we denote by
\eqn{defm}
$$
m\equiv m(B):=\frac{\lambda_{\max}(B)+\lambda_{\min}(B)}{2}\qquad \mbox{and}\qquad \mathfrak{d}\equiv \mathfrak{d}(B):=\frac{\lambda_{\max}(B)-\lambda_{\min}(B)}{2}
$$
the midpoint and the half-width of the spectrum of $B$, respectively. Then $\mathfrak{d}$ is the operator norm of $B-m\Id$ and, since the dimension is at least two, $\lambda_{\max}(B)^2+\lambda_{\min}(B)^2=2m^2+2\mathfrak{d}^2\leq \snr{B}^2$. It follows that
$$
\snr{c_B}^2=\snr{(B-m\Id)e}^2-(W-m)^2\leq \frac{\snr{B}^2}{2}-m^2-(W-m)^2
$$
and therefore, by \rif{decomp}
\eqn{SB}
$$
\snr{S_B}^2=\snr{B}^2-W^2-2\snr{c_B}^2\geq W^2-4mW+4m^2=(W-2m)^2\,.
$$
This lower bound on the part of $B$ which is transversal to the gradient is the piece of information that will survive the minimization of Step 7. We now introduce a positive parameter $\tx$, that will be chosen in Step 8, and the related quantities
\eqn{deflambda}
$$
\lambda:=\frac{(\tx+1)^2}{2\tx}\,,\qquad \mu:=\frac{\tx}{2}\,,\qquad \kappa:=\frac{\tx}{2\lambda}\,,\qquad \delta:=\mu-\lambda\kappa^2=\frac{\tx(2\tx+1)}{2(\tx+1)^2}>0\,.
$$
We claim that
\eqn{square}
$$
\lambda\nr{H}^2-\tx\langle H,B\rangle +\mu\nr{B}^2+\langle \Theta,DB\rangle \geq \lambda\nr{P}^2-\langle \tx P-Z,W\rangle+\mu\nr{W}^2+\delta\nr{W-2m}^2\,.
$$
Indeed, since $2\lambda\kappa=\tx$, completing the square and using \rif{decomp} for $H-\kappa B$ and $B$, pointwise we have
\begin{flalign*}
\lambda\snr{H}^2-\tx H:B+\mu\snr{B}^2&=\lambda\snr{H-\kappa B}^2+\delta\snr{B}^2\\
&\geq \left[\lambda(P-\kappa W)^2+\delta W^2\right]+\left[2\lambda\snr{c_H-\kappa c_B}^2+2\delta \snr{c_B}^2\right]+\delta\snr{S_B}^2\,.
\end{flalign*}
The first term in square brackets equals $\lambda P^2-\tx PW+\mu W^2$. By \rif{SB}, the last term is at least $\delta(W-2m)^2$. As for the mixed part, since $\lambda\kappa^2+\delta=\mu$ and $(\tx+1)^2=2\lambda\tx$, we have
$$
2\lambda\snr{c_H-\kappa c_B}^2+2\delta \snr{c_B}^2=2\lambda\snr{c_H}^2-2\tx c_H\cdot c_B+\tx\snr{c_B}^2=2\lambda\left|c_H-\frac{\tx+1}{2\lambda}c_B\right|^2+2c_H\cdot c_B\geq 2c_H\cdot c_B\,.
$$
This explains the choice of $\lambda$ in \rif{deflambda}: it makes the remainder of the mixed part exactly equal to the quantity appearing in \rif{contr}. Integrating the above inequalities and using \rif{contr} to replace $2\langle c_H,c_B\rangle$ by $\langle W,Z\rangle-\langle \Theta, DB\rangle$, we arrive at \rif{square}. Note that this is the point where the direction of the gradient enters the estimates.

\subsection{Step 6: The midpoint of the extreme eigenvalues}\label{gau6} From now on we assume that $DB$ is symmetric in all three indices. We choose, in a measurable way, a pair of orthonormal eigenvectors of $B$ relative to $\lambda_{\max}(B)$ and $\lambda_{\min}(B)$ (two orthonormal vectors in the eigenspace when the two eigenvalues coincide), and denote by $\Pi$ the orthogonal projection onto the plane they span; such a choice can be made, for instance, by projecting a fixed basis onto the eigenspaces and applying Gram-Schmidt in the first admissible order. For third-order tensors $T$ which are symmetric in all indices, we define the vector
$$
(\cR T)_l:=\frac12\sum_{i,j}\Pi_{ij}T_{ijl}\,.
$$
Then, with $m$ being defined in \rif{defm}, it holds that
\eqn{Dm}
$$
Dm=\cR(DB)\qquad \mbox{almost everywhere}\,.
$$
The possible multiplicity of the eigenvalues requires some care. We restrict $B$ to almost every line parallel to a coordinate axis. There the extreme eigenvalues are absolutely continuous, being Lipschitz functions of a symmetric matrix. At a point of differentiability we keep fixed a unit eigenvector $\mathrm{v}$ relative to $\lambda_{\max}(B)$ while moving along the line: the Rayleigh quotient $\mathrm{v}\cdot B\mathrm{v}$ touches $\lambda_{\max}(B)$ from below at that point, so that the two derivatives agree. This holds for every extremal eigenvector at that point, and similarly for $\lambda_{\min}(B)$; adding the two derivatives gives \rif{Dm}.

Let $q:=\snr{\Pi e}^2\in [0,1]$. We now introduce further parameters $\tv>0$, $0<\trr<3$, $\tb\in \er$ and $0<\thh\leq 1$, and set $\rho:=\trr\tv$. We claim that
\eqn{midpoint}
$$
\thh\, \Theta:DB\leq \tv\snr{DB}^2-\rho\snr{Dm}^2+\tb\, g\cdot Dm+\frac{Y(q)}{4\tv}\snr{g}^2
$$
holds almost everywhere, where
\eqn{defY}
$$
Y(q):=\thh^2+\frac{q}{1-\trr/3}\left(\frac{\trr\thh^2q^2}{4}-\tb\thh q+\frac{\tb^2}{3}\right)+\frac{1-q}{1-\trr/6}\left(\frac{\trr\thh^2q^2}{4}-\tb\thh q+\frac{\tb^2}{6}\right)\,.
$$
For the proof, we regard $\cR$ as a linear operator from the space of symmetric third-order tensors to $\erN$. A direct computation gives
\eqn{RR}
$$
\cR\Theta=\frac{q}{2}\,g\,,\qquad (\cR^*z)_{ijl}=\frac16\left(\Pi_{ij}z_l+\Pi_{il}z_j+\Pi_{jl}z_i\right)\,,\qquad \cR\cR^*=\frac{\Id+\Pi}{6}\,.
$$
In the last identity, the term with $\Pi_{ij}z_l$ contributes $(\tr\, \Pi)z/12=z/6$, and each of the other two contributes $\Pi z/12$, since $\Pi^2=\Pi$. Thus $\cR\cR^*$ has eigenvalue $1/3$ on the range of $\Pi$ and $1/6$ on its orthogonal complement; in particular, as $\trr<3$, the operator $\Id-\trr\cR^*\cR$ is positive definite. Therefore the maximum over symmetric tensors $T$ of
$$
\left(\thh\Theta-\tb\cR^*g\right):T-\tv\left(\snr{T}^2-\trr\snr{\cR T}^2\right)
$$
equals $(4\tv)^{-1}$ times the quadratic form of $(\Id-\trr\cR^*\cR)^{-1}$ evaluated at $\thh\Theta-\tb\cR^*g$. To compute it we use the identity
$$
(\Id-\trr\cR^*\cR)^{-1}=\Id+\trr\cR^*(\Id-\trr\cR\cR^*)^{-1}\cR
$$
and \rif{RR}, that give $\cR(\thh\Theta-\tb\cR^*g)=\thh qg/2-\tb(\Id+\Pi)g/6$ and
$$
\snr{\thh\Theta-\tb\cR^*g}^2=\thh^2\snr{g}^2-\tb\thh q\snr{g}^2+\frac{\tb^2}{6}\, g\cdot(\Id+\Pi)g\,.
$$
We decompose $g$ along the two eigenspaces of $\cR\cR^*$; the squared lengths of the two components are $q\snr{g}^2$ and $(1-q)\snr{g}^2$, respectively. On the eigenspace relative to the eigenvalue $a\in \{1/3,1/6\}$, the contribution to the quadratic form, in addition to $\thh^2$ and per unit of squared length, is
$$
-\tb\thh q+\tb^2a+\frac{\trr(\thh q/2-\tb a)^2}{1-\trr a}=\frac{\trr\thh^2q^2/4-\tb\thh q+\tb^2a}{1-\trr a}\,.
$$
Summing up, the maximum equals $Y(q)\snr{g}^2/(4\tv)$, and \rif{midpoint} follows by taking $T=DB$ and recalling \rif{Dm}; when $g=0$ the inequality is trivial, as $\trr<3$.

\subsection{Step 7: Parity, and the elimination of the matrix}\label{gau7} Let $Y_{\star}$ be any number such that
\eqn{Ystar}
$$
Y(q)\leq Y_{\star}\qquad \mbox{for every $q\in [0,1]$}\,.
$$
Inequality \rif{midpoint} takes care of the fraction $\thh$ of the tensor pairing $\langle \Theta,DB\rangle$. For the remaining part, when $\thh<1$, we separate even and odd functions of $y$, denoting the corresponding parts by the subscripts ${\rm ev}$ and ${\rm od}$. With a slight abuse of notation, the map
$$
\Theta(z):=\frac{z\otimes z\otimes z}{\snr{z}^2} \quad \mbox{for $z\not=0$}\,,\qquad \Theta(0):=0\,,
$$
is odd and Lipschitz continuous with constant $\sqrt{3}$; indeed, its differential at $z\not=0$ maps a vector with parallel and perpendicular components $\zeta_{\parallel}$ and $\zeta_{\perp}$ with respect to $z$ into a tensor whose squared norm is $\snr{\zeta_{\parallel}}^2+3\snr{\zeta_{\perp}}^2$, and segments through the origin are dealt with by continuity. Since $\Theta=\Theta(g)$, comparing $g(s,y)$ with $-g(s,-y)$, and recalling that $\snr{\Theta}=\snr{g}$, we get
\eqn{evod}
$$
\nr{\Theta_{\rm ev}}^2\leq 3\nr{g_{\rm ev}}^2\,,\qquad \nr{\Theta_{\rm ev}}^2+\nr{\Theta_{\rm od}}^2=\nr{g}^2\,.
$$
Differentiation reverses parity, so that $\langle \Theta,DB\rangle =\langle \Theta_{\rm od},D(B_{\rm ev})\rangle+\langle \Theta_{\rm ev},D(B_{\rm od})\rangle$. With $\tl\geq \tL>0$ being two more parameters, we apply Young's inequality to the two pairings separately, and then \rif{evod}, to obtain
\begin{flalign}\label{young}
\notag (1-\thh)\langle \Theta,DB\rangle & \leq \tl\nr{D(B_{\rm ev})}^2+\tL\nr{D(B_{\rm od})}^2+\frac{(1-\thh)^2}{4}\left[\frac{\nr{\Theta_{\rm od}}^2}{\tl}+\frac{\nr{\Theta_{\rm ev}}^2}{\tL}\right]\\
& \leq \tl\nr{D(B_{\rm ev})}^2+\tL\nr{D(B_{\rm od})}^2+\frac{(1-\thh)^2}{4}\left[\frac{\nr{g}^2}{\tl}+3\left(\frac{1}{\tL}-\frac{1}{\tl}\right)\nr{g_{\rm ev}}^2\right]\,.
\end{flalign}
By Lemma \ref{l.6}, the gradient of a component of odd degree of $U$ is even; therefore $\nr{g_{\rm ev}}^2=\sum_{k \ {\rm odd}}k\nr{U_k}^2$ and the extra cost in \rif{young} only occurs at odd degrees. Accordingly, we set
\eqn{defVC}
$$
V_k:=\tv+\begin{cases}\, \tl& \mbox{if $k$ is even}\\ \, \tL& \mbox{if $k$ is odd}\,,\end{cases}\qquad C_k:=\frac{Y_{\star}}{4\tv}+\frac{(1-\thh)^2}{4}\left[\frac{1}{\tl}+3\left(\frac{1}{\tL}-\frac{1}{\tl}\right)\mathbf{1}_{\{k \ {\rm odd}\}}\right]\,,
$$
with the agreement that, when $\thh=1$, this step is skipped and $V_k:=\tv$, $C_k:=Y_{\star}/(4\tv)$ for every $k$. We index the Hermite components of $B$ so that $B_{k-2}$ is paired with $H_{k-2}=D^2U_k$; by Lemma \ref{l.6} we have $\nr{D(B_{k-2})}^2=(k-2)\nr{B_{k-2}}^2$ and $\langle Dm,g\rangle =\langle m,Z\rangle$. Integrating \rif{midpoint}, adding \rif{young} and using \rif{Ystar} and \rif{pars}, we conclude with
\eqn{parity}
$$
\langle \Theta,DB\rangle \leq \sum_{k\geq 2}V_k(k-2)\nr{B_{k-2}}^2+\sum_{k\geq 1}kC_k\nr{U_k}^2-\rho\nr{Dm}^2+\tb\langle m,Z\rangle\,.
$$

We now insert \rif{parity} in the left-hand side of \rif{square} and move the two terms containing $m$ to the right-hand side. Recalling \rif{pars}, this gives
\begin{flalign}\label{presum}
\notag & \sum_{k\geq 2}\left[\lambda\nr{H_{k-2}}^2-\tx\langle H_{k-2},B_{k-2}\rangle +(\mu+V_k(k-2))\nr{B_{k-2}}^2\right]+\sum_{k\geq 1}kC_k\nr{U_k}^2\\
& \qquad \geq \lambda\nr{P}^2-\langle \tx P-Z,W\rangle+\mu\nr{W}^2+\delta\nr{W-2m}^2+\rho\nr{Dm}^2-\tb\langle m,Z\rangle\,.
\end{flalign}
This holds for every admissible field $B$. We choose
\eqn{sceltaB}
$$
B:=D^2_y\Big(\sum_{k\geq 2}\frac{\tx}{2(\mu+V_k(k-2))}\, U_k\Big)\,,\qquad \mbox{that is}\qquad B_{k-2}=\frac{\tx}{2(\mu+V_k(k-2))}\, H_{k-2}\,,
$$
which minimizes the left-hand side of \rif{presum} separately on each degree. The coefficients in \rif{sceltaB} are bounded and decay like $1/k$, hence $B$ and $DB$ are square integrable by \rif{pars}. Moreover, $B$ is a Hessian with respect to $y$, and this is where the complete symmetry of $DB$ comes from; note that no assumption is needed on how the eigenvectors of $B$, or the function $m$, interact with the Hermite decomposition. With this choice, and using $\nr{H_{k-2}}^2=k(k-1)\nr{U_k}^2$, the left-hand side of \rif{presum} becomes
\eqn{lhs}
$$
\sum_{k\geq 1}\left[\left(\lambda-\frac{\tx^2}{4(\mu+V_k(k-2))}\right)k(k-1)+kC_k\right]\nr{U_k}^2\,,
$$
where the whole first term is understood to be zero for $k=1$.

We pass to the right-hand side of \rif{presum}, which splits along the Hermite degrees, too. We set
\eqn{defDk}
$$
D_k:=4\delta+\rho k\,,\qquad \Delta_k:=\mu D_k+\delta\rho k\,,\qquad F:=4(\mu+\delta)\,.
$$
At degree $k\geq 0$, and for fixed $P_k,Z_k$, the right-hand side of \rif{presum} is a quadratic function of the pair $(W_k,m_k)$, with matrix and linear coefficient given by
$$
\begin{pmatrix}\mu+\delta&-2\delta\\-2\delta&D_k\end{pmatrix}\qquad \mbox{and}\qquad -\binom{\tx P_k-Z_k}{\tb Z_k}\,,
$$
respectively. The determinant of the matrix is $\Delta_k>0$. Treating $W_k$ and $m_k$ as free variables can only lower the right-hand side, whose contribution at degree $k$ is therefore at least
\eqn{rhsk}
$$
\lambda\nr{P_k}^2-\frac{1}{4\Delta_k}\left[D_k\nr{\tx P_k-Z_k}^2+4\delta\tb\langle \tx P_k-Z_k,Z_k\rangle+\tb^2(\mu+\delta)\nr{Z_k}^2\right]\,.
$$
In \rif{rhsk} the coefficient of $\nr{P_k}^2$ is $\lambda-\tx^2D_k/(4\Delta_k)\geq \lambda-\tx^2/(4\mu)>0$; in particular, the term of degree zero, for which $Z_0=0$, is nonnegative and can be dropped. For $k\geq 1$ we use $Z_k=kU_k$ and \rif{scale}, that is $P_k=a_kU_k-\partial_sU_k/t+E_k/t$, where
\eqn{defak}
$$
a_k:=\frac{k-1-\gamma}{t}\,.
$$
The coefficients of the quadratic form in \rif{rhsk} are bounded uniformly with respect to $k$, while $\sum_k\nr{P_k}^2$ and $\sum_k\nr{Z_k}^2$ are bounded by \rif{pars}; therefore, by \rif{errors}, neglecting the terms $E_k$ produces a total error which is $\texttt{o}(1)$. Moreover, the terms which are linear in $\partial_sU_k$ vanish by \rif{orth}, and the term which is quadratic in $\partial_sU_k$ has a nonnegative coefficient and can be discarded. All in all, the right-hand side of \rif{presum} is at least
$$
\sum_{k\geq 1}\left\{\lambda a_k^2-\frac{1}{4\Delta_k}\left[D_k(\tx a_k-k)^2+4\delta\tb k(\tx a_k-k)+\tb^2k^2(\mu+\delta)\right]\right\}\nr{U_k}^2-\texttt{o}(1)\,.
$$
Comparing with \rif{lhs} and multiplying by $F$, we have proved that
\eqn{sum}
$$
\sum_{k\geq 1}Q_k(a_k)\nr{U_k}^2\leq \texttt{o}(1)\,,
$$
where, for $a\in \er$ and $k\geq 1$, we have set
\eqn{polynomial}
$$
\left\{
\begin{array}{c}
\displaystyle
Q_k(a):=\lambda Fa^2-FkC_k-B_k^{\circ}k(k-1)\\ [8pt]\displaystyle
\qquad \qquad \qquad -\frac{F}{4\Delta_k}\left[D_k(\tx a-k)^2+4\delta\tb k(\tx a-k)+\tb^2k^2(\mu+\delta)\right]\\ [14pt]\displaystyle
B_k^{\circ}:=\lambda F-\frac{F\tx^2}{4(\mu+V_k(k-2))}\,,
\end{array}\right.
$$
again with the agreement that the term involving $B_k^{\circ}$ is zero when $k=1$.

\subsection{Step 8: Seven polynomial tests and conclusion}\label{gau8} In view of \rif{sum}, and of $\sum_kk\nr{U_k}^2=1$, which is in \rif{pars}, Proposition \ref{p.2} follows if we show that the parameters $\tx,\tv,\trr,\tb,\thh,\tl,\tL$ and $Y_{\star}$ can be chosen in such a way that \rif{Ystar} holds and
\eqn{toprove}
$$
Q_k(a_k)\geq \frac{k}{1000}\qquad \mbox{holds for every $k\geq 1$}\,,
$$
whatever the value of $\gamma$ compatible with \rif{gammabounds} and \rif{coarse} is. Indeed, \rif{sum} and \rif{toprove} give $1/1000\leq \texttt{o}(1)$, which is impossible when the index $i$ of the weights is large. The information on $a_k$ in \rif{defak} is
\eqn{rangea}
$$
a_1\leq -\frac{1}{t}+\sqrt{2}\,,\qquad a_k\geq \frac{k-2}{t}+\frac{1-\beta(t)}{t}\quad \mbox{for $k\geq 2$}\,,
$$
by \rif{coarse} and \rif{gammabounds}, respectively. We distinguish two cases, according to which of the two quantities realizes the minimum in the definition of $\beta(t)$ in \rif{beta}. In the following all the decimal numbers are understood as exact rationals, and we set
$$
\mathfrak{c}:=\frac{7193}{10000}\,,\qquad \mathfrak{g}:=\frac{\sqrt{5}-1}{2}\,,\qquad \mbox{so that}\qquad \frac{1-\beta(t)}{t}=\min\left\{\mathfrak{c}\,,\ \mathfrak{g}+\frac{6}{5}\,t^2\right\}\,.
$$
The substitutions described below remove both the unbounded degree $k$ and the unknown growth rate $\gamma$, and reduce \rif{toprove} to checking the signs of the coefficients of seven polynomials. The computations can be repeated using only integer and rational operations; the details, and the way denominators are cleared, are reported in Appendix \ref{appA}.

\emph{First case: $(1-\beta(t))/t=\mathfrak{c}$.} We take
$$
(\tx,\tv,\trr,\tb,\thh,\tl,\tL)=(27.79,\, 4.65,\, 1.9,\, 0.46,\, 0.85,\, 0.5,\, 0.2)\,.
$$
Substituting in \rif{defY} gives
$$
Y(q)=\frac{3(521645q^3+9690q^2-518880q+930996)}{3608000}\leq \frac{69033}{88000}=:Y_{\star}\qquad \mbox{for $q\in [0,1]$}\,,
$$
since the difference $Y_{\star}-Y(q)$ factors as
$$
\frac{3(1-q)}{721600}\left(104329q^2+106267q+2491\right)\,.
$$
As $t\leq 39/100$, from \rif{rangea} we have
$$
a_1\leq -\frac{100}{39}+\sqrt{2}<-\frac{11}{10}\qquad \mbox{and}\qquad a_k\geq \frac{100}{39}(k-2)+\mathfrak{c}\quad \mbox{for $k\geq 2$}\,.
$$
Accordingly, we use $a=-11/10-z$ for $k=1$, and $a=100(k-2)/39+\mathfrak{c}+z$ otherwise, where $z\geq 0$ is a new variable. We treat separately $k=1$, $k=2$, $k=3+j$ with the constants \rif{defVC} of the odd degrees, and $k=4+j$ with the constants of the even degrees; once the constants have been fixed in this way, we may allow all real values $j\geq 0$. Clearing the positive denominators in $Q_k(a)-k/1000$ gives four polynomials in $j$ and $z$, having $3$, $3$, $12$ and $12$ nonzero coefficients, respectively. All the coefficients are positive, and in each case the constant term is positive. This proves \rif{toprove}.

\emph{Second case: $(1-\beta(t))/t=\mathfrak{g}+6t^2/5$.} In this case we necessarily have $t<1/3$, since $\mathfrak{g}+2/15>\mathfrak{c}$. We take
$$
\tx=\frac{4}{t^2}\,,\qquad \tv=\frac{2}{5t^2}\,,\qquad \trr=2\,,\qquad \tb=\frac35\,,\qquad \thh=1\,.
$$
Now \rif{defY} gives
$$
Y(q)=\frac{75q^3-15q^2-63q+109}{100}\leq \frac{109}{100}=:Y_{\star}\qquad \mbox{for $q\in [0,1]$}\,,
$$
as the difference $Y_{\star}-Y(q)$ equals $3q(21+5q-25q^2)/100$. For the three families of degrees we use
\begin{center}
\begin{tabular}{c|l}
$k$ & $a$\\ \hline
$1$ & $-1/t+3/2-z$\rule{0pt}{12pt}\\
$2$ & $\mathfrak{g}+6t^2/5+z$\\
$3+j$ & $(j+1)/t+3/5+z$
\end{tabular}
\end{center}
with $z\geq 0$ and $j\geq 0$. These ranges include $a_k$ by \rif{rangea}, $\sqrt{2}<3/2$ and $\mathfrak{g}>3/5$. In the numerators obtained by clearing the denominators as in Appendix \ref{appA}, we reduce $\mathfrak{g}^2$ to $1-\mathfrak{g}$ and divide out the positive factor $t^2$. The remaining degrees in $t$ are $12$, $14$ and $12$, respectively. We then substitute $t=\tau/(3+3\tau)$, which maps $\tau\in (0,\infty)$ onto the whole interval $t\in (0,1/3)$, and multiply by $(3+3\tau)$ raised to the corresponding degree. The three resulting polynomials in $\tau,j,z$ have $36$, $43$ and $144$ nonzero coefficients. Each coefficient is an affine function of $\mathfrak{g}$, and it is positive at both $0.618033$ and $0.618034$; these rational numbers enclose $\mathfrak{g}$, as it is seen from the sign of $\mathfrak{g}^2+\mathfrak{g}-1$ at the two points. Finally, each polynomial contains a positive term which does not depend on $j$ and $z$. Such a term may carry a positive power of $\tau$, but this is sufficient, since $\tau>0$. Again, \rif{toprove} follows.

The required lower bound holds in all cases, and the proof of Proposition \ref{p.2} is complete.

\section{A two-point maximum principle}\label{twosec}
We now turn to the range $p\geq 239/100$. In this section we fix $N\geq 3$ and $\gamma\in (0,1)$, we set
$$
K:=p-1\,,
$$
and we derive a second variation inequality for a function of two points that holds for every choice of a correlation between two triples of real random variables; this is \rif{split} below. The choice of the correlation is postponed to Section \ref{versec}. Throughout Sections \ref{twosec}-\ref{versec} the letter $\sg\in \{+1,-1\}$ indicates one of the two endpoints of a pair of points, and paired signs always refer to the same endpoint.

\subsection{The two-point function}\label{two1} Let $U$ be a $p$-harmonic function in $\erN$ such that \rif{liou} holds, and assume that $U$ is not affine. We call a point $X\in \erN$ regular if $DU(X)\not=0$; by Lemmas \ref{l.3} and \ref{l.4} the function $U$ is smooth in a neighbourhood of every regular point. At two distinct regular points $x_+,x_-$ we write
\eqn{twonot}
$$
\left\{
\begin{array}{c}
\displaystyle w_{\sg}:=\snr{DU(x_{\sg})}\,,\qquad e_{\sg}:=\frac{DU(x_{\sg})}{w_{\sg}}\,,\qquad e:=e_+\,,\qquad f:=e_-\,,\\ [14pt]\displaystyle
Z:=x_+-x_-\,,\qquad R:=\snr{Z}\,,\qquad \nu:=\frac{Z}{R}\,,\qquad x:=\frac{1-e\cdot f}{2}=\frac{\snr{e-f}^2}{4}\,.
\end{array}\right.
$$
From now on, and until the end of Section \ref{versec}, the letter $x$ alone denotes the angular quantity in \rif{twonot}, which takes values in $[0,1]$; the two points of $\erN$ always carry a subscript. For a unit vector $e$ we also set
$$
A_e:=\Id+(K-1)e\otimes e\,,
$$
so that, away from the critical set, equation \rif{ph} reads as $A_e:D^2U=0$ with $e=DU/\snr{DU}$, see \rif{nondiv}. We consider a function $L\equiv L(e,f,\nu)$ of three unit vectors of $\erN$, defined and of class $C^2$ for $e\not=f$, which is invariant under the simultaneous action of orthogonal transformations on the three vectors, and such that
\eqn{Lgrowth}
$$
c_1x^{\tau}\leq \exp L(e,f,\nu)\leq c_2x^{\tau}\qquad \mbox{for some $\tau>\gamma$}
$$
and positive constants $c_1,c_2$. We call a pair $(x_+,x_-)$ of distinct regular points admissible if $e\not=f$, and for admissible pairs we define
\eqn{quotient}
$$
\Phi(x_+,x_-):=\log(w_+w_-)+L(e,f,\nu)-2\gamma\log R\,.
$$
The exponential of $\Phi$ is comparable to $\snr{DU(x_+)}\snr{DU(x_-)}\snr{e-f}^{2\tau}\snr{x_+-x_-}^{-2\gamma}$, and it is the quantity we are going to maximize.
\begin{lemma}\label{l.8}
Let $U$ be a nonaffine $p$-harmonic function in $\erN$ such that \trif{liou} holds. Then there exists another nonaffine $p$-harmonic function in $\erN$ satisfying \trif{liou}, still denoted by $U$, for which the function $\Phi$ in \trif{quotient} attains its maximum over all admissible pairs at a pair $(x_+,x_-)$ such that $\snr{x_+-x_-}=1$.
\end{lemma}
\begin{proof} \emph{Step 1: Admissible pairs exist.} Since $U$ is not constant, regular points exist. If all nonzero gradients had the same direction $e_0$, then all derivatives of $U$ in directions orthogonal to $e_0$ would vanish everywhere, i.e., $U(X)=\phi(X\cdot e_0)$ for a function $\phi\in C^1(\er)$ with $\phi'\geq 0$. The resulting one-dimensional equation forces $\snr{\phi'}^{p-2}\phi'$, and hence $\phi'$, to be constant, so that $U$ would be affine. Therefore there exist admissible pairs.

\emph{Step 2: Normalization.} Given an admissible pair $(x_+,x_-)$ we set $\mathrm{w}:=\max\{w_+,w_-\}$ and
\eqn{normaliz}
$$
\ti U(X):=\mathrm{w}^{-1-1/\gamma}\left[U(x_++\mathrm{w}^{1/\gamma}X)-U(x_+)\right]\,,\quad \mbox{so that}\quad D\ti U(X)=\frac{DU(x_++\mathrm{w}^{1/\gamma}X)}{\mathrm{w}}\,.
$$
The function $\ti U$ is $p$-harmonic and $[D\ti U]_{0,\gamma;\erN}=[DU]_{0,\gamma;\erN}=:\Lambda_0$. The change of variables in \rif{normaliz} induces a bijection between the admissible pairs of $U$ and those of $\ti U$, and the values of the corresponding functions $\Phi$ at corresponding pairs coincide, since the two gradient lengths are divided by $\mathrm{w}$ and the distance by $\mathrm{w}^{1/\gamma}$. In the new coordinates the first point of the given pair is the origin and the larger of the two gradient lengths is equal to one. We call normalized such a configuration.

\emph{Step 3: The supremum is finite.} Let $S_*>0$ be the supremum of $\exp \Phi$ over admissible pairs. By Step 2 it is sufficient to bound $\exp \Phi$ on normalized configurations, for functions with gradient seminorm $\Lambda_0$. Since $w_{\pm}\leq 1$ and $x\leq 1$, \rif{Lgrowth} gives
\eqn{largeR}
$$
\exp \Phi\leq c_2R^{-2\gamma}\,.
$$
On the other hand, let $\ro_0>0$ be defined by $\Lambda_0(4\ro_0)^{\gamma}=1/4$, and assume $R\leq \ro_0$. Both points belong to $\overline{B_{\ro_0}}$, and at one of them the gradient has unit length; by \rif{liou} we then have $3/4\leq \snr{D\ti U}\leq 5/4$ in $B_{3\ro_0}$. Lemma \ref{l.4}, applied after scaling, gives a bound on $D^2\ti U$ in $B_{3\ro_0/2}$, depending only on $N,p,\gamma,\Lambda_0$, and, since $z\mapsto z/\snr{z}$ is Lipschitz on $\{\snr{z}\geq 3/4\}$, we find $\snr{e-f}\leq cR$. Hence $x\leq cR^2$ and, again by \rif{Lgrowth}
\eqn{smallR}
$$
\exp\Phi\leq c_2x^{\tau}R^{-2\gamma}\leq cR^{2(\tau-\gamma)}\qquad \mbox{whenever $R\leq \ro_0$}\,.
$$
By \rif{largeR} and \rif{smallR}, and since $\tau>\gamma$, we conclude that $S_*<\infty$.

\emph{Step 4: The supremum is attained.} Let $\{U_i\}$ be a sequence of normalized functions, with normalized admissible pairs $(0,X_i)$, along which $\exp\Phi\to S_*$. By \rif{largeR} and \rif{smallR} the distances $R_i=\snr{X_i}$ stay between two positive constants. Then, since $\exp\Phi\leq c_2w_+w_-x^{\tau}R^{-2\gamma}$ and $w_{\pm}, x\leq 1$, the two gradient lengths and the quantity $x$ stay away from zero along the sequence. The functions $U_i$ vanish at the origin, $\snr{DU_i(0)}\leq 1$ and $[DU_i]_{0,\gamma;\erN}=\Lambda_0$; therefore, up to subsequences, $U_i\to U_{\infty}$ in $C^1_{\loc}(\erN)$ and $X_i\to X_{\infty}$, where $U_{\infty}$ is $p$-harmonic in $\erN$ and satisfies \rif{liou}. The pair $(0,X_{\infty})$ is admissible for $U_{\infty}$, which is therefore not affine, and the corresponding value of $\exp\Phi$ is $S_*$, by continuity. On the other hand, every admissible pair of $U_{\infty}$ is admissible for $U_i$ when $i$ is large, and all the functions $U_i$ have the same supremum $S_*$; evaluating at any fixed admissible pair of $U_{\infty}$ and letting $i\to \infty$ we see that the supremum of $\exp\Phi$ relative to $U_{\infty}$ does not exceed $S_*$. Thus the maximum is attained for $U_{\infty}$.

\emph{Step 5: Unit distance.} Finally, replacing $U_{\infty}(X)$ by $U_{\infty}(\texttt{a}X)/\texttt{a}$, with $\texttt{a}>0$, leaves the gradients at corresponding points unchanged and adds the constant $2\gamma\log \texttt{a}$ to $\Phi$ at every corresponding pair. Choosing $\texttt{a}=\snr{X_{\infty}}$ the maximum is attained at a pair of points at unit distance.
\end{proof}
The dilation used in the last step will be used again in Section \ref{larsec}, in order to normalize a different distance.

\subsection{First and second variation}\label{two2} From now on $U$ and $(x_+,x_-)$ are as in Lemma \ref{l.8}, and all the quantities in \rif{twonot} are evaluated at this pair; in particular $R=1$. We denote by $\nabla$ the spherical gradient with respect to the indicated variable, and by $\cH$ the covariant Hessian of $L$ on the product of the three unit spheres, both evaluated at $(e,f,\nu)$. We set
\eqn{defH}
$$
H_{\sg}:=\frac{D^2U(x_{\sg})}{w_{\sg}}\,,\qquad a^0_{\sg}:=e_{\sg}+\nabla_{e_{\sg}}L\,,\qquad z:=2\gamma\nu-\nabla_{\nu}L\,.
$$
\begin{lemma}\label{l.9}
The stationarity conditions
\eqn{stationary}
$$
H_{\sg}a^0_{\sg}=\sg z\,,\qquad \sg\in \{+1,-1\}
$$
hold. Moreover, let $X_+,X_-$ be centred random vectors in $\erN$, taking finitely many values, such that
\eqn{covar}
$$
\EE[X_{\sg}\otimes X_{\sg}]=A_{e_{\sg}}\,,\qquad \sg\in \{+1,-1\}\,,
$$
and set $S:=X_+-X_-$ and $V:=(P_eH_+X_+,P_fH_-X_-,P_{\nu}S)$. Then
\begin{flalign}\label{variation}
\notag 0\geq Q&:=\sum_{\sg}\left\{\tr\, (H_{\sg}A_{e_{\sg}}H_{\sg})-2K\sg z\cdot H_{\sg}e_{\sg}\right\}\\
&\qquad +\EE\left[\cH[V,V]-2(\nu\cdot S)(\nabla_{\nu}L\cdot S)+2\gamma\left\{2(\nu\cdot S)^2-\snr{S}^2\right\}\right]\,.
\end{flalign}
\end{lemma}
The point of \rif{variation} is that no third derivative of $U$ appears, and that nothing is assumed on the joint law of $X_+$ and $X_-$: condition \rif{covar} is precisely what makes third derivatives disappear, via the equation.
\begin{proof} \emph{Step 1: First variation.} Let $X_+,X_-\in \erN$ be fixed vectors. The function $t\mapsto \Phi(x_++tX_+,x_-+tX_-)$ is well defined and smooth for small $\snr{t}$, and it has a maximum at $t=0$. Along this path, at $t=0$ we have
\eqn{firstder}
$$
(\log w_{\sg})'=e_{\sg}\cdot H_{\sg}X_{\sg}\,,\qquad e_{\sg}'=P_{e_{\sg}}H_{\sg}X_{\sg}\,,\qquad \nu'=P_{\nu}S\,,\qquad (\log R)'=\nu\cdot S\,,
$$
where $S=X_+-X_-$ and we used $R=1$. Since $H_{\sg}$ is symmetric and the spherical gradients are tangent, the first derivative of $\Phi$ at $t=0$ is
$$
\sum_{\sg}a^0_{\sg}\cdot H_{\sg}X_{\sg}-z\cdot (X_+-X_-)\,,
$$
and this vanishes for every choice of $X_+,X_-$ exactly when \rif{stationary} holds.

\emph{Step 2: Second variation along a line.} We suppress the index $\sg$ and write $g(t):=DU(x_{\sg}+tX_{\sg})$, so that $g'(0)=wHX$ and $g''(0)=D^3U(x_{\sg})[X,X,\cdot]$. At $t=0$ we have
\eqn{secondder}
$$
(\log \snr{g})''=\snr{HX}^2-2(e\cdot HX)^2+\frac{e\cdot g''}{w}\,,\qquad P_ee''=\frac{P_eg''}{w}-2(e\cdot HX)P_eHX\,.
$$
Similarly, the tangential part of the acceleration of $\nu$ is $-2(\nu\cdot S)P_{\nu}S$ and $(\log R)''=\snr{S}^2-2(\nu\cdot S)^2$. The second derivative of $L$ along the path is the sum of the covariant Hessian evaluated on the velocity $V$ and of the pairing of the spherical gradients with the tangential accelerations. Collecting terms, and recalling the definition of $a^0_{\sg}$, the second derivative of $\Phi$ at $t=0$ is
\begin{flalign}\label{secondPhi}
\notag &\sum_{\sg}\left\{\snr{H_{\sg}X_{\sg}}^2-2(e_{\sg}\cdot H_{\sg}X_{\sg})(a^0_{\sg}\cdot H_{\sg}X_{\sg})+\frac{a^0_{\sg}\cdot g_{\sg}''}{w_{\sg}}\right\}\\
&\qquad +\cH[V,V]-2(\nu\cdot S)(\nabla_{\nu}L\cdot S)+2\gamma\left\{2(\nu\cdot S)^2-\snr{S}^2\right\}\,,
\end{flalign}
and this quantity is nonpositive.

\emph{Step 3: Expectation and cancellation of third derivatives.} We now take $X_{\pm}$ random as in the statement. Since they take finitely many values, no differentiation under the integral sign is involved: \rif{secondPhi} is nonpositive for each realization and we just take the expectation. By \rif{covar} we have
$$
\EE\snr{H_{\sg}X_{\sg}}^2=\tr\, (H_{\sg}A_{e_{\sg}}H_{\sg})\,,\qquad \EE\left[(e_{\sg}\cdot H_{\sg}X_{\sg})(a^0_{\sg}\cdot H_{\sg}X_{\sg})\right]=H_{\sg}e_{\sg}\cdot A_{e_{\sg}}H_{\sg}a^0_{\sg}\,.
$$
As for the third derivatives, we differentiate the equation $A_e:D^2U=0$, which holds near the regular point $x_{\sg}$, in the direction of the $i$-th coordinate vector $E_i$. Since $\partial_ie=P_eHE_i$ at $x_{\sg}$, with summation over repeated indices we find
$$
\frac{(A_e)_{jl}}{w}\,\partial_{ijl}U=-\frac{\partial_i(A_e)_{jl}}{w}\,\partial_{jl}U=-2(K-1)(P_eHE_i)\cdot He\,.
$$
By \rif{covar}, the left-hand side is the $i$-th component of $\EE[g''/w]$. Therefore
$$
\EE\left[\frac{g_{\sg}''}{w_{\sg}}\right]=-2(K-1)H_{\sg}P_{e_{\sg}}H_{\sg}e_{\sg}\,.
$$
Using the content of the last three displays, \rif{stationary}, and the identity $A_e+(K-1)P_e=K\,\Id$, the expectation of the terms in curly brackets in \rif{secondPhi} is
\begin{flalign*}
&\tr\, (H_{\sg}A_{e_{\sg}}H_{\sg})-2H_{\sg}e_{\sg}\cdot A_{e_{\sg}}H_{\sg}a^0_{\sg}-2(K-1)H_{\sg}a^0_{\sg}\cdot P_{e_{\sg}}H_{\sg}e_{\sg}\\
&\qquad =\tr\, (H_{\sg}A_{e_{\sg}}H_{\sg})-2\sg z\cdot \left[A_{e_{\sg}}+(K-1)P_{e_{\sg}}\right]H_{\sg}e_{\sg}=\tr\, (H_{\sg}A_{e_{\sg}}H_{\sg})-2K\sg z\cdot H_{\sg}e_{\sg}\,,
\end{flalign*}
and \rif{variation} follows.
\end{proof}
\begin{remark}\label{r.2}
Random vectors as in Lemma \ref{l.9} exist: independent random signs have identity covariance, and any covariance is then obtained by applying a linear map. All the random vectors considered in the following can be taken of this type.
\end{remark}

\subsection{Correlated displacements and reduction to three quadratic forms}\label{two3} We choose a three-dimensional subspace $W\subset \erN$ containing $e$, $f$ and $\nu$, completing their span if necessary. Since $L$ is invariant under reflections fixing $W$ pointwise, the spherical gradients of $L$ at $(e,f,\nu)$ belong to $W$; hence
\eqn{inW}
$$
a^0_+\,,\ a^0_-\,,\ z\in W\,.
$$
On $W$ we consider the positive square roots of the two covariances in \rif{covar}, that is
\eqn{defB}
$$
B_{\sg}:=\Id+(\sqrt{K}-1)e_{\sg}\otimes e_{\sg}\,,\qquad B_{\sg}^2=A_{e_{\sg}}\quad \mbox{on $W$}\,.
$$
Let $O$ be a contraction of $W$, that is, a linear map with operator norm not larger than one; in general, $O$ is not symmetric. We choose centred, $W$-valued random vectors $\xi_+,\xi_-$ with unit covariance and such that
\eqn{defO}
$$
\EE[\xi_+\otimes \xi_-]=O\,,\qquad \mbox{that is}\qquad \EE[(\mathrm{v}\cdot \xi_+)(\mathrm{w}\cdot \xi_-)]=\mathrm{v}\cdot O\mathrm{w}\quad \mbox{for $\mathrm{v},\mathrm{w}\in W$}\,.
$$
The order of the factors matters here. For instance, with $\xi$ and $\xi'$ independent and of unit covariance, one can take $\xi_+:=\xi$ and $\xi_-:=O^{T}\xi+(\Id-O^{T}O)^{1/2}\xi'$. We further take a random vector $\zeta$ with values in the orthogonal complement $W^{\perp}$, centred, with unit covariance on $W^{\perp}$ and independent of $(\xi_+,\xi_-)$, and we use \emph{the same} $\zeta$ at the two points:
\eqn{defX}
$$
X_{\sg}:=B_{\sg}\xi_{\sg}+\zeta\,.
$$
Then \rif{covar} holds and $S=X_+-X_-=B_+\xi_+-B_-\xi_-$ belongs to $W$. This common transversal motion is the reason why the number of relevant variables will stay bounded as $N$ increases.

We now decompose the Hessians accordingly. Let $\{\omega_i\}$ be an orthonormal basis of $W^{\perp}$ and let $P_W$ be the orthogonal projection onto $W$. We denote by $H^0_{\sg}$ the restriction of $H_{\sg}$ to $W$, as a bilinear form, and set
$$
h_{\sg i}:=P_WH_{\sg}\omega_i\in W\,,\qquad m_{\sg ij}:=\omega_i\cdot H_{\sg}\omega_j\,.
$$
By \rif{inW}, the constraints \rif{stationary} read as
\eqn{constraints}
$$
H^0_{\sg}a^0_{\sg}=\sg z\,,\qquad h_{\sg i}\cdot a^0_{\sg}=0\qquad \mbox{for every $i$}\,.
$$
For a unit vector $\omega \in W^{\perp}$ and $u,v\in \er$ we define
\eqn{defcM}
$$
\cM[u,v]:=u^2+v^2+\cH[(u\omega,v\omega,0),(u\omega,v\omega,0)]\,,
$$
which does not depend on $\omega$, by invariance. For $h_+,h_-\in W$ we set
\eqn{defcB}
$$
\cB[h_+,h_-]:=\snr{h_+}^2+\snr{h_-}^2+\cH[V_h,V_h]+\EE\, \cM[h_+\cdot B_+\xi_+,h_-\cdot B_-\xi_-]\,,\qquad V_h:=(P_eh_+,P_fh_-,0)\,.
$$
Finally, we denote by $Q_0$ the right-hand side of \rif{variation} evaluated entirely in $W$, that is, with $H_{\sg}$ replaced by $H^0_{\sg}$ and $X_{\sg}$ by $B_{\sg}\xi_{\sg}$.
\begin{lemma}\label{l.10}
With the choice in \trif{defX}, the quantity $Q$ in \trif{variation} decomposes as
\eqn{split}
$$
Q=Q_0+\sum_{i}\cB[h_{+i},h_{-i}]+\sum_{i,j}\cM[m_{+ij},m_{-ij}]\,.
$$
When $N=3$ both sums are empty.
\end{lemma}
\begin{proof}
Writing $\zeta=\sum_j\zeta_j\omega_j$, the components of $H_{\sg}X_{\sg}$ in $W$ and along $\omega_i$ are
\eqn{components}
$$
H^0_{\sg}B_{\sg}\xi_{\sg}+\sum_j\zeta_jh_{\sg j}\qquad \mbox{and}\qquad h_{\sg i}\cdot B_{\sg}\xi_{\sg}+\sum_jm_{\sg ij}\zeta_j\,,
$$
respectively. Since $e_{\sg}\in W$, the same decomposition holds for the velocities $P_{e_{\sg}}H_{\sg}X_{\sg}$ on the spheres, with the first vector in \rif{components} projected via $P_{e_{\sg}}$. The independence of $\zeta$ from $(\xi_+,\xi_-)$ eliminates all the products which are linear in $\zeta$, and its unit covariance collapses the remaining double sums. As for $\cH$, the reflection of a single transversal vector $\omega_i$ leaves $L$ invariant, and this rules out the cross terms between the direction $\omega_i$ and any other direction. Therefore the expectation of $\cH[V,V]$ is the sum of three contributions: the one of the velocities $(P_eH^0_+B_+\xi_+,P_fH^0_-B_-\xi_-,P_{\nu}S)$, which enters $Q_0$; the one of $(P_eh_{+j},P_fh_{-j},0)$, for each $j$; and the one of the transversal velocities, along each $\omega_i$, which have coefficients given by the second expression in \rif{components}. Similarly, by \rif{covar} and \rif{components}, the norm term at each endpoint is
$$
\tr\, (H_{\sg}A_{e_{\sg}}H_{\sg})=\EE\snr{H_{\sg}X_{\sg}}^2=\tr\, (H^0_{\sg}A_{e_{\sg}}H^0_{\sg})+\sum_i\left(\snr{h_{\sg i}}^2+\snr{B_{\sg}h_{\sg i}}^2\right)+\sum_{i,j}m_{\sg ij}^2\,.
$$
The remaining terms in \rif{variation} only involve $z,e_{\sg},\nu,S\in W$, and therefore they are part of $Q_0$. Recalling the definitions in \rif{defcM} and \rif{defcB}, and noting that the terms $\snr{B_{\sg}h_{\sg i}}^2$ and $m^2_{\sg ij}$ are the quadratic parts $u^2+v^2$ of the corresponding forms $\cM$, we obtain \rif{split}, including the sum over ordered pairs $(i,j)$.
\end{proof}
Let us summarize the outcome of this section. The quantity $Q_0$ is a quadratic function of the pair $(H^0_+,H^0_-)$ of symmetric matrices of order three; by \rif{constraints}, each of them is determined by three free entries, once a particular solution of the constraint has been fixed. Homogenizing with one more variable, which multiplies the particular solutions and the displacement and equals one in the original problem, $Q_0$ becomes a quadratic form in seven variables. Each form $\cB$ depends on four free coordinates, by the second constraint in \rif{constraints}, and each form $\cM$ on two. All these forms depend on the solution only through the configuration $(e,f,\nu)$, and on the correlation $O$. By \rif{variation} and \rif{split} we have therefore proved the following:
\begin{proposition}\label{p.3}
Let $N\geq 3$, $\gamma \in (0,1)$ and let $L$ be as in Section \ref{two1}. Assume that for every triple $(e,f,\nu)$ of unit vectors with $e\not=f$ there exists a contraction $O$ such that:
\begin{itemize}
\item[(a)] $Q_0>0$ for every pair of symmetric bilinear forms $H^0_{\pm}$ on $W$ satisfying the first constraint in \trif{constraints}.
\item[(b)] $\cB[h_+,h_-]\geq 0$ for all $h_{\pm}\in W$ such that $h_{\sg}\cdot a^0_{\sg}=0$.
\item[(c)] $\cM[u,v]\geq 0$ for all $u,v\in \er$.
\end{itemize}
Then every $p$-harmonic function in $\erN$ satisfying \trif{liou} is affine.
\end{proposition}
Strict positive definiteness of the three forms, with the first one being homogenized, is a convenient sufficient condition for (a)-(c), and this is what we are going to verify. Note that at this stage the trace conditions $A_{e_{\sg}}:H_{\sg}=0$ have been forgotten: the equation has already been used to cancel the third derivatives, and ignoring it further only enlarges the class on which positivity must be checked. When $N=3$ only (a) is needed; nevertheless, the formulae below involving a transversal vector can be evaluated in an auxiliary fourth coordinate, and we shall not distinguish this case.

\section{The comparison function for bounded exponents}\label{bousec}
In this section we specify the function $L$ of Section \ref{twosec} in the range
$$
\frac{139}{100}\leq K\leq 8\,,\qquad \mbox{that is}\qquad \frac{239}{100}\leq p\leq 9\,,
$$
and we make explicit the three quadratic forms appearing in Proposition \ref{p.3}. The exponent is the critical one, i.e., $\gamma=1/K$.

\subsection{Angular coordinates and the comparison function}\label{bou1} With the notation in \rif{twonot}, we set
\eqn{hjy}
$$
h:=\frac12(e-f)\cdot \nu\,,\qquad j:=\frac12(e+f)\cdot \nu\,,\qquad y:=\frac{h^2}{x}
$$
and we take $L:=\log x+F$, where
\eqn{profile}
$$
F:=\sum_{i=0}^{4}x^{i+1}\left[\pg_i+\pq_iy+\pt_iy(1-y)+\pv_ij^2+\pa_iyj^2+\pw_ij^4\right]\,.
$$
The thirty coefficients in \rif{profile} depend on $K$ and are given in Appendix \ref{appB}: the interval $[139/100,8]$ is covered by twelve consecutive segments, and on each segment every coefficient is the affine interpolation in $K$ of the values at the two ends. One profile is fixed for the whole maximum argument; this also applies to the junction $K=2$, where two choices are available. Since $0\leq y\leq 1$ and $\snr{j}\leq 1$, the function $F$ is bounded; therefore $L$ is smooth for $e\not=f$, invariant under orthogonal transformations, and it satisfies \rif{Lgrowth} with $\tau=1>\gamma$. All the results of Section \ref{twosec} apply. We stress that the interpolation only specifies the function to be tested: positivity of the relevant forms between the nodes has to be proved, and it is part of the verification in Section \ref{versec}.

We fix an orthonormal basis $\{m,d,\ell\}$ of the space $W$ of Section \ref{two3}, adapted to the configuration, in the sense that $m$ and $d$ point along the sum and the difference of the two unit gradients. With $\theta,\ab,\ar$ being three angles, we write
\eqn{frame}
$$
\left\{
\begin{array}{c}
\displaystyle c:=\cos\theta\,,\qquad s:=\sin \theta\,,\qquad e_{\sg}=cm+\sg sd\,,\qquad b_{\sg}:=-\sg sm+cd\,,\\ [10pt]\displaystyle
\nu=\cos\ab\cos\ar\, m+\sin\ab\, d+\cos\ab\sin\ar\, \ell\,.
\end{array}\right.
$$
Thus $\{e_{\sg},b_{\sg},\ell\}$ is an orthonormal frame at each endpoint, and
\eqn{xhj}
$$
x=s^2\,,\qquad h=s\,\al\,,\qquad j=c\cos\ab\cos\ar\,,\qquad y=\al^2\,,\qquad \mbox{where}\quad \al:=\sin \ab\,.
$$
The three angles can be taken in $[0,\pi/2]$. Indeed, the profile \rif{profile} is even separately in $h$ and $j$; exchanging the two points changes the sign of the $m$-coordinate of $\nu$ in the adapted basis, that is, $(j,h)\mapsto (-j,h)$, while replacing $U$ by $-U$ changes both the $m$ and the $d$-coordinate, that is, $(j,h)\mapsto (-j,-h)$; finally, the sign of $\ell$ is at our disposal. If the two gradients are opposite, we take $m$ orthogonal to $d$, with the sign such that $m\cdot \nu\geq 0$, and complete the basis. Equal directions, i.e., $s=0$, are excluded at the maximum, but the tests of Section \ref{versec} will extend to $s=0$.

\subsection{Regular expressions for the derivatives}\label{bou2} We first differentiate $F$ with respect to the independent variables $x,h,j$, and only afterwards we set $h=s\,\al$. We define the scaled derivatives
\eqn{nine}
$$
\begin{array}{lll}
\tA:=F_x\,,& \tB:=F_h/s\,,& \tC:=F_j/x\,,\\ [4pt]
\tD:=xF_{xx}\,,& \tE:=sF_{xh}\,,& \tF:=F_{hh}\,,\\ [4pt]
\tG:=F_{xj}\,,& \tH:=F_{hj}/s\,,& \tI:=F_{jj}/x\,.
\end{array}
$$
All these nine quantities extend as polynomials in $x,\al,j$. To see the cancellation at the lowest power of $x$, we rewrite each summand in \rif{profile} as
\eqn{cidi}
$$
x^{i+1}c_i(j)+x^ih^2d_i(j)-\pt_ix^{i-1}h^4\,,\qquad c_i:=\pg_i+\pv_ij^2+\pw_ij^4\,,\qquad d_i:=\pq_i+\pt_i+\pa_ij^2\,.
$$
Then, using $h^2=xy$ and denoting by a prime the differentiation with respect to $j$, we find
\eqn{nine2}
$$
\left\{
\begin{array}{ll}
\displaystyle \tA=\sum_{i}x^i\left[(i+1)c_i+iyd_i-(i-1)\pt_iy^2\right]\,, & \displaystyle \tB=2\al\sum_{i}x^i(d_i-2\pt_iy)\,,\\ [14pt]
\displaystyle \tD=\sum_{i}x^i\left[i(i+1)c_i+i(i-1)yd_i-(i-1)(i-2)\pt_iy^2\right]\,, & \displaystyle \tC=\sum_{i}x^i(c_i'+yd_i')\,,\\ [14pt]
\displaystyle \tE=2\al\sum_{i}x^i\left[id_i-2(i-1)\pt_iy\right]\,, & \displaystyle \tF=\sum_{i}x^i(2d_i-12\pt_iy)\,,\\ [14pt]
\displaystyle \tG=\sum_{i}x^i\left[(i+1)c_i'+iyd_i'\right]\,, & \displaystyle \tH=2\al\sum_{i}x^id_i'\,,
\end{array}\right.
$$
and $\tI=\sum_ix^i(c_i''+yd_i'')$, all the sums being extended to $i\in \{0,\ldots,4\}$. Note that the term $-\pt_ix^{i-1}h^4$ survives in $\tA$ and $\tE$ for $i=0$; it would be lost if $y$ were kept fixed when differentiating with respect to $x$.

We now compute the spherical gradients of $L$. By \rif{hjy}, the ambient derivative of $F$ with respect to $\nu$ is $F_h(e-f)/2+F_j(e+f)/2=x(\tB d+\tC cm)$, and the one with respect to $e_{\sg}$ is
\eqn{ambient}
$$
-\frac{\tA}{2}\, e_{-\sg}+\frac{s}{2}(\sg\tB+s\tC)\nu\,.
$$
Projecting onto the three tangent spaces, and using \rif{frame}, we obtain
\eqn{grads}
$$
\left\{
\begin{array}{c}
\displaystyle \nabla_{\nu}L=G_{\nu}:=x\left(\tB d+\tC cm-v_{\nu}\nu\right)\,,\qquad v_{\nu}:=\tB\al+\tC j\,,\qquad z=2\gamma \nu-G_{\nu}\,,\\ [10pt]
\displaystyle \nabla_{e_{\sg}}F=s\left(q_{\sg}b_{\sg}+\varpi_{\sg}\ell\right)\,,\\ [10pt]
\displaystyle q_{\sg}:=\sg c\tA+\frac12(\sg \tB+s\tC)\, b_{\sg}\cdot \nu\,,\qquad \varpi_{\sg}:=\frac12(\sg \tB+s\tC)\, \ell\cdot \nu\,.
\end{array}\right.
$$
Here we used that $P_{e_{\sg}}e_{-\sg}=-2\sg sc\, b_{\sg}$. We shall also need the radial component of \rif{ambient}, changed of sign, which is
\eqn{vsigma}
$$
v_{\sg}:=\frac12\left[\tA(1-2x)-s(\sg \tB+s\tC)(j+\sg s\al)\right]\,,
$$
since $e_+\cdot e_-=1-2x$ and $\nu\cdot e_{\sg}=j+\sg s\al$; this quantity will give the curvature terms in the second derivatives below.

\subsection{Coordinates on the constrained space}\label{bou3} The logarithmic term in $L$ satisfies
$$
e_{\sg}+\nabla_{e_{\sg}}\log x=e_{\sg}+\frac{\sg c}{s}\, b_{\sg}=\frac{\sg d}{s}\,.
$$
We multiply the stationarity conditions \rif{stationary} by $\sg s$ and, omitting the superscript on the restricted Hessians of Section \ref{two3}, we set
\eqn{defa}
$$
a_{\sg}:=\sg sa^0_{\sg}=d+\sg x(q_{\sg}b_{\sg}+\varpi_{\sg}\ell)\,,\qquad \rho_{\sg}:=a_{\sg}\cdot d\,,\qquad \mbox{so that}\qquad H_{\sg}a_{\sg}=sz\,.
$$
At each endpoint we temporarily suppress the index $\sg$. If $\rho>0$, we define
\eqn{basis}
$$
P_1:=m-\frac{a\cdot m}{\rho}\,d\,,\qquad P_2:=\ell-\frac{a\cdot \ell}{\rho}\,d\,,\qquad N_0:=\frac{d\odot z}{\rho}-\frac{a\cdot z}{\rho^2}\, d\otimes d\,.
$$
The vectors $P_1,P_2$ form a basis of the orthogonal complement of $a$ in $W$, and a direct computation gives $N_0a=z$. Therefore the symmetric matrices satisfying the constraint in \rif{defa} are exactly those of the form $sN_0+\lambda_1P_1\otimes P_1+\lambda_2P_1\odot P_2+\lambda_3P_2\otimes P_2$, and a homogeneous parametrization of the pairs $(H_+,H_-)$ is
\eqn{param}
$$
H_{\sg}=\lambda_0sN_0+\lambda_{\sg 1}P_1\otimes P_1+\lambda_{\sg 2}sP_1\odot P_2+\lambda_{\sg 3}sP_2\otimes P_2\,,
$$
where $N_0,P_1,P_2$ are those relative to the endpoint $\sg$. There is a single coefficient $\lambda_0$ for both endpoints, and it equals one in the original problem. For $s>0$ the factors $s$ in \rif{param} just rescale the free coordinates, without losing any matrix; they are inserted in order to have forms which stay bounded as $s\to 0$. In this respect, note that
\eqn{P1b}
$$
P_1\cdot b_{\sg}=-\frac{\sg s}{\rho_{\sg}}\,,\qquad P_1\cdot \ell=0\,,\qquad \mbox{and therefore}\qquad \frac{P_{e_{\sg}}P_1}{s}=-\frac{\sg b_{\sg}}{\rho_{\sg}}\,.
$$
Indeed, since $a_{\sg}\cdot e_{\sg}=\sg s$, as the spherical gradients are tangent, multiplying $P_1\cdot b_{\sg}$ by $\rho_{\sg}$ gives $-\sg s(a_{\sg}\cdot d)-c(a_{\sg}\cdot m)=-a_{\sg}\cdot e_{\sg}=-\sg s$. The matrix $P_1\otimes P_1$ is the only one in \rif{param} without a factor $s$, and \rif{P1b} provides the cancellation needed in this case.

\subsection{The angular second variation}\label{bou4} For each sign $\sg$ and for $Z'\in W$ we consider
$$
D_{\sg}:=t_{\sg}b_{\sg}+u_{\sg}\ell\,,\qquad V:=P_{\nu}Z'\,,
$$
where $t_{\sg},u_{\sg}$ are real numbers. With velocities $sD_+$, $sD_-$ and $V$ on the three spheres, the first variations of $x,h,j$ are $x\delta_x$, $s\delta_h$ and $\delta_j$, respectively, where
\eqn{deltas}
$$
\delta_x:=c(t_+-t_-)\,,\qquad \delta_h:=\frac12(D_+-D_-)\cdot \nu+d\cdot V\,,\qquad \delta_j:=\frac{s}{2}(D_++D_-)\cdot \nu+cm\cdot V\,.
$$
Along geodesics, the accelerations of the two unit gradients are $-x\snr{D_{\sg}}^2e_{\sg}$, and that of $\nu$ is $-\snr{V}^2\nu$. Differentiating twice $x=(1-e\cdot f)/2$ we therefore have
$$
\frac{x''}{x}=\frac{1-2x}{2}\left(\snr{D_+}^2+\snr{D_-}^2\right)-D_+\cdot D_-\,,
$$
and, since $D_+\cdot D_-=(1-2x)t_+t_-+u_+u_-$ and $(x'/x)^2=(1-x)(t_+-t_-)^2$, the covariant Hessian of $\log x$ on these velocities is
\eqn{L0}
$$
L_0:=-\frac12(t_+-t_-)^2+\frac12(u_+-u_-)^2-x(u_+^2+u_-^2)\,.
$$
As for $F$, the chain rule gives the sum of the first derivatives of $F$ times the second variations of its arguments, and of its ordinary Hessian evaluated on their first variations. By \rif{nine}, \rif{vsigma} and \rif{deltas}, this is
\begin{flalign}\label{LF}
\notag L_F:=x\Big[&\sum_{\sg}v_{\sg}\snr{D_{\sg}}^2-\tA D_+\cdot D_--v_{\nu}\snr{V}^2+\left\{(\tB+s\tC)D_++(-\tB+s\tC)D_-\right\}\cdot V\\
&+\tD\delta_x^2+2\tE\delta_x\delta_h+\tF\delta_h^2+2\tG\delta_x\delta_j+2\tH\delta_h\delta_j+\tI\delta_j^2\Big]\,.
\end{flalign}
Restoring the terms coming from the distance in \rif{variation}, we finally define the quadratic form
\eqn{defcG}
$$
\cG(D_+,D_-,Z'):=L_0+L_F-2(\nu\cdot Z')(G_{\nu}\cdot Z')+2\gamma\left\{2(\nu\cdot Z')^2-\snr{Z'}^2\right\}\,.
$$

\subsection{The three matrix inequalities}\label{bou5} We use the correlated vectors of Section \ref{two3}, restricted to $W$, so that $X_{\sg}=B_{\sg}\xi_{\sg}$ with $B_{\sg}$ as in \rif{defB}, and we take the tangential velocities and the displacement
$$
D_{\sg}:=\frac{P_{e_{\sg}}H_{\sg}X_{\sg}}{s}\,,\qquad Z':=\lambda_0(X_+-X_-)\,,
$$
with $H_{\sg}$ given by \rif{param}. The main form is a quadratic form in the seven coefficients $\lambda_0$, $\lambda_{\pm 1}$, $\lambda_{\pm 2}$, $\lambda_{\pm 3}$ appearing in \rif{param}, and it is given by
\eqn{boundedmain}
$$
Q_7:=\sum_{\sg}\left[\snr{H_{\sg}}^2+(K-1)\snr{H_{\sg}e_{\sg}}^2-2K\sg\lambda_0z\cdot H_{\sg}e_{\sg}\right]+\EE\, \cG(D_+,D_-,Z')\,.
$$
By \rif{variation}, for $\lambda_0=1$ this is exactly the quantity $Q_0$ of Section \ref{two3}. The expectation is computed via \rif{defO}, and it is an affine function of the entries of $O$.

For purely transversal velocities $u\omega$ and $v\omega$ at the two endpoints the first derivatives of $x,h,j$ vanish, and, proceeding as for \rif{L0}-\rif{LF} and including the two squares in \rif{defcM}, the matrix of the form $\cM$ in the variables $(u,v)$ is
$$
M:=\begin{pmatrix}
\displaystyle \frac{1}{2x}+v_+&\displaystyle -\frac{1}{2x}-\frac{\tA}{2}\\ [10pt]
\displaystyle -\frac{1}{2x}-\frac{\tA}{2}&\displaystyle \frac{1}{2x}+v_-
\end{pmatrix}\,.
$$
The eigenvalue of the singular part in the direction $(1,-1)$ is $1/x$, while in the direction $(1,1)$ the singular part vanishes and $v_++v_--\tA=x(-2\tA-v_{\nu})$ by \rif{vsigma}. We therefore evaluate $M$ on the two columns $(1/s,1/s)$ and $(s,-s)$, whose determinant is $-2$, and obtain the regular matrix
\eqn{boundedpure}
$$
M_2:=\begin{pmatrix}
L_*&-s(\tB j+x\tC\al)\\ [4pt]
-s(\tB j+x\tC\al)&2+2x\tA+x^2L_*
\end{pmatrix}\,,\qquad L_*:=-2\tA-v_{\nu}\,.
$$
Here we also used $v_+-v_-=-s(\tB j+x\tC\al)$. For the mixed form we write $h_{\sg}=sY_{\sg}$, where $Y_{\sg}$ is any linear combination of the two vectors $P_1,P_2$ in \rif{basis} relative to the endpoint $\sg$; this accounts for the second constraint in \rif{constraints}. With $\omega:=(Y_+\cdot X_+,Y_-\cdot X_-)$ regarded as a column vector, the form $\cB$ in \rif{defcB} becomes
\eqn{boundedmixed}
$$
Q_4:=x\left(\snr{Y_+}^2+\snr{Y_-}^2\right)+\cG(P_eY_+,P_fY_-,0)+\EE\left[\omega^{T}(xM)\omega\right]\,,
$$
which is a quadratic form in the four coordinates of $(Y_+,Y_-)$. The factor $x$ is multiplied into $M$ before the evaluation, so that \rif{boundedmain}-\rif{boundedmixed} are continuous up to $s=0$, as long as both denominators $\rho_{\pm}$ stay positive. In the following, $Q_7$, $Q_4$ and $M_2$ also denote the symmetric matrices of the corresponding forms; they depend on the three angles in \rif{frame}, on $K$, and, for the first two, on $O$.

\smallskip
\noindent \textbf{Condition M.} \emph{For every $(\theta,\ab,\ar)\in [0,\pi/2]^3$, for each of the twelve segments of Appendix \ref{appB} and for every value in $[0,1]$ of the corresponding interpolation parameter, it holds that $\rho_+,\rho_->0$, and there exists a single real $3\times 3$ matrix $O$ such that}
\eqn{positive}
$$
\begin{pmatrix}\Id&O\\O^{T}&\Id\end{pmatrix}\succ 0\,,\qquad Q_7\succ 0\,,\qquad Q_4\succ 0\,,\qquad M_2\succ 0\,.
$$
\smallskip

The Schur complement of the upper left block in the first matrix in \rif{positive} is $\Id-O^{T}O$; hence a matrix $O$ passing the first test is a strict contraction, and it is admissible in Section \ref{two3}.
\begin{proposition}\label{p.4}
Let $139/100\leq K\leq 8$ and $N\geq 3$. If Condition \textnormal{M} holds, then every $p$-harmonic function $U$ in $\erN$ such that $[DU]_{0,1/K;\erN}<\infty$ is affine.
\end{proposition}
\begin{proof}
We apply Proposition \ref{p.3} with $\gamma=1/K$ and with $L$ given by \rif{profile}, the profile being the one of a segment containing $K$. Let $(e,f,\nu)$ be a triple of unit vectors with $e\not=f$; by the discussion after \rif{xhj} we can assume that the angles in \rif{frame} belong to $[0,\pi/2]$, and $s>0$. Then all the changes of coordinates made in this section are invertible, and, with $O$ given by Condition M, we have the following: by \rif{param} and $Q_7\succ 0$, the form $Q_0$ is positive, as it corresponds to $\lambda_0=1$; by $Q_4\succ 0$ and $M_2\succ 0$, the forms $\cB$ and $\cM$ are nonnegative on the relevant vectors. These are assumptions (a)-(c) of Proposition \ref{p.3}.
\end{proof}

\section{An adapted distance for large exponents}\label{larsec}
When $K$ is large the covariance $A_e$ in \rif{covar} is strongly anisotropic: the displacement in the direction of the gradient has size $\sqrt{K}$, while it is of order one in the orthogonal directions. In this section we treat the range
$$
K\geq 8\,,\qquad \mbox{and we set}\qquad k:=\frac{1}{\sqrt{K}}\,,
$$
so that the critical exponent is $\gamma=k^2$. The comparison function is still of the form considered in Section \ref{twosec}, but the Euclidean distance between the two points is replaced by a distance adapted to the two gradient directions. The symbols $x,c,s,m,d,\ell,e_{\sg},b_{\sg}$ keep the meaning they have in \rif{twonot} and \rif{frame}; all the other symbols introduced in Section \ref{bousec} are abandoned, and the letters $a,b,q,y,R$ take here a new meaning.

\subsection{The comparison function}\label{lar1} Let $A,B$ be two positive constants. We define a matrix with $N$ rows and two columns, and two associated inverses, by
\eqn{defV}
$$
\bV:=\left[\frac{e+f}{2k\sqrt{A}}\,,\frac{e-f}{2k\sqrt{B}}\right]=\left[\frac{cm}{k\sqrt{A}}\,,\frac{sd}{k\sqrt{B}}\right]\,,\qquad \bP:=(\Id+\bV\bV^{T})^{-1}\,,\qquad \bL:=(\Id+\bV^{T}\bV)^{-1}\,.
$$
With $Z=x_+-x_-$ denoting, as usual, the separation of the two points, in this section we set
\eqn{defq}
$$
R:=\bP Z\in \erN\,,\qquad y:=\bV^{T}R\in \er^2\,,\qquad q:=Z\cdot \bP Z=\snr{R}^2+\snr{y}^2\,.
$$
The last identity follows from $Z=R+\bV y$. The quadratic form $q$ is the square of a distance that assigns less weight to the directions in which the large, longitudinal displacements occur. With $\tau>k^2$ being a number, and $g$ and $\Psi$ being functions of one and two real variables, respectively, we consider
\eqn{distance}
$$
F:=-\log q+\Psi\left(\frac{2y_1^2}{q}-1\,,\frac{2y_2^2}{q}-1\right)\,,\qquad \Phi:=\log(w_+w_-)+\tau\log x+g(x)+k^2F\,.
$$
The constants $\tau,A,B$ and the functions $g,\Psi$ are specified in Section \ref{lar6} below; $g$ is bounded on $[0,1]$ and $\Psi$ is a polynomial. For fixed $k>0$ the eigenvalues of $\bP$ are bounded from below by a positive constant depending on $k,A,B$, and both arguments of $\Psi$ belong to $[-1,1]$, since $y_i^2\leq q$. Moreover, writing $Z=\snr{Z}\nu$, we have $q(Z)=\snr{Z}^2q(\nu)$ and $y_i(Z)^2/q(Z)=y_i(\nu)^2/q(\nu)$. Therefore
$$
\Phi=\log(w_+w_-)+L(e,f,\nu)-2k^2\log\snr{Z}\,,
$$
where $L$ depends only on the three directions, it is invariant under orthogonal transformations, and it satisfies \rif{Lgrowth}. Thus Section \ref{twosec} applies with $\gamma=k^2$, and Lemma \ref{l.8} provides a maximum point. This time we use the dilation in Step 5 of its proof to normalize the adapted distance rather than the Euclidean one, that is, we dilate by the square root of the value of $q$ at the maximum, so that
$$
q=1\qquad \mbox{at the maximum}\,.
$$
In all the derivatives that follow $q$ is first treated as a variable, and the normalization is imposed only at the point of evaluation.

We record the form taken by \rif{stationary} and \rif{variation} when the comparison function is regarded as a function of $Z\in \erN\setminus\{0\}$ rather than of $(\nu,\snr{Z})$. We write
\eqn{defcL}
$$
\cL(e,f,Z):=\tau\log x+g(x)+k^2F\,,\qquad a^0_{\sg}:=e_{\sg}+\nabla_{e_{\sg}}\cL\,,
$$
and take first and second derivatives on the product of two unit spheres and of the Euclidean space. Stationarity reads as $H_{\sg}a^0_{\sg}=-\sg\nabla_Z\cL$ and, with $\cV:=(P_eH_+X_+,P_fH_-X_-,X_+-X_-)$, the same computation of Lemma \ref{l.9} gives
\eqn{Zform}
$$
0\geq Q=\sum_{\sg}\left\{\tr\, (H_{\sg}A_{e_{\sg}}H_{\sg})+2K\sg \nabla_Z\cL\cdot H_{\sg}e_{\sg}\right\}+\EE\, {\rm Hess}\, \cL[\cV,\cV]\,.
$$
Indeed, in the last variable the straight path has zero acceleration; if one writes $Z=\snr{Z}\nu$, the last term in \rif{Zform} produces exactly the terms involving the variations of $\nu$ and of $\snr{Z}$ in \rif{variation}. Formula \rif{Zform} is valid at every $Z\not=0$, with no normalization.

We now introduce four bounded factors, namely
\eqn{factors}
$$
a:=\frac{k}{\sqrt{c^2+Ak^2}}\,,\qquad b:=\frac{k}{\sqrt{s^2+Bk^2}}\,,\qquad \hat c:=\frac{c}{\sqrt{c^2+Ak^2}}\,,\qquad \hat s:=\frac{s}{\sqrt{s^2+Bk^2}}\,,
$$
so that $Aa^2+\hat c^{\,2}=Bb^2+\hat s^{\,2}=1$. In the basis $\{m,d,\ell\}$ of $W$ the matrix $\bP$ is diagonal with entries $Aa^2$, $Bb^2$ and $1$, while $\bL$ is diagonal with entries $Aa^2$ and $Bb^2$; on $W^{\perp}$ the matrix $\bP$ is the identity. At $q=1$ we choose a unit vector $(u,v_0,w_0)\in \er^3$ and write
\eqn{Zuvw}
$$
Z=\frac{u}{\sqrt{A}\,a}\,m+\frac{v_0}{\sqrt{B}\,b}\,d+w_0\ell\,,\qquad R=\sqrt{A}\,au\,m+\sqrt{B}\,bv_0\,d+w_0\ell\,,\qquad y=(\hat cu,\hat sv_0)\,.
$$
As in Section \ref{bou1}, it is sufficient to consider the first octant $u,v_0,w_0\geq 0$: exchanging the two points changes $(u,v_0)$ into $(-u,v_0)$, reversing the sign of $U$ changes it into $(-u,-v_0)$, and in both cases $q,y_1^2,y_2^2$ are unchanged, while the sign of $\ell$ is free. The first vector in \rif{Zuvw} may be unbounded when $k\to 0$, but it will never need to be formed.

\subsection{Differentiating along an auxiliary path}\label{lar2} The component of the displacement along the gradient has standard deviation $1/k$. A direct differentiation of \rif{distance} along straight lines leaves several terms of this size, which cancel only at the end. We move this cancellation into the choice of the path. We let the two directions follow geodesics with initial velocities $kD_{\sg}$, orthogonal to $e_{\sg}$, and, for fixed $W_0\in \erN$ and $\mathfrak{z}\in \er^2$, we move the separation according to
\eqn{auxpath}
$$
Z(t):=Z+t\left\{\bV(t)\mathfrak{z}+W_0\right\}\,,\qquad y_0(t):=y(t)-t\mathfrak{z}\,,
$$
where $\bV(t)$ and $y(t)$ are computed along the path via \rif{defV} and \rif{defq}. We set
\eqn{defgs}
$$
\left\{
\begin{array}{c}
\displaystyle \mathfrak{g}_{\sg}:=\left(\frac{1}{2\sqrt{A}}\,,\frac{\sg}{2\sqrt{B}}\right)^{T}\,,\qquad \bV'=\sum_{\sg}D_{\sg}\otimes \mathfrak{g}_{\sg}\,,\qquad \bV''=-k\sum_{\sg}\snr{D_{\sg}}^2e_{\sg}\otimes \mathfrak{g}_{\sg}\,,\\ [14pt]
\displaystyle \bC:=\bV\bL=\left[\sqrt{A}\,a\hat c\,m\,,\sqrt{B}\,b\hat s\,d\right]\,,\qquad S:=W_0-\bV'y\,,\qquad J:=(\bV')^{T}R-\mathfrak{z}\,,
\end{array}\right.
$$
where $\bV'$ and $\bV''$ are the first two derivatives of $\bV(t)$ at $t=0$. Differentiating the identities
$$
R(t)=Z+tW_0-\bV(t)y_0(t)\qquad \mbox{and}\qquad y_0(t)+t\mathfrak{z}=\bV(t)^{T}R(t)\,,
$$
and solving the resulting pair of linear equations, once for the first and once for the second derivatives, at $t=0$ we obtain
\eqn{path}
$$
\left\{
\begin{array}{c}
\displaystyle y_0'=\bC^{T}S+\bL J\,,\qquad R'=\bP S-\bC J\,,\qquad y'=y_0'+\mathfrak{z}\,,\\ [8pt]
\displaystyle S_2:=-\bV''y-2\bV'y_0'\,,\qquad J_2:=2(\bV')^{T}R'+(\bV'')^{T}R\,,\\ [8pt]
\displaystyle y''=\bC^{T}S_2+\bL J_2\,,\qquad R''=\bP S_2-\bC J_2\,.
\end{array}\right.
$$
For instance, substituting $R'=S-\bV y_0'$ in the derivative of the second identity gives $(\Id+\bV^{T}\bV)y_0'=\bV^{T}S+J$, which is the first relation in \rif{path}; the second one then follows from $\Id-\bV\bL\bV^{T}=\bP$. Since $\bP R+\bC y=R$ and $\bC^{T}R=\bL y$, differentiating the squared norms in \rif{defq} we find
\eqn{qder}
$$
q'=2(R\cdot S+y\cdot \mathfrak{z})\,,\qquad q''=2\left(\snr{R'}^2+\snr{y'}^2+R\cdot S_2\right)\,.
$$
We denote by $f_i$ and $f_{il}$ the first and second partial derivatives of $\Psi$, evaluated at the arguments in \rif{distance}, and define
\eqn{defd0}
$$
\left\{
\begin{array}{c}
\displaystyle d_0:=-1-2\sum_{i}f_iy_i^2\,,\quad d^*:=(4f_1y_1,4f_2y_2)\,,\quad \Gamma:=\bL d^*\,,\quad G_Z:=2d_0R+\bC d^*\,,\\ [12pt]
\displaystyle \alpha_{\sg}:=\mathfrak{g}_{\sg}\cdot y\,,\quad \eta_{\sg}:=\mathfrak{g}_{\sg}\cdot \Gamma\,,\quad A^*_{\sg}:=\eta_{\sg}R-\alpha_{\sg}G_Z\,,\quad r_{\sg}:=kA^*_{\sg}\cdot e_{\sg}\,.
\end{array}\right.
$$
At $q=1$ the first derivative of $F$ along the path is $F'=d_0q'+d^*\cdot y'$. Using \rif{path} and \rif{qder}, and choosing the data of the path in a suitable way, this gives the regular expressions
\eqn{derivatives}
$$
\left\{
\begin{array}{c}
\displaystyle z:=-\nabla_ZF=-G_Z\,,\qquad G_{\sg}:=k\nabla_{e_{\sg}}F=P_{e_{\sg}}A^*_{\sg}\,,\\ [8pt]
\displaystyle z^*_{\sg}:=\frac{z\cdot e_{\sg}}{k}=-\left(\sqrt{A},\sg\sqrt{B}\right)\cdot \left(2d_0y+d^*-\Gamma\right)\,.
\end{array}\right.
$$
Indeed, for the first one take $D_{\pm}=0$ and $\mathfrak{z}=0$, so that $S=W_0$ and $J=0$; for the second one take $W_0=0$, $\mathfrak{z}=0$ and only one of the two velocities different from zero, so that $S=-\alpha_{\sg}D_{\sg}$ and $J=(D_{\sg}\cdot R)\mathfrak{g}_{\sg}$. For the last one take $D_{\pm}=0$, $W_0=0$ and $\mathfrak{z}=(\sqrt{A},\sg\sqrt{B})$: the induced velocity $\bV \mathfrak{z}$ of $Z$ equals $e_{\sg}/k$, and the evaluation of $F'$ gives the right-hand side without dividing by $k$.

In order to compute the second derivative we put
$$
\mathrm{d}_i:=y_i'-y_iq'\,,\qquad \mathrm{a}_i:=2y_i(y_i'+\mathrm{d}_i)\,,\qquad i\in \{1,2\}\,,
$$
so that $\mathrm{a}_i$ is the first derivative of the $i$-th argument of $\Psi$ at $q=1$, while its second derivative is $4\mathrm{d}_i^2+4y_iy_i''-2y_i^2q''$. Differentiating \rif{distance} twice we get $F''=(q')^2+4\sum_if_i\mathrm{d}_i^2+\sum_{i,l}f_{il}\mathrm{a}_i\mathrm{a}_l+d_0q''+d^*\cdot y''$ and, by \rif{path} and \rif{qder}, the part of $d_0q''+d^*\cdot y''$ involving $S_2$ and $J_2$ is $G_Z\cdot S_2+\Gamma\cdot J_2$. Substituting the expression of $\bV''$ in \rif{defgs}, we conclude with
\begin{flalign}\label{acceleration}
\notag F''&=(q')^2+4\sum_{i}f_i\mathrm{d}_i^2+\sum_{i,l}f_{il}\mathrm{a}_i\mathrm{a}_l+2d_0\left(\snr{R'}^2+\snr{y'}^2\right)\\
&\qquad -2G_Z\cdot \bV'y_0'+2R'\cdot \bV'\Gamma-\sum_{\sg}r_{\sg}\snr{D_{\sg}}^2\,.
\end{flalign}
The last term collects the curvature contributions of the two spheres.

\subsection{The constraint and the regular coordinates}\label{lar3} We set
\eqn{defT}
$$
T:=\tau+xg'(x)\,,\qquad T_*:=c^2\left(xg'(x)+x^2g''(x)\right)\,.
$$
In \rif{Zform} we have $\nabla_Z\cL=-k^2z$, by \rif{defcL} and \rif{derivatives}. As for the angular part, $\nabla_{e_{\sg}}(\tau\log x+g(x))=T\nabla_{e_{\sg}}\log x$ and $k^2\nabla_{e_{\sg}}F=kG_{\sg}$. Multiplying the two stationarity equations by $\sg s$, as in Section \ref{bou3}, we get
\eqn{constrained}
$$
a_{\sg}:=\sg sa^0_{\sg}=Td+\sg(1-T)se_{\sg}+\sg skG_{\sg}\,,\qquad H_{\sg}a_{\sg}=sk^2z\,.
$$
For each endpoint we use the vectors $P_1,P_2$ and the matrix $N_0$ defined in \rif{basis}, built this time with $a_{\sg}$ and $z$ from \rif{constrained} and \rif{derivatives}, and with $\rho_{\sg}:=a_{\sg}\cdot d$. A basis of matrices for the parametrization of the constrained pairs $(H_+,H_-)$, with the first coefficient $\lambda_0$ being common to the two endpoints, is
\eqn{basisL}
$$
\mathsf{H}_0:=sk^2N_0\,,\qquad \mathsf{H}_1:=kaP_1\otimes P_1\,,\qquad \mathsf{H}_2:=skaP_1\odot P_2\,,\qquad \mathsf{H}_3:=skP_2\otimes P_2\,,
$$
where $a$ is the bounded factor in \rif{factors}. All the factors are positive when $s,k>0$. Since $a_{\sg}\cdot e_{\sg}=\sg s$ and $G_{\sg}$ is tangential, expanding \rif{basis} in the basis $\{m,d,\ell\}$ and using \rif{constrained} we obtain
\eqn{tangential}
$$
\left\{
\begin{array}{c}
\displaystyle E_1:=\frac{aP_1\cdot e_{\sg}}{k}=\frac{T\hat c+\sg saG_{\sg}\cdot b_{\sg}}{\rho_{\sg}}\,,\qquad E_2:=\frac{P_2\cdot e_{\sg}}{k}=-\frac{s^2G_{\sg}\cdot \ell}{\rho_{\sg}}\,,\\ [14pt]
\displaystyle \frac{P_1\cdot b_{\sg}}{s}=-\frac{\sg}{\rho_{\sg}}\,,\qquad \frac{P_2\cdot b_{\sg}}{s}=-\frac{\sg ckG_{\sg}\cdot \ell}{\rho_{\sg}}\,.
\end{array}\right.
$$
The right-hand sides in \rif{tangential} are the quantities to be used at the limiting faces $s=0$ and $k=0$.

\subsection{The acceleration term and its cancellation}\label{lar4} At each endpoint we use the orthonormal frame $\{e_{\sg},b_{\sg},\ell\}$ and, in $W$, we write the random displacements as
\eqn{Xlarge}
$$
X_{\sg}=\frac{\xi_{\sg 0}}{k}\, e_{\sg}+X_{\sg}^{\perp}\,,\qquad X_{\sg}^{\perp}:=\xi_{\sg 1}b_{\sg}+\xi_{\sg 2}\ell\,.
$$
The three random coordinates $(\xi_{\sg 0},\xi_{\sg 1},\xi_{\sg 2})$ at each point are centred with unit covariance, in accordance with \rif{covar}, and their cross covariance is $O$, in these moving frames. This gives exactly the freedom of Section \ref{two3}, since changing frames amounts to multiplying $O$ by orthogonal matrices on the two sides. We denote
\eqn{defh}
$$
\widehat H_{\sg}:=\frac{H_{\sg}e_{\sg}}{k^2}\,,\qquad h_{\sg}:=\frac{H_{\sg}X_{\sg}}{k}\,,\qquad D_{\sg}:=P_{e_{\sg}}h_{\sg}\,,
$$
and use the abbreviations
\eqn{defXi}
$$
\Xi_1:=E_1\xi_{\sg 0}+aP_1\cdot X_{\sg}^{\perp}=aP_1\cdot X_{\sg}\,,\qquad \Xi_2:=E_2\xi_{\sg 0}+P_2\cdot X_{\sg}^{\perp}=P_2\cdot X_{\sg}\,.
$$
By \rif{tangential}, the columns of the two linear maps $h_{\sg}$ and $D_{\sg}/s$, relative to the four matrices in \rif{basisL}, are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{c|c|c}
$i$&$h_{\sg,i}$&$D_{\sg,i}/s$\\ \hline
$0$&$sN_0(kX_{\sg})$&$P_{e_{\sg}}N_0(kX_{\sg})$\\
$1$&$P_1\, \Xi_1$&$-\sg b_{\sg}\Xi_1/\rho_{\sg}$\\
$2$&$s(P_2\, \Xi_1+aP_1\, \Xi_2)$&$P_{e_{\sg}}(P_2\, \Xi_1+aP_1\, \Xi_2)$\\
$3$&$sP_2\, \Xi_2$&$P_{e_{\sg}}P_2\, \Xi_2$
\end{tabular}
\end{center}
Note that $kX_{\sg}=\xi_{\sg 0}e_{\sg}+kX_{\sg}^{\perp}$ stays bounded as $k\to 0$, and that the coefficient of $\xi_{\sg 0}$ in $h_{\sg}$ gives the corresponding scaled radial column $\widehat H_{\sg}$ of the Hessian; no further division is needed. For the auxiliary path in \rif{auxpath} we take
\eqn{W0z}
$$
W_0:=\lambda_0(X_+^{\perp}-X_-^{\perp})\,,\qquad \mathfrak{z}:=\lambda_0\binom{\sqrt{A}(\xi_{+0}-\xi_{-0})}{\sqrt{B}(\xi_{+0}+\xi_{-0})}\,.
$$
Then the velocity of $Z$ at $t=0$ is $\bV\mathfrak{z}+W_0=\lambda_0(X_+-X_-)$, as required, while its acceleration is $2\bV'\mathfrak{z}$. Therefore the difference between the second derivative of $F$ along the auxiliary path and its Hessian on a path which is straight in the separation variable is $2\nabla_ZF\cdot \bV'\mathfrak{z}$. We compute the expectation of this term before evaluating the remaining ones.

After multiplication by $K$, the norm and the drift terms in \rif{Zform} are
$$
\sum_{\sg}\left(\EE\snr{h_{\sg}}^2-2\sg\lambda_0z\cdot \widehat H_{\sg}\right)\,.
$$
On the other hand, $\bV'\mathfrak{z}=\lambda_0(D_+\xi_{+0}-D_-\xi_{-0})$ by \rif{defgs} and \rif{W0z}, and the covariance at each endpoint gives $\EE[D_{\sg}\xi_{\sg 0}]=P_{e_{\sg}}\widehat H_{\sg}$. Hence, in expectation, the second derivative of $F$ along the auxiliary path equals its counterpart along the straight separation plus the term
$$
-2\lambda_0z\cdot \sum_{\sg}\sg P_{e_{\sg}}\widehat H_{\sg}\,.
$$
This accounts exactly for the tangential part of the drift term in the last but one display. The part that must still be added is the radial one, and it is expressed via $z^*_{\sg}$ in \rif{derivatives}.

Let $t_{\sg}$ be the component of $D_{\sg}/s$ along $b_{\sg}$, and let $u_{\sg}$ be its projection onto the orthogonal complement of the span of $m$ and $d$. Differentiating twice the angular part $\tau\log x+g(x)$ in \rif{distance} amounts to multiplying the Hessian of $\log x$ in \rif{L0} by $T$, and adding the square of its first variation times $xT'(x)$; with the present velocities, $(\log x)'=kc(t_+-t_-)$ and $KxT'((\log x)')^2=T_*(t_+-t_-)^2$. All in all, $K$ times the second variation in $W$ takes the form
\begin{flalign}\label{largemain}
\notag Q_7&:=\sum_{\sg}\left[\EE\snr{h_{\sg}}^2-2k\sg\lambda_0z^*_{\sg}\, (e_{\sg}\cdot \widehat H_{\sg})\right]+\EE F''\\
&\qquad +\EE\left[\left(T_*-\frac{T}{2}\right)(t_+-t_-)^2+T\left\{\frac12\snr{u_+-u_-}^2-x\left(\snr{u_+}^2+\snr{u_-}^2\right)\right\}\right]\,,
\end{flalign}
where $F''$ is given by \rif{acceleration} with the data in \rif{defh} and \rif{W0z}. This is a quadratic form in the seven coefficients of the matrices \rif{basisL} at the two endpoints, the coefficient $\lambda_0$ of $\mathsf{H}_0$ being common; for $\lambda_0=1$ it equals $KQ_0$. Both the particular solution of \rif{constrained} and the displacement of $Z$ carry the same factor $\lambda_0$, and this makes every term homogeneous of degree two.

\subsection{The two transversal forms}\label{lar5} We add a single unit vector $\omega$ orthogonal to $W$, and give both displacements the same additional component $\xi_{\perp}\omega$, where $\xi_{\perp}$ is centred, of unit variance and independent of the other random coordinates. In both the transversal tests $\lambda_0=0$.

For the mixed test we use the two basis matrices $skaP_1\odot \omega$ and $skP_2\odot \omega$ at each endpoint; this takes into account the second constraint in \rif{constraints}. Their columns in $h_{\sg}$ are
$$
s\left(\omega\, \Xi_i+a^*_iP_i\, \xi_{\perp}\right)\,,\qquad a_1^*:=a\,,\quad a^*_2:=1\,,\qquad i\in \{1,2\}\,.
$$
We substitute these four columns in \rif{largemain}, with $W_0=0$ and $\mathfrak{z}=0$, projecting onto the tangent spaces before taking $t_{\sg}$ and $u_{\sg}$. This defines the mixed form $Q_4$, which is a quadratic form in four variables. In particular, the norm of the component along $P_i$ uses the original vector before projection, and only the angular terms use its projection.

For the purely transversal form we take
$$
H_{\sg}=k(\lambda+\sg s\mu)\, \omega\otimes \omega\,,
$$
with $\lambda,\mu\in \er$. Then $h_{\sg}=(\lambda+\sg s\mu)\xi_{\perp}\omega$, the difference $u_+-u_-$ equals $2\mu\xi_{\perp}\omega$ and $x\snr{u_{\sg}}^2$ equals $(\lambda+\sg s\mu)^2\xi_{\perp}^2$. In this case a shorter formula can be obtained directly. Indeed, for velocities $D_{\sg}=\mathrm{d}_{\sg}\omega$, with real $\mathrm{d}_{\sg}$ and $W_0=0$, $\mathfrak{z}=0$, in \rif{path} we have $y'=0$ and $R'=-(\alpha_+\mathrm{d}_++\alpha_-\mathrm{d}_-)\omega$. Using \rif{acceleration} we define, for $\sg,\sg'\in \{+1,-1\}$
\eqn{defBij}
$$
\mathsf{B}_{\sg\sg'}:=2d_0\alpha_{\sg}\alpha_{\sg'}-\eta_{\sg}\alpha_{\sg'}-\alpha_{\sg}\eta_{\sg'}+\delta_{\sg\sg'}(1-T-r_{\sg})\,,
$$
where $\delta_{\sg\sg'}$ is Kronecker's symbol and $\alpha_{\sg},\eta_{\sg},r_{\sg}$ are defined in \rif{defd0}. The purely transversal form, in the variables $(\lambda,\mu)$, is then
\eqn{largepure}
$$
Q_2:=\sum_{\sg,\sg'}\mathsf{B}_{\sg\sg'}(\lambda+\sg s\mu)(\lambda+\sg' s\mu)+2T\mu^2\,.
$$
These formulae contain no negative power of $s$. For $s,k>0$ all the changes of coordinates are invertible, and the reflection and covariance argument of Lemma \ref{l.10} applies in every dimension; in particular, the single extra vector $\omega$ also accounts for the off-diagonal entries of the transversal Hessians.

\subsection{The two limiting charts}\label{lar6} The factors $\hat s,b$ and $\hat c,a$ in \rif{factors} need care near $(s,k)=(0,0)$ and near $(c,k)=(0,0)$, respectively, where they are not continuous. On the half where $s\leq c$ we set
\eqn{chart}
$$
s=r\sin\vartheta\,,\qquad k=r\cos\vartheta\,,\qquad c=\sqrt{1-s^2}\,,
$$
and we replace $b$ and $\hat s$ by $\cos\vartheta$ and $\sin\vartheta$, respectively, both divided by $\sqrt{\sin^2\vartheta+B\cos^2\vartheta}$. On the other half we exchange the roles of $s$ and $c$, with $A$ in place of $B$ for the pair of factors to be regularized. These substitutions retain all the possible directions of approach to $r=0$. For the normalized separation in \rif{Zuvw} we take
$$
(u,v_0,w_0)=(\cos\phi\cos\psi,\cos\phi\sin\psi,\sin\phi)\,.
$$
All the three angles $\vartheta,\phi,\psi$ range in $[0,\pi/2]$. In the range $K\geq 8$ we have $r^2\leq 1/2+1/8$; the upper endpoint of the first computational interval of Appendix \ref{appB2} is rounded outwards, and even there
\eqn{boundr}
$$
r^2\leq \frac12+\left(\frac{371196}{2^{20}}\right)^2<\left(\frac{13}{16}\right)^2\,.
$$
Each chart is intersected with the interval of $k$ relative to the profile under consideration, and with the set where $r^2\sin^2\vartheta\leq 1/2$.

We finally specify the data in \rif{distance}. There are three profiles, each used on an interval of values of $k$, and each determined by thirty coefficients $\pp_0,\ldots,\pp_{29}$; the intervals and the coefficients are given in Appendix \ref{appB2}. For a given profile we take
\eqn{defPsi}
$$
\tau:=\pp_0\,,\qquad A:=\pp_1\,,\qquad B:=\pp_2\,,\qquad \Psi(\mathrm{u}_1,\mathrm{u}_2):=\sum_{i=1}^{5}\sum_{l=0}^{i}\pp_{2+i(i+1)/2+l}\, \mathrm{u}_1^{i-l}\mathrm{u}_2^{l}
$$
and
\eqn{defg}
$$
\left\{
\begin{array}{c}
\displaystyle g(x):=\pp_{23}x+\pp_{24}x^2+\pp_{25}x^3+\pp_{26}k^2\log(x+Bk^2)+\pp_{27}k^2\log(1-x+Ak^2)\\ [8pt]\displaystyle
\qquad \qquad +\frac{\pp_{28}Bk^4}{x+Bk^2}+\frac{\pp_{29}Ak^4}{1-x+Ak^2}\,.
\end{array}\right.
$$
Only the derivatives of $g$ enter the forms, via \rif{defT}. The contributions to $g'$ of the last four terms in \rif{defg} are, in the order, $b^2$, $-a^2$, $-Bb^4$ and $Aa^4$, each multiplied by the corresponding coefficient, and those to the scaled second derivative $c^2x^2g''$ are
$$
-c^2x\hat s^{\,2}b^2\,,\qquad -x^2\hat c^{\,2}a^2\,,\qquad 2Bc^2x\hat s^{\,2}b^4\,,\qquad 2Ax^2\hat c^{\,2}a^4\,.
$$
It follows that $T$ and $T_*$, and therefore all the entries of the three forms, are continuous on the two closed charts, wherever $\rho_+,\rho_->0$. We remark that no assertion about a differential equation at $k=0$ is involved here: the faces $r=0$ and $k=0$ are only used as closures of the sets on which the inequalities are verified.

\smallskip
\noindent \textbf{Condition L.} \emph{For each of the three profiles, at every point of the two closed charts in its range it holds that $\rho_+,\rho_->0$, and there exists a single real $3\times 3$ matrix $O$ such that \trif{positive} holds, with the main form in \trif{largemain}, the mixed form of Section \ref{lar5} and the purely transversal form in \trif{largepure} in place of $Q_7$, $Q_4$ and $M_2$, respectively.}
\smallskip

All the three profiles have $A,B>0$, and $\tau$ larger than the square of the upper endpoint of the corresponding interval of $k$; see Appendix \ref{appB2}.
\begin{proposition}\label{p.5}
Let $K\geq 8$ and $N\geq 3$. If Condition \textnormal{L} holds, then every $p$-harmonic function $U$ in $\erN$ such that $[DU]_{0,1/K;\erN}<\infty$ is affine.
\end{proposition}
\begin{proof}
We fix a profile whose interval contains $k=1/\sqrt{K}$ and keep it throughout the maximum argument. Proposition \ref{p.3} applies with $\gamma=k^2$, and its assumptions (a)-(c) follow from Condition L exactly as in the proof of Proposition \ref{p.4}: at an actual maximum we have $s,k>0$, the changes of coordinates are invertible, the main form at $\lambda_0=1$ is $KQ_0>0$, and the two transversal forms are nonnegative.
\end{proof}

\section{Verification on closed parameter sets}\label{versec}
In this section we verify Conditions M and L of Sections \ref{bousec} and \ref{larsec}. For each profile, the coefficient data fix the two denominators $\rho_{\pm}$ and the purely transversal form independently of the correlation matrix $O$. We first describe separate checks for these quantities; they help to distinguish the role of the profile from that of the correlation, and they provide an independent test of the scalar reductions. The full verification, described in Section \ref{ver3}, includes all the tests and does not rely on these preliminary ones.

\subsection{The inequalities independent of the correlation}\label{ver1} \emph{Bounded exponents.} We use the variables
$$
\mathsf{X}:=x\,,\qquad \mathsf{Y}:=\sin^2\ab\,,\qquad \mathsf{Z}:=\cos^2\ar\,,\qquad \mathsf{J}:=(1-\mathsf{X})(1-\mathsf{Y})\mathsf{Z}=j^2\,,
$$
and a fourth variable for the interpolation in $K$ along a segment. In the notation of Section \ref{bou2} we write $\tB=\al\, \tB_0$ and $\tC=j\, \tC_0$, where, by \rif{cidi} and \rif{nine2}
$$
\tB_0=2\sum_{i}\mathsf{X}^i(\pq_i+\pt_i+\pa_i\mathsf{J}-2\pt_i\mathsf{Y})\,,\qquad \tC_0=2\sum_{i}\mathsf{X}^i(\pv_i+2\pw_i\mathsf{J}+\pa_i\mathsf{Y})\,.
$$
Then $L_*=-2\tA-\tB_0\mathsf{Y}-\tC_0\mathsf{J}$ and, expanding the two denominators in \rif{defa} and the matrix in \rif{boundedpure}, we obtain polynomials on the unit four-dimensional cube:
\eqn{scalarpol}
$$
\left\{
\begin{array}{c}
\displaystyle \rho_+\rho_-=\bar \rho^{\,2}-\frac14\mathsf{X}^3\mathsf{Y}\mathsf{J}\left[(1-\mathsf{X})\tC_0-\tB_0\right]^2\,,\qquad \bar\rho:=1+\mathsf{X}\left[(1-\mathsf{X})\left(\tA+\frac{\mathsf{Y}\tB_0}{2}\right)-\frac{\mathsf{X}\mathsf{J}\tC_0}{2}\right]\,,\\ [14pt]
\displaystyle \det M_2=L_*(2+2\mathsf{X}\tA+\mathsf{X}^2L_*)-\mathsf{X}\mathsf{Y}\mathsf{J}(\tB_0+\mathsf{X}\tC_0)^2\,.
\end{array}\right.
$$
Indeed, $\rho_{\sg}=\bar\rho+\sg (\mathsf{X}/2)\,s\,j\,\al\, [(1-\mathsf{X})\tC_0-\tB_0]$. Positivity of the polynomials in \rif{scalarpol} is checked via their Bernstein coefficients. We recall that for a polynomial with power coefficients $a_{\mathbf{j}}$ on the unit cube, the tensor Bernstein coefficients at multidegree $\mathbf{D}=(D_1,\ldots,D_4)$ are
$$
b_{\mathbf{i}}=\sum_{\mathbf{j}\leq \mathbf{i}}a_{\mathbf{j}}\prod_{l=1}^{4}\binom{i_l}{j_l}\binom{D_l}{j_l}^{-1}\,,
$$
which is nothing but the expansion of each monomial in the Bernstein basis. Since the basis functions are nonnegative and sum up to one, the least coefficient is a lower bound for the polynomial on the cube; on a subbox, one first substitutes the affine map from the unit cube. Using the integers of Appendix \ref{appB1}, and rational arithmetic, we get the following minima across all the twelve segments.
\begin{center}
\small\resizebox{.94\linewidth}{!}{%
\begin{tabular}{@{}lrrr@{}}\toprule
Polynomial & Multidegree & Equal splits per axis & Smallest coefficient \\ \midrule
Product of denominators & (16,4,4,2) & 1 $\times$ 1 $\times$ 1 $\times$ 1 & 4986583434146003/7075357324738560 \\
Determinant & (14,4,4,2) & 2 $\times$ 8 $\times$ 4 $\times$ 1 & 3737105/1073741824 \\
\bottomrule\end{tabular}}
\end{center}
The product is positive and both its factors equal one at $\mathsf{X}=0$; by continuity, the two denominators are separately positive. The determinant is positive, and the first diagonal entry of $M_2$ at $\mathsf{X}=\mathsf{Y}=\mathsf{Z}=0$ equals $-2\pg_0>0$; therefore $M_2$ is positive definite throughout each connected parameter set.

\emph{Large exponents.} Here we use squared variables in order to remove the square roots. The notation in this paragraph is local. With the hatted quantities being as in \rif{factors}, we put $\mathsf{h}:=k^2$, $\mathsf{C}_1:=\hat c^{\,2}$, $\mathsf{C}_2:=\hat s^{\,2}$ and
$$
\left\{
\begin{array}{c}
\displaystyle \mathsf{l}_1:=\frac{y_1^2}{A}\,,\qquad \mathsf{l}_2:=\frac{y_2^2}{B}\,,\qquad \mathsf{E}_i:=4f_i(1-\mathsf{C}_i)\,,\qquad \mathsf{F}_i:=2d_0+4f_i\mathsf{C}_i\,,\\ [12pt]
\displaystyle \mathsf{P}:=\frac{\mathsf{h}}{2}\,y_1^2(\mathsf{E}_1-\mathsf{F}_1)\,,\quad \mathsf{Q}:=\frac{\mathsf{h}}{2}\,A(\mathsf{E}_2-\mathsf{F}_1)\,,\quad \mathsf{R}:=\frac{\mathsf{h}}{2}\,B(\mathsf{E}_1-\mathsf{F}_2)\,,\quad \mathsf{D}:=\frac{\mathsf{h}}{2}\,y_2^2(\mathsf{E}_2-\mathsf{F}_2)\,.
\end{array}\right.
$$
To derive the signs of the two denominators, we resolve the vector $A^*_{\sg}$ in \rif{defd0}, before the tangential projection, along $m$ and $d$. Its components satisfy
$$
kc\, A^*_{\sg}\cdot m=\mathsf{P}+\sg \mathsf{Q}\sqrt{\mathsf{l}_1\mathsf{l}_2}\,,\qquad ks\, A^*_{\sg}\cdot d=\mathsf{R}\sqrt{\mathsf{l}_1\mathsf{l}_2}+\sg\mathsf{D}\,,
$$
and substitution in \rif{constrained} yields
$$
\rho_{\sg}=x+(1-x)(T+\mathsf{D})-x\mathsf{P}+\sg\sqrt{\mathsf{l}_1\mathsf{l}_2}\left((1-x)\mathsf{R}-x\mathsf{Q}\right)\,.
$$
With $\mathsf{L}_0:=1-T-\mathsf{P}-\mathsf{D}$, the entries of half the matrix of the form $Q_2$ in \rif{largepure}, in the order $\lambda,\mu$, are
$$
\left\{
\begin{array}{c}
\displaystyle \mathsf{m}_{00}=\mathsf{L}_0+(d_0-\mathsf{E}_1)\mathsf{l}_1\,,\qquad \mathsf{m}_{11}=T+x\left[\mathsf{L}_0+(d_0-\mathsf{E}_2)\mathsf{l}_2\right]\,,\\ [8pt]
\displaystyle \mathsf{m}_{01}=\sqrt{x\mathsf{l}_1\mathsf{l}_2}\left[d_0-\frac12(\mathsf{E}_1+\mathsf{E}_2)-\mathsf{Q}-\mathsf{R}\right]\,.
\end{array}\right.
$$
We test the mean and the product of the two denominators, and the diagonal entries and the determinant of this matrix. All five are rational expressions of the coordinates we now describe. On the first chart we use $\mathsf{r}:=x+B\mathsf{h}$ and $\mathsf{z}:=x/\mathsf{r}$, on the second one $\mathsf{r}:=1-x+A\mathsf{h}$ and $\mathsf{z}:=(1-x)/\mathsf{r}$; at $\mathsf{r}=0$ we retain $\mathsf{z}$ as a free parameter. In each case $u^2$ and $v_0^2$ are the last two coordinates. The box $[0,7/8]\times[0,1]^3$ contains the required set, since $1/2+\max\{A,B\}/8<7/8$ for the three profiles. This auxiliary calculation is restricted to $k^2\leq 1/8$; the full test of Section \ref{ver3} also covers the small extension beyond $1/8$ implied by \rif{boundr}. The calculation uses an affine model with an error bound on each box, as described in Appendix \ref{appC}, and the counts below refer solely to these five scalar inequalities.
\begin{center}
\small\resizebox{.94\linewidth}{!}{%
\begin{tabular}{@{}lrrrr@{}}\toprule
Profile & Chart & Accepted & Outside the domain & Maximum depth \\ \midrule
0 & first & 5826 & 2869 & 25 \\
0 & second & 4764 & 2678 & 23 \\
1 & first & 4495 & 2308 & 26 \\
1 & second & 7440 & 4466 & 24 \\
2 & first & 4306 & 2576 & 25 \\
2 & second & 3892 & 1653 & 25 \\
\bottomrule\end{tabular}}
\end{center}

\subsection{The remaining joint inequality}\label{ver2} What is left, at each parameter value, is the strict feasibility problem
\eqn{joint}
$$
\mbox{find} \ O\in \er^{3\times 3} \ \mbox{such that}\qquad \begin{pmatrix}\Id&O\\O^{T}&\Id\end{pmatrix}\succ 0\,,\qquad Q_7(O)\succ 0\,,\qquad Q_4(O)\succ 0\,.
$$
Each expectation in \rif{boundedmain}, \rif{boundedmixed} and \rif{largemain} is a sum of scalar products of coefficient vectors relative to the same endpoint, and of terms of the form $\mathrm{v}\cdot O\mathrm{w}$ for coefficient vectors relative to different endpoints. Therefore the three matrices in \rif{joint} are affine in the nine entries of $O$, and \rif{joint} is a linear matrix inequality. No continuity of the choice of $O$ with respect to the parameters is required. On the other hand, two different favourable choices for the last two inequalities would not prove \rif{joint}.

We certify \rif{joint} in the following way. A candidate $O$ is found at the centre of a parameter box, and its stored binary entries are regarded as exact dyadic numbers. Then the covariance matrix and both forms are validated independently, using that same $O$ throughout the closed box. If the test fails, the box is split and success is required on both children. Of course, no conclusion of infeasibility is drawn from the failure of an enclosure.

The enclosures are obtained via Taylor models of degree two. The four variables of a box are rescaled to $[-1,1]$, and for each quantity we retain a polynomial $a_0+a_1+a_2$ of degree at most two, where $a_i$ is homogeneous of degree $i$, together with a bound $R_a$ for the remainder. We denote by $\mathrm{L}_a$ and $\mathrm{D}_a$ the sums of the absolute values of the coefficients of $a_1$ and $a_2$, respectively, and set $\mathrm{T}_a:=\mathrm{D}_a+R_a$. In a product we retain the terms of degree at most two, and the discarded part is bounded by
\eqn{prodrule}
$$
\snr{a_0}R_b+\snr{b_0}R_a+\mathrm{L}_a\mathrm{T}_b+\mathrm{L}_b\mathrm{T}_a+\mathrm{T}_a\mathrm{T}_b\,.
$$
For the reciprocal of a model with positive constant part $b_0$ we use the geometric series through degree two in $(b-b_0)/b_0$: if the ratio $\eta$ of $\mathrm{L}_b+\mathrm{T}_b$ to $b_0$ is less than one, the tail is bounded by $\eta^3/[b_0(1-\eta)]$. For the inverse square root the corresponding tail is bounded by $5\eta^3/[16\sqrt{b_0}(1-\eta)]$, since the absolute values of the binomial coefficients decrease. The arithmetic errors in all the coefficients and in each radius must be added to these analytical remainders; this is done in Appendix \ref{appF}.

Finally, we pass from entrywise enclosures to positive definiteness. In each entry we replace every squared variable by $1/2$ and add half the absolute value of its coefficient to the radius. The resulting symmetric matrix polynomial $P(t)$ is affine in each variable separately and, if $R_{il}$ are the symmetric entrywise radii, the enclosed matrix $A(t)$ satisfies
\eqn{vertexrule}
$$
A(t)\succeq P(t)-\diag\Big(\sum_{l}R_{il}\Big)_i\qquad \mbox{for every $t\in [-1,1]^4$}\,,
$$
as it follows by applying $2\snr{\mathrm{v}_i\mathrm{v}_l}\leq \mathrm{v}_i^2+\mathrm{v}_l^2$ to each error term. The right-hand side of \rif{vertexrule} is a convex combination of its values at the sixteen vertices of the box, so that it suffices to prove strict positivity at the vertices. One safe final test is a triangular factorization after subtracting a fixed positive multiple of the identity, with a bound on the residual, in operator norm, which is smaller than the subtracted multiple.

\subsection{Verification of the two conditions}\label{ver3}
\begin{proposition}\label{p.6}
The coefficients in Appendix \ref{appB} satisfy Conditions \textnormal{M} and \textnormal{L} on their respective closed parameter sets. In particular, both denominators $\rho_{\pm}$ are positive, and at each point a single contraction $O$ works simultaneously for all the required matrix inequalities.
\end{proposition}
\begin{proof}[Proof (by subdivision, computer-assisted)]
We use the input files and the two C++ programs contained in the accompanying supplement. Appendices \ref{appD} and \ref{appE} identify the entries computed in \code{geometry.h} with the forms of Sections \ref{bousec} and \ref{larsec}. In each program, \code{solve.h} proposes $O$ using only the centre of a box. Then \code{interval.h} starts afresh from the data of the box and from the nine entries of $O$, and evaluates the inequalities on the whole box. This second calculation includes the two divisions by $\rho_{\sg}$ and the test of the purely transversal matrix; hence the separate checks of Section \ref{ver1} are redundant for the proof, and only provide another way of checking the scalar reductions.

The initial grid of the first calculation contains $4096$ boxes per segment. The second one has $262144$ boxes per profile, counting both charts. Each successful test proves the desired signs on a closed box. Each exclusion proves that the entire box misses the prescribed parameter set. Every other box is subdivided, and success is required on both children. Appendix \ref{appF} proves the coverage and the rounding estimates for these rules; in particular, the subtraction of $5\cdot 10^{-8}\, \Id$ in the last test more than covers the total residual in operator norm. Appendix \ref{appH} gives a second proof of the matrix signs, using integer residuals at each elimination step; both calculations start from the same Taylor arithmetic.

All the twelve segments and all the three profiles were completed, with every root accounted for. The run made $20\,774\,548$ tests on the bounded interval and $6\,994\,926$ on the two charts. It certified $13\,688\,002$ leaves and excluded $614\,527$ boxes lying outside the large-exponent domain. No box remained unresolved. Appendix \ref{appG} gives the counts by input and the procedure to reproduce the calculation. Induction from the leaves to the roots completes the proof.
\end{proof}
We can now conclude the rigidity argument at the critical exponent. For the first range, the leftmost value of $K$ in the segments of Appendix \ref{appB1} is $1457520/2^{20}<139/100$, and the last one is $8$; adjacent segments meet, including at the change of profile at $K=2$. For the second range the intervals of $k$ overlap, the lowest endpoint is zero and $(371196/2^{20})^2>1/8$. Thus Propositions \ref{p.4}, \ref{p.5} and \ref{p.6} give
\begin{corollary}\label{c.3}
Let $p\geq 239/100$ and $N\geq 3$. Every $p$-harmonic function $U$ in $\erN$ such that $[DU]_{0,1/(p-1);\erN}<\infty$ is affine.
\end{corollary}
By Proposition \ref{p.1}, Corollary \ref{c.3} gives interior estimates with some exponent larger than $1/(p-1)$, for each fixed $n$ and $p$. In the next section we make the gain uniform, in the sense of \rif{sigp}.

\section{The homogeneous estimate and the regularity of the flux}\label{homsec}
\subsection{A relative gain independent of the dimension}\label{hom1} Corollary \ref{c.3} provides rigidity at the critical exponent $1/K$, where, as in Section \ref{twosec}, $K=p-1$. Since Conditions M and L are strict inequalities on compact sets, they survive a small increase of the exponent. In the following $\fa$ denotes a real parameter varying near one.
\begin{proposition}\label{p.7}
There exists an absolute constant $\delta>0$ such that, with $\fa:=1+\delta$, for every $p\geq 239/100$ and every $N\geq 3$ the following holds: every $p$-harmonic function $U$ in $\erN$ such that $[DU]_{0,\fa/(p-1);\erN}<\infty$ is affine. One can take $\delta=2^{-30}$.
\end{proposition}
\begin{proof}
The last assertion is proved in Appendix \ref{appJ}, where the relevant matrix inequalities are verified directly at the exponent $(1+2^{-30})/K$; see Proposition \ref{p.9}. Here we show the existence of some $\delta>0$ via a soft argument, that only uses Proposition \ref{p.6} and compactness; a quantified version of this argument, giving $\delta=10^{-100}$, is in Appendix \ref{appI}.

\emph{Bounded exponents.} On each of the twelve segments of Appendix \ref{appB1} we keep the equation, its covariances and the profile \rif{profile} fixed, and we put $\gamma=\fa/K$ in the distance term of \rif{quotient}. The vector $z$ in \rif{grads}, and therefore the particular solution $N_0$ in \rif{basis}, change with $\fa$, while $a_{\sg}$ and $\rho_{\sg}$ do not. The regular expressions of Section \ref{bousec} are jointly continuous with respect to $\fa$ and to the four variables of a box, including at $s=0$. Moreover, $\gamma=\fa/K<1=\tau$ holds uniformly when $\fa$ is sufficiently close to one, so that \rif{Lgrowth} is still in force.

\emph{Large exponents.} For $K\geq 8$, perturbing only the coefficient of the logarithm of the Euclidean distance would obscure the cancellation of Section \ref{lar4}. Instead, in \rif{distance} we replace the \emph{whole} function $F$ by $\fa F$, including the term $-\log q$, leaving $K,A,B,g$ and $\tau$ unchanged. By homogeneity with respect to $Z$, the new exponent is $\gamma=\fa k^2$. For fixed velocities, the quantities $d_0$ (including its constant term $-1$), $d^*$, $\Gamma$, $G_Z$, $\eta_{\sg}$, $A^*_{\sg}$, $r_{\sg}$, $z$, $G_{\sg}$, $z^*_{\sg}$ in \rif{defd0}-\rif{derivatives}, and the entire expression of $F''$ in \rif{acceleration}, acquire the factor $\fa$, while $\alpha_{\sg}$, $T$ and $T_*$ are unchanged. The vectors $a_{\sg}$ and the bases are then recomputed from \rif{constrained}-\rif{tangential} with these scaled derivatives. The correction coming from the acceleration $2\bV'\mathfrak{z}$ scales by the same factor of the tangential part of the drift, so that their cancellation is unaffected. In the purely transversal form \rif{largepure} the terms coming from $F$ scale as well, while $1-T$ stays fixed. No new division by $s$ or $k$ occurs, and the resulting matrices extend continuously to both closed charts, also at $r=0$. Finally, on each profile $\tau$ exceeds the square of the largest value of $k$, so that $\tau>\fa k^2$ persists for $\fa$ sufficiently close to one.

\emph{Conclusion.} Fix a point in any of the compact parameter sets of Conditions M and L, and a matrix $O$ satisfying \rif{positive} at that point for $\fa=1$; this exists by Proposition \ref{p.6}. By continuity, the strict positivity of the two denominators and of the four matrices in \rif{positive} persists, with that same $O$, on a neighbourhood of the point times an open interval around $\fa=1$. A finite subcover, first on each parameter set and then over the finitely many segments and profiles, gives one value $\fa=1+\delta>1$ for which Conditions M and L hold everywhere with $\gamma=\fa/K$. The matrices involved do not depend on $N$, and neither does $\delta$. For this value of $\fa$, Proposition \ref{p.3} applies as in the proofs of Propositions \ref{p.4} and \ref{p.5}, and gives the assertion. Note that the maximizing pair of Lemma \ref{l.8} is taken anew for the new exponent; the argument requires no information on how such a pair varies with $\fa$.
\end{proof}

\subsection{Proof of Theorem \ref{t.2}}\label{hom2} Let $\delta$ be the constant from Proposition \ref{p.7}, which can be taken equal to $2^{-30}$, and set
\eqn{sceltac0}
$$
c_0:=\min\left\{\delta\,,\frac{173}{10^{6}}\right\}=2^{-30}\,.
$$
We distinguish two cases; note that they overlap for $p=239/100$.

\emph{Case $p\geq 239/100$.} By Proposition \ref{p.7}, the assumption of Proposition \ref{p.1} is satisfied with $\gamma=\fa/(p-1)$, where $\fa=1+\delta$, and with $N=n+1\geq 3$. Therefore \rif{apriori} holds with some $\sigma\equiv \sigma(n,p)>\fa/(p-1)\geq \sigma_p$, where the last inequality follows from \rif{sigp} and \rif{sceltac0}. Since
$$
\ro^{\sigma_p}[Du]_{0,\sigma_p;B_{\ro}}\leq 2^{\sigma-\sigma_p}\ro^{\sigma}[Du]_{0,\sigma;B_{\ro}}\leq 2\ro^{\sigma}[Du]_{0,\sigma;B_{\ro}}\,,
$$
estimate \rif{mainest2} follows.

\emph{Case $2<p\leq 239/100$.} Let $t:=p-2$. By Proposition \ref{p.2} and Remark \ref{r.1}, the assumption of Proposition \ref{p.1} is satisfied with $\gamma=\beta(t)$. Therefore \rif{apriori} holds with some $\sigma\equiv \sigma(n,p)\in (\beta(t),1)$, and this is the last assertion of Theorem \ref{t.2}. Moreover, by \rif{betagap} and \rif{sceltac0}
$$
\sigma>\beta(t)\geq \frac{1+173\cdot 10^{-6}\,t}{1+t}\geq \frac{1+c_0\min\{p-2,1\}}{p-1}=\sigma_p\,,
$$
and \rif{mainest2} follows as in the previous case. The proof of Theorem \ref{t.2} is complete.

\subsection{Critical points and the flux: proof of Corollary \ref{c.1}}\label{hom3} We set $\sigma:=\sigma_p$, so that $\theta_p=K\sigma-1\in (0,1)$. The argument below actually works for every $\sigma\in (1/K,1)$ for which \rif{mainest2} holds, with $\theta_p$ replaced by $\min\{1,K\sigma-1\}$ and with constants depending also on $\sigma$ and on the constant in the gradient estimate.

\emph{Step 1: Normalization.} Let $B_{2\ro}\equiv B_{2\ro}(x_0)\Subset \Omega$ and $E:=(\mint_{B_{2\ro}}\snr{Du}^p\dx)^{1/p}$; we can assume $E>0$. Applying \rif{classical} and \rif{mainest2} on balls of radius $\ro/4$ centred in $B_{3\ro/2}$, and recalling how the seminorm is estimated after Lemma \ref{l.3}, we find a constant $c_*\equiv c_*(n,p)$ such that
$$
\nr{Du}_{L^{\infty}(B_{3\ro/2})}+\ro^{\sigma}[Du]_{0,\sigma;B_{3\ro/2}}\leq c_*E\,.
$$
Therefore, replacing $u$ by $x\mapsto u(x_0+\ro x)/(c_*E\ro)$, we can assume that $u$ is $p$-harmonic in $B_{3/2}\equiv B_{3/2}(0)$ and that
\eqn{normflux}
$$
\snr{Du}\leq 1\quad \mbox{in} \ B_{3/2}\,,\qquad [Du]_{0,\sigma;B_{3/2}}\leq 1\,.
$$
Taking into account that $\cA=A(Du)$ is positively homogeneous of degree $K=p-1$ in $u$, estimate \rif{fluxest} follows if we prove that, under assumptions \rif{normflux}, it holds that $\cA\in C^{1,\theta_p}(B_1)$ with
\eqn{normflux2}
$$
D\cA=0 \quad \mbox{on} \ \{Du=0\}\cap B_1\qquad \mbox{and}\qquad \nr{D\cA}_{L^{\infty}(B_1)}+[D\cA]_{0,\theta_p;B_1}\leq c(n,p)\,.
$$

\emph{Step 2: Critical points.} Let $x\in B_1$ be such that $Du(x)=0$. By \rif{normflux}, for $y\in B_{3/2}$ we have $\snr{Du(y)}\leq \snr{x-y}^{\sigma}$ and therefore
$$
\snr{\cA(y)}=\snr{Du(y)}^{K}\leq \snr{x-y}^{K\sigma}=\snr{x-y}^{1+\theta_p}\,.
$$
Hence $\cA$ is differentiable at $x$ and $D\cA(x)=0$. Pointwise differentiability at the critical points alone would not give any uniform bound on the derivative near them, and this is why the next steps are needed.

\emph{Step 3: Noncritical points.} Let $x\in B_1$ be such that $\mathrm{g}:=\snr{Du(x)}>0$. We set
\eqn{defrx}
$$
r\equiv r(x):=c_{\sigma}\, \mathrm{g}^{1/\sigma}\,,\qquad c_{\sigma}:=\min\left\{\frac18\,, 2^{-1-1/\sigma}\right\}\,,\qquad v(Y):=\frac{u(x+rY)-u(x)}{r\mathrm{g}}\,,
$$
for $Y\in B_2$; note that $x+rY\in B_{5/4}$. Then $v$ is $p$-harmonic in $B_2$, $\snr{Dv(0)}=1$ and, by \rif{normflux} and \rif{defrx}
$$
\snr{Dv(Y)-Dv(0)}\leq \frac{(2r)^{\sigma}}{\mathrm{g}}=(2c_{\sigma})^{\sigma}\leq \frac12\qquad \mbox{and}\qquad [Dv]_{0,\sigma;B_2}\leq \frac{r^{\sigma}}{\mathrm{g}}=c_{\sigma}^{\sigma}\leq 1\,.
$$
In particular, $1/2\leq \snr{Dv}\leq 3/2$ in $B_2$, and Lemma \ref{l.4}, applied on balls of radius one contained in $B_2$, gives bounds for $D^2v$ and $D^3v$ in $B_1$, depending only on $n,p$. Since $\cA(x+rY)=\mathrm{g}^{K}A(Dv(Y))$, and the first two derivatives of $A(\cdot)$ are bounded on the annulus $\{1/2\leq \snr{z}\leq 3/2\}$, scaling back we obtain
\eqn{fluxloc}
$$
\sup_{B_{r}(x)}\snr{D^j\cA}\leq c\, \mathrm{g}^{K}r^{-j}=c\left(\frac{r}{c_{\sigma}}\right)^{K\sigma}r^{-j}\leq cr^{1+\theta_p-j}\,,\qquad j\in \{1,2\}\,,
$$
with $c\equiv c(n,p)$. In particular, $\snr{D\cA(x)}\leq c$. By Step 2, $\cA$ is thus differentiable at every point of $B_1$ and the first inequality in \rif{normflux2} holds.

\emph{Step 4: H\"older continuity of $D\cA$.} We extend the definition in \rif{defrx} by letting $r(x):=0$ when $Du(x)=0$. Let $x,y\in B_1$ and assume, as we may, that $\snr{Du(x)}\geq \snr{Du(y)}$, that is, $r(x)\geq r(y)$. If $r(x)=0$, then $D\cA(x)=D\cA(y)=0$ by Step 2. If $0<\snr{x-y}< r(x)$, the case $j=2$ of \rif{fluxloc} gives
$$
\snr{D\cA(x)-D\cA(y)}\leq cr(x)^{\theta_p-1}\snr{x-y}\leq c\snr{x-y}^{\theta_p}\,.
$$
Finally, if $\snr{x-y}\geq r(x)$, we use the case $j=1$ of \rif{fluxloc} at each of the two points (or Step 2, if $y$ is critical), to get
$$
\snr{D\cA(x)-D\cA(y)}\leq cr(x)^{\theta_p}+cr(y)^{\theta_p}\leq c\snr{x-y}^{\theta_p}\,.
$$
This proves \rif{normflux2}; in particular, $D\cA$ is continuous and $\cA\in C^{1,\theta_p}(B_1)$. The proof of Corollary \ref{c.1} is complete.

\subsection{Uniformity under regularization}\label{unisec} Let $v\in W^{1,p}(B_{2\ro})$ be a weak solution to the regularized equation \rif{regeq} in $B_{2\ro}\subset \ern$, for some $\eps\in (0,1]$, and consider the corresponding flux
$$
\cA_{\eps}:=(\eps^2+\snr{Dv}^2)^{\frac{p-2}{2}}Dv\,.
$$
As in Lemma \ref{l.2}(iii), the lifting $(x,z)\mapsto v(x)+\eps z$ is $p$-harmonic in $B_{2\ro}\times \er\subset \er^{n+1}$, and $\cA_{\eps}$ consists of the first $n$ components of its flux, restricted to $\{z=0\}$. Integrating along the vertical fibres of the $(n+1)$-dimensional ball of radius $2\ro$, which have length at most $4\ro$, the $L^p$-average of the gradient of the lifting on such a ball, raised to the power $p$, is bounded by $2\omega_n/\omega_{n+1}$ times the average of $(\eps^2+\snr{Dv}^2)^{p/2}$ on $B_{2\ro}$; here $\omega_k$ denotes the measure of the unit ball of $\er^k$. Applying \rif{fluxest} to the lifting therefore gives
$$
\ro\nr{D\cA_{\eps}}_{L^{\infty}(B_{\ro})}+\ro^{1+\theta_p}[D\cA_{\eps}]_{0,\theta_p;B_{\ro}}\leq c\left(\mint_{B_{2\ro}}(\eps^2+\snr{Dv}^2)^{p/2}\dx\right)^{\frac{p-1}{p}}\,,
$$
with $c\equiv c(n,p)$ independent of $\eps$. Here we have used that $\theta_p$, that is, the constant $c_0$ in \rif{sigp}, is the same in dimensions $n$ and $n+1$.

\subsection{Rigidity from the growth of the function: proof of Corollary \ref{c.2}}\label{hom5} Testing \rif{ph} with $u\eta^p$, where $\eta$ is a standard cut-off function between $B_{2R}$ and $B_{4R}$, and using Young's inequality, gives the Caccioppoli inequality
$$
\int_{B_{2R}}\snr{Du}^p\dx\leq \frac{c(p)}{R^{p}}\int_{B_{4R}}\snr{u}^p\dx\,,
$$
where all the balls are centred at the origin. By the assumption on the growth of $u$ it follows that
$$
\left(\mint_{B_{2R}}\snr{Du}^p\dx\right)^{1/p}\leq \frac{c}{R}\sup_{B_{4R}}\snr{u}=\texttt{o}(R^{\sigma_p})\qquad \mbox{as} \ R\to \infty\,.
$$
Then \rif{mainest2} gives $[Du]_{0,\sigma_p;B_{R}}\leq cR^{-\sigma_p}\texttt{o}(R^{\sigma_p})$, so that, letting $R\to \infty$, the gradient seminorm of $u$ vanishes on every fixed ball. Therefore $Du$ is constant. The last assertion follows since $p'=1+1/(p-1)<1+\sigma_p$.

\section{The equation with bounded right-hand side}\label{forsec}
In this section we prove Theorem \ref{t.1}. The passage from a strict gain for $p$-harmonic functions to the critical exponent
$$
\alpha:=\frac{1}{p-1}
$$
for solutions to \rif{pp} is by now standard, and it is closely related to the arguments in \cite{ATU1, ATU2}; see also \cite{KM4, KM5} for the general comparison scheme. We give the details since we want the excess, and not the full energy, to appear in the right-hand side of \rif{mainest1}. The main point here is that subtracting the average of the gradient does not preserve $p$-harmonicity, so that a nondegenerate regime has to be treated separately, and by linear arguments. Throughout the section $\sigma:=\sigma_p>\alpha$ is the exponent in \rif{sigp}, and $\cE(\cdot)$ is the excess functional defined in \rif{defexc}.

\subsection{Decay of the gradient oscillations}\label{for1} The following excess decay estimate upgrades \rif{mainest2}; estimates of this type, with a nonexplicit exponent, are classical, see for instance \cite[Theorem 3.2]{KM5}.
\begin{proposition}\label{p.8}
Let $h\in W^{1,p}(B_r)$ be $p$-harmonic in the ball $B_r\subset \ern$. Then
\eqn{excessdecay}
$$
\cE(h;B_{\lambda r})\leq c\lambda^{\sigma}\cE(h;B_r)\qquad \mbox{holds for every $\lambda\in (0,1/2]$}\,,
$$
where $c\equiv c(n,p)$.
\end{proposition}
\begin{proof}
By scaling we can assume that $B_r\equiv B_1$ is centred at the origin. We write $b:=(Dh)_{B_1}$ and $E:=\cE(h;B_1)$, and we fix a number $\eps_0\equiv \eps_0(n,p)\in (0,1)$, to be chosen in Step 2.

\emph{Step 1: The degenerate case $E\geq \eps_0\snr{b}$.} In this case
$$
\left(\mint_{B_1}\snr{Dh}^p\dx\right)^{1/p}\leq \snr{b}+E\leq \left(1+\frac{1}{\eps_0}\right)E\,,
$$
and \rif{mainest2}, used with $\ro=1/2$, gives $[Dh]_{0,\sigma;B_{1/2}}\leq cE$. By \rif{excmin} we conclude with
$$
\cE(h;B_{\lambda})\leq 2\left(\mint_{B_{\lambda}}\snr{Dh-Dh(0)}^p\dx\right)^{1/p}\leq 2\lambda^{\sigma}[Dh]_{0,\sigma;B_{1/2}}\leq c\lambda^{\sigma}E\,.
$$

\emph{Step 2: The nondegenerate case $E< \eps_0\snr{b}$.} Dividing $h$ by $\snr{b}$, which does not affect \rif{excessdecay}, we can assume that $\snr{b}=1$, so that the $L^p$-average of $\snr{Dh}$ on $B_1$ does not exceed $1+\eps_0\leq 2$. Applying \rif{classical} and \rif{mainest2} on balls of radius $1/16$ centred in $B_{7/8}$, as in Step 1 of Section \ref{hom3}, we get
\eqn{nondeg1}
$$
\nr{Dh}_{L^{\infty}(B_{7/8})}+[Dh]_{0,\sigma;B_{7/8}}\leq c_5\,,
$$
with $c_5\equiv c_5(n,p)$. We choose $\ro_1\equiv \ro_1(n,p)\in (0,1/8]$ such that $c_5(2\ro_1)^{\sigma}\leq 1/4$, so that the oscillation of $Dh$ on each ball $B_{\ro_1}(y)\subset B_{7/8}$ with $y\in B_{3/4}$ is at most $1/4$. If $\snr{Dh(y)-b}\geq 1/2$ for some $y\in B_{3/4}$, then $\snr{Dh-b}\geq 1/4$ on $B_{\ro_1}(y)\subset B_1$ and therefore $E\geq \ro_1^{n/p}/4$. This is impossible if we choose $\eps_0:=\ro_1^{n/p}/8$. With this choice we then have
\eqn{nondeg2}
$$
\frac12<\snr{Dh}<\frac32\qquad \mbox{in} \ B_{3/4}\,.
$$
By \rif{nondeg1} and \rif{nondeg2} we can apply Lemma \ref{l.4}, after scaling, on the balls $B_{1/4}(y)$ with $y\in B_{1/2}$, with the choice of the vector $b$ made here; since $p>2$, this yields
$$
\nr{D^2h}_{L^{\infty}(B_{1/2})}\leq c\nr{Dh-b}_{L^2(B_{3/4})}\leq cE\,.
$$
Using again \rif{excmin} we conclude with
$$
\cE(h;B_{\lambda})\leq 2\left(\mint_{B_{\lambda}}\snr{Dh-Dh(0)}^p\dx\right)^{1/p}\leq 2\lambda\nr{D^2h}_{L^{\infty}(B_{1/2})}\leq c\lambda E\leq c\lambda^{\sigma}E\,,
$$
and the proof is complete.
\end{proof}
\subsection{Comparison}\label{for2} We now compare solutions to \rif{pp} with $p$-harmonic functions.
\begin{lemma}\label{l.11}
Let $w\in W^{1,p}(B_r)$ be a weak solution to \trif{pp} in the ball $B_r\subset \ern$, with $f\in L^{\infty}(B_r)$, and let $h\in w+W^{1,p}_0(B_r)$ be the $p$-harmonic function in $B_r$ that agrees with $w$ on $\partial B_r$. Then
\eqn{comparison}
$$
\left(\mint_{B_r}\snr{Dw-Dh}^p\dx\right)^{1/p}\leq c\left(r\nr{f}_{L^{\infty}(B_r)}\right)^{\alpha}\,,
$$
where $c\equiv c(n,p)$.
\end{lemma}
\begin{proof}
We subtract the weak formulations of the two equations and test with $w-h\in W^{1,p}_0(B_r)$. Using Lemma \ref{l.1} and then Poincar\'e inequality, we find
\begin{flalign*}
\frac{2^{2-p}}{p-1}\mint_{B_r}\snr{Dw-Dh}^p\dx&\leq \mint_{B_r}(A(Dw)-A(Dh))\cdot (Dw-Dh)\dx=\mint_{B_r}f(w-h)\dx\\
&\leq cr\nr{f}_{L^{\infty}(B_r)}\left(\mint_{B_r}\snr{Dw-Dh}^p\dx\right)^{1/p}\,,
\end{flalign*}
and \rif{comparison} follows, as $\alpha=1/(p-1)$.
\end{proof}
\subsection{Iteration and proof of Theorem \ref{t.1}}\label{for3} Let $B_{2\ro}\equiv B_{2\ro}(x_0)\Subset \Omega$ and set $\mathrm{M}:=\nr{f}_{L^{\infty}(B_{2\ro})}$. We fix a ball $B_r\equiv B_r(x)\subset B_{2\ro}$ and let $h$ be the function of Lemma \ref{l.11}. Replacing a gradient by another one in the excess costs at most twice their distance in $L^p$-average, i.e.,
$$
\cE(w;B)\leq \cE(h;B)+2\left(\mint_{B}\snr{Dw-Dh}^p\dx\right)^{1/p}\,,
$$
and similarly with the roles of $w$ and $h$ exchanged. Moreover, the average of $\snr{Dw-Dh}^p$ on $B_{\lambda r}$ is at most $\lambda^{-n}$ times the one on $B_r$. Using \rif{excessdecay} between the two replacements, and then \rif{comparison}, for every $\lambda\in (0,1/2]$ we obtain
\eqn{decayw}
$$
\cE(w;B_{\lambda r})\leq c_3\lambda^{\sigma}\cE(w;B_r)+c_4\lambda^{-n/p}(r\mathrm{M})^{\alpha}\,,
$$
where $c_3,c_4$ depend only on $n,p$. We now choose $\lambda\equiv \lambda(n,p)\in (0,1/4)$ such that
$$
c_3\lambda^{\sigma-\alpha}\leq \frac12\,.
$$
This is the point where the strict inequality $\sigma>\alpha$ between the two exponents, that is, Theorem \ref{t.2}, is used. Let $x\in B_{\ro}$ and, for $r\in (0,\ro]$, set $\mathfrak{F}(r):=r^{-\alpha}\cE(w;B_r(x))$. Then \rif{decayw} reads as
$$
\mathfrak{F}(\lambda r)\leq \frac12\, \mathfrak{F}(r)+c_4\lambda^{-n/p-\alpha}\mathrm{M}^{\alpha}\,,\qquad \mbox{so that}\qquad \mathfrak{F}(\lambda^i\ro)\leq 2^{-i}\mathfrak{F}(\ro)+2c_4\lambda^{-n/p-\alpha}\mathrm{M}^{\alpha}
$$
holds for every integer $i\geq 0$. For radii lying between two consecutive powers of $\lambda$ we use that $\cE(w;B_s(x))\leq 2\lambda^{-n/p}\cE(w;B_r(x))$ whenever $\lambda r\leq s\leq r$, which follows from \rif{excmin}; similarly, $\cE(w;B_{\ro}(x))\leq 2^{1+n/p}\cE(w;B_{2\ro})$. All in all, we have proved that
\eqn{campanato}
$$
\cE(w;B_r(x))\leq c\, \mathrm{H}\, r^{\alpha}\quad \mbox{for every $x\in B_{\ro}$ and $r\in (0,\ro]$}\,,\qquad \mathrm{H}:=\ro^{-\alpha}\cE(w;B_{2\ro})+\mathrm{M}^{\alpha}\,,
$$
with $c\equiv c(n,p)$. The passage from the Campanato type estimate \rif{campanato} to H\"older continuity is classical; we recall the argument for completeness. By \rif{campanato}, the averages of $Dw$ on $B_r(x)$ and on $B_{r/2}(x)$ differ by at most $2^{n/p}c\,\mathrm{H}r^{\alpha}$. Summing over the halved radii shows that the value of $Dw$ at any Lebesgue point $x\in B_{\ro}$ differs from the average on $B_r(x)$ by at most $c\,\mathrm{H}r^{\alpha}$. Let now $x,y\in B_{\ro}$ be two Lebesgue points of $Dw$ and $\textnormal{d}:=\snr{x-y}$. If $\textnormal{d}\leq \ro/2$, we compare the averages on $B_{\textnormal{d}}(x)$ and $B_{\textnormal{d}}(y)$ with the one on $B_{2\textnormal{d}}(x)$, which contains both balls; if $\textnormal{d}>\ro/2$, we compare the averages on $B_{\ro}(x)$ and $B_{\ro}(y)$ with the one on $B_{2\ro}$. In both cases \rif{campanato} gives
$$
\snr{Dw(x)-Dw(y)}\leq c\,\mathrm{H}\snr{x-y}^{\alpha}\,.
$$
Thus $Dw$ agrees almost everywhere in $B_{\ro}$ with an $\alpha$-H\"older continuous vector field, and therefore $w\in C^{1,\alpha}(B_{\ro})$, with
$$
\ro^{\alpha}[Dw]_{0,\alpha;B_{\ro}}\leq c\ro^{\alpha}\mathrm{H}=c\,\cE(w;B_{2\ro})+c\left(\ro\nr{f}_{L^{\infty}(B_{2\ro})}\right)^{\alpha}\,,
$$
which is \rif{mainest1}. The function in \rif{model} shows that the exponent $\alpha$ cannot be improved, even for constant right-hand sides. The proof of Theorem \ref{t.1} is complete.

\appendix

\section{Clearing the denominators in the Hermite test}\label{appA}
Here we give the details of the computations of Section \ref{gau8}. We use the notation in \rif{deflambda}, \rif{defVC}, \rif{defDk} and \rif{polynomial}. In order to clear all the denominators of $Q_k(a)-k/1000$ at once, we write
$$
\tx=\frac{\mathsf{X}}{\mathsf{u}}\,,\qquad V_k=\frac{\mathsf{V}}{\mathsf{u}}\,,\qquad \rho=\frac{\mathsf{R}}{\mathsf{u}}\,,\qquad a=\frac{\mathsf{A}_0}{\mathsf{s}}
$$
and set
$$
\left\{
\begin{array}{c}
\displaystyle \mathsf{W}:=\mathsf{X}+\mathsf{u}\,,\qquad \mathsf{A}:=\mathsf{X}^2+4\mathsf{X}\mathsf{u}+2\mathsf{u}^2\,,\qquad \mathsf{Z}:=\mathsf{X}+2\mathsf{V}(k-2)\,,\qquad \mathsf{E}:=2\mathsf{X}(2\mathsf{X}+\mathsf{u})\,,\\ [8pt]
\displaystyle \mathsf{L}:=\mathsf{E}\mathsf{u}+\mathsf{A}\mathsf{R}k\,,\qquad \mathsf{D}:=\mathsf{E}\mathsf{u}+\mathsf{W}^2\mathsf{R}k\,,\qquad \mathsf{T}:=\mathsf{X}\mathsf{A}_0-k\mathsf{u}\mathsf{s}\,.
\end{array}\right.
$$
A direct substitution of $\lambda$, $\mu$ and $\delta$ from \rif{deflambda} in \rif{polynomial} gives the identity
\begin{flalign}\label{cleared}
\notag \mathsf{u}^2\mathsf{s}^2\mathsf{W}^2\mathsf{Z}\mathsf{L}\left(Q_k(a)-\frac{k}{1000}\right)&=\left[\mathsf{A}\left(\mathsf{A}_0^2-k(k-1)\mathsf{s}^2\right)-\frac{\mathsf{u}^2\mathsf{s}^2k}{1000}\right]\mathsf{W}^2\mathsf{Z}\mathsf{L}\\
\notag &\quad -2\mathsf{X}\mathsf{A}kC_k\mathsf{Z}\mathsf{L}\mathsf{u}\mathsf{s}^2+\mathsf{X}^3\mathsf{A}\mathsf{L}k(k-1)\mathsf{s}^2\\
&\quad -\mathsf{A}\mathsf{Z}\left[\mathsf{D}\mathsf{T}^2+\mathsf{E}\tb k\mathsf{T}\mathsf{u}^2\mathsf{s}+\frac12\tb^2k^2\mathsf{X}\mathsf{A}\mathsf{u}^2\mathsf{s}^2\right]\,.
\end{flalign}
For instance, $\lambda F=\mathsf{A}/\mathsf{u}^2$ and $4\delta=\mathsf{E}/\mathsf{W}^2$. In the first case of Section \ref{gau8} we take $\mathsf{u}=\mathsf{s}=1$. In the second case we take $\mathsf{u}=t^2$, and $\mathsf{s}=t$ for $k=1$ and $k\geq 3$, while $\mathsf{s}=1$ for $k=2$. All the factors multiplying $Q_k(a)-k/1000$ in the left-hand side of \rif{cleared} are positive: for $\mathsf{Z}$ only the case $k=1$ needs attention, and there $\mathsf{X}-2\mathsf{V}$ is positive for both sets of parameters.

In the second case the common factor $t^2$ is divided out after the reduction $\mathfrak{g}^2=1-\mathfrak{g}$, and then the substitution $t=\tau/(3+3\tau)$ is made. To be precise, let $c_{abl}$ denote the coefficient of $j^az^bt^l$ after the division by $t^2$, and let $m$ be the degree in $t$. After the substitution and the multiplication by $(3+3\tau)^m$, the coefficient of $j^az^b\tau^r$ is
$$
\sum_{l=0}^{r}3^{m-l}\binom{m-l}{r-l}c_{abl}\,,\qquad 0\leq r\leq m\,.
$$
This formula gives a short way of repeating the test. Every coefficient is computed in $\mathbb{Q}[\mathfrak{g}]/(\mathfrak{g}^2+\mathfrak{g}-1)$ before testing the two rational endpoints $0.618033$ and $0.618034$. The complete list of counts is the following one; the last column gives the least power of $\tau$ occurring without a factor $j$ or $z$, with zero denoting the constant term in the first case.
\begin{center}
\begin{tabular}{@{}clrrr@{}}
\toprule
Case & Degree $k$ & $m$ & Nonzero coefficients & Least power of $\tau$\\
\midrule
1 & $1$   & -- &3&0\\
1 & $2$   & -- &3&0\\
1 & $3+j$ & -- &12&0\\
1 & $4+j$ & -- &12&0\\
2 & $1$   &12 &36&0\\
2 & $2$   &14 &43&2\\
2 & $3+j$ &12 &144&1\\
\bottomrule
\end{tabular}
\end{center}
For example, in the second case with $k=2$, the term of degree two in $\tau$ and of degree zero in $z$ is
$$
\left(\frac{966491357184}{25}\,\mathfrak{g}-\frac{13878075783168}{625}\right)\tau^2\,,
$$
whose coefficient is larger than $1.68\cdot 10^9$ already at the lower rational endpoint. The absence of a constant term here is harmless, since $t>0$ implies $\tau>0$.

In the supplement, the program \code{checks/cross.py} starts from the inverse of the two by two matrix in Section \ref{gau7}, and verifies identity \rif{cleared} before expanding the seven polynomials. This provides a check on the algebra preceding the coefficient tests. A second, independent way of checking the seven polynomials is described at the end of Appendix \ref{appJ}.

\section{Profile coefficients}\label{appB}
\subsection{Bounded exponents}\label{appB1} The profile \rif{profile} is prescribed on twelve segments in the variable $K$. Each row of the following table specifies the two nodes of a segment. Nodes $6$ and $7$ both have $K=2$ and belong to different segments; there is no interpolation between them.
\begin{center}
\small\resizebox{.76\linewidth}{!}{%
\begin{tabular}{@{}lrrrr@{}}\toprule
Segment & Left node & Right node & $K$ at the left & $K$ at the right \\ \midrule
lx & 1 & 2 & 1457520/1048576 & 3/2 \\
l0 & 2 & 3 & 3/2 & 13/8 \\
l1 & 3 & 4 & 13/8 & 7/4 \\
l2 & 4 & 5 & 7/4 & 15/8 \\
l3 & 5 & 6 & 15/8 & 2 \\
a & 7 & 8 & 2 & 5/2 \\
b & 8 & 9 & 5/2 & 3 \\
c & 9 & 10 & 3 & 4 \\
d & 10 & 11 & 4 & 5 \\
e & 11 & 12 & 5 & 6 \\
f & 12 & 13 & 6 & 7 \\
g & 13 & 14 & 7 & 8 \\
\bottomrule\end{tabular}}
\end{center}
The tables of the coefficients at the nodes are read as follows. Let $L$ and $R$ denote the left and the right node of a segment, corresponding to the values $K_L<K_R$, and let $C_i^{(L)},C_i^{(R)}$ be the integers appearing in one coefficient column, at the index $i$. For $K_L\leq K\leq K_R$, the value of the corresponding coefficient in \rif{profile} is
$$
2^{-20}\left((1-\varkappa)C_i^{(L)}+\varkappa C_i^{(R)}\right)\,,\qquad \varkappa:=\frac{K-K_L}{K_R-K_L}\in [0,1]\,.
$$
The same interpolation parameter $\varkappa$ is used for all the six columns and for every $i$. For instance, segment \code{c} joins nodes $9$ and $10$, so that $\varkappa=K-3=p-4$, and its first two coefficients are
$$
2^{20}\pq_0=285623+49914\varkappa\,,\qquad 2^{20}\pg_0=-969240+293162\varkappa\,.
$$
At $p=5$ this gives $\pq_0=335537/2^{20}$ and $\pg_0=-676078/2^{20}$. Inserting them in \rif{profile}, the part of the summand with $i=0$ involving these two coefficients is $x(\pg_0+\pq_0y)$. The example at the end of Appendix \ref{appG} uses the last $1/64$ of this interpolation interval.

In the table below, the columns are in the order of the input files, that is $\pq,\pg,\pt,\pv,\pa,\pw$, so that $\pg_i$ is the coefficient which is independent of $y$ and $j$. All the six columns are multiplied by $2^{20}$. The indices $i\leq 4$ that are omitted correspond to zero coefficients.
\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.01}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
Node & $i$ & $2^{20}\pq_i$ & $2^{20}\pg_i$ & $2^{20}\pt_i$ & $2^{20}\pv_i$ & $2^{20}\pa_i$ & $2^{20}\pw_i$\\ \midrule
1 & 0 & 209127 & -633651 & 552966 & 1129179 & -135215 & -999852 \\
1 & 1 & -123370 & 631486 & -656808 & -1852432 & 842529 & 1141850 \\
1 & 2 & 98048 & -307560 & 377234 & 733356 & -476033 & -249155 \\
2 & 0 & 274869 & -741810 & 605149 & 1225907 & -362031 & -817760 \\
2 & 1 & -51768 & 764672 & -1028299 & -1773545 & 1009969 & 367127 \\
2 & 2 & -8601 & -380761 & 677146 & 571559 & -513815 & 274205 \\
3 & 0 & 446164 & -918770 & 544641 & 1661167 & -712541 & -1173581 \\
3 & 1 & -248089 & 944095 & -865723 & -2539597 & 1834760 & 837411 \\
3 & 2 & 96768 & -455982 & 555843 & 944917 & -1060111 & 207663 \\
4 & 0 & 344212 & -924971 & 482379 & 1258020 & -4160 & -868106 \\
4 & 1 & -80334 & 872549 & -641771 & -1248509 & 19820 & 547730 \\
4 & 2 & 9769 & -384242 & 283837 & 95280 & 117970 & -454209 \\
5 & 0 & 407029 & -1107391 & 501635 & 1865057 & -691061 & -1068349 \\
5 & 1 & -11319 & 1080247 & -873491 & -2888522 & 1881716 & 439394 \\
5 & 2 & -70257 & -495530 & 598410 & 1165531 & -1127448 & 722296 \\
6 & 0 & 336992 & -1119589 & 309205 & 1825851 & -352765 & -1057232 \\
6 & 1 & 62536 & 1033328 & -226944 & -2593234 & 1402660 & 576589 \\
6 & 2 & -66699 & -463764 & 107827 & 867200 & -869090 & 230274 \\
7 & 0 & 429003 & -832674 & 146674 & 775671 & 167286 & -455415 \\
7 & 1 & -178673 & 765645 & -360627 & -340760 & -145265 & -226305 \\
7 & 2 & 24 & -310354 & 160046 & -411609 & 50733 & -79878 \\
8 & 0 & 327013 & -970134 & 205627 & 1234461 & 277534 & -944745 \\
8 & 1 & 247118 & 680549 & -299319 & -885543 & -433288 & 649558 \\
8 & 2 & -290375 & -174895 & 27057 & -123633 & 187857 & -588919 \\
\midrule
9 & 0 & 285623 & -969240 & 83375 & 1149631 & 445081 & -863005 \\
9 & 1 & 341281 & 649614 & -116796 & -621108 & -926661 & 329625 \\
9 & 2 & -358406 & -155738 & -55130 & -256874 & 469221 & -490024 \\
10 & 0 & 335537 & -676078 & 52835 & 846891 & 114777 & -632259 \\
10 & 1 & 276292 & 259025 & -70477 & -209633 & -392171 & -261802 \\
10 & 2 & -290862 & -16643 & -133078 & -78254 & 44057 & -274374 \\
11 & 0 & 310452 & -1149009 & 128209 & 1207435 & 627426 & -831741 \\
11 & 1 & 482418 & 1233786 & -701801 & -1590050 & -2286399 & 1922480 \\
11 & 2 & -819336 & -879388 & 810507 & 1618771 & 3032597 & -3139206 \\
11 & 3 & 299169 & 271413 & -368973 & -717006 & -1223290 & 1187753 \\
12 & 0 & 531386 & -1185869 & 14336 & 1135275 & 766200 & -942274 \\
12 & 1 & -163680 & 1390091 & -604028 & -1141330 & -2689353 & 1913047 \\
12 & 2 & -266814 & -986154 & 768492 & 782408 & 3568238 & -2668829 \\
12 & 3 & 136013 & 274923 & -290295 & -253686 & -1227656 & 1021234 \\
13 & 0 & 460797 & -1459335 & -4865 & 1304229 & 1015850 & -845404 \\
13 & 1 & 281281 & 2632104 & -498409 & -3234511 & -4632441 & 3609408 \\
13 & 2 & -1567348 & -3675909 & 596912 & 5840055 & 9214771 & -8088149 \\
13 & 3 & 1696743 & 2869082 & -302661 & -4749273 & -7466973 & 7431153 \\
13 & 4 & -642683 & -937511 & 92096 & 1365613 & 2401596 & -2507523 \\
14 & 0 & 419603 & -1711903 & -107935 & 1544818 & 1044760 & -764812 \\
14 & 1 & 23085 & 3836434 & 350486 & -6291131 & -4957750 & 5233822 \\
14 & 2 & -774118 & -6139286 & -1709703 & 13160732 & 12065945 & -12896126 \\
14 & 3 & 1161163 & 4928248 & 2048170 & -11587250 & -12328050 & 12977687 \\
14 & 4 & -649550 & -1535877 & -673655 & 3719253 & 5025407 & -4411148 \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Large exponents}\label{appB2} There are three profiles, each used on an interval of values of $k=1/\sqrt{K}$. The endpoints of the intervals in the first table are multiplied by $2^{20}$, and the three coefficient columns in the second table are multiplied by $2^{26}$; the row index $i$ in the latter starts at zero and corresponds to the coefficient $\pp_i$ in \rif{defPsi}-\rif{defg}.
\begin{center}
\small\resizebox{.64\linewidth}{!}{%
\begin{tabular}{@{}lrr@{}}\toprule
Profile & $2^{20}k_{\min}$ & $2^{20}k_{\max}$ \\ \midrule
0 & 178257 & 371196 \\
1 & 83886 & 178258 \\
2 & 0 & 83887 \\
\bottomrule\end{tabular}}
\end{center}
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrr@{}}
\toprule
$i$ & $2^{26}\pp_i$, profile 0 & $2^{26}\pp_i$, profile 1 & $2^{26}\pp_i$, profile 2\\ \midrule
0 & 38489506 & 40414324 & 44437712 \\
1 & 158234674 & 144819486 & 110112542 \\
2 & 42591131 & 56321883 & 63072604 \\
3 & 6290938 & 7019380 & -3649484 \\
4 & -18614712 & -4769988 & -2015947 \\
5 & -7690459 & -8219283 & -6985249 \\
6 & -259797 & -8644631 & -7040232 \\
7 & -2071454 & -2908553 & -266951 \\
8 & -6557545 & -9254983 & 289146 \\
9 & 8668840 & -6764896 & 9803420 \\
10 & 708640 & -6998366 & 3984414 \\
11 & -6486805 & -7809829 & -355104 \\
12 & -4264801 & -6646374 & 3881891 \\
13 & 6036709 & -918701 & 10392850 \\
14 & 9169030 & -4531264 & 8068270 \\
15 & -3392065 & -8149530 & 8119949 \\
16 & 550088 & -4098459 & 31464 \\
17 & -1339557 & -2199077 & 2072970 \\
18 & 775110 & 386138 & 2511486 \\
19 & 4446831 & -508373 & 1917270 \\
20 & -534380 & -1237261 & 5831058 \\
21 & 82293 & -3846753 & 1942211 \\
22 & 1581000 & -280752 & 102718 \\
23 & 8600414 & 3312255 & -8878801 \\
24 & -16426146 & -18871761 & -23486664 \\
25 & -1059521 & -82156 & 4455396 \\
26 & 9939035 & 36961231 & -39557720 \\
27 & -13028880 & -23967697 & -36958236 \\
28 & 62012740 & 63476953 & 83144991 \\
29 & 45831846 & 34604762 & 7329793 \\
\bottomrule
\end{tabular}
\end{center}
In particular, for the three profiles we have $1/2<A,B<3$ and $1/2<\tau<1$, while the squares of the upper endpoints of the intervals do not exceed $(371196/2^{20})^2<1/2$; this is the condition $\tau>k^2$ required in Section \ref{lar1}.

\section{Arithmetic of the large-exponent scalar test}\label{appC}
The coordinates of Section \ref{ver1} remove all the square roots from the five scalar tests for large exponents. On $[-1,1]^4$ we retain, for each quantity, a centre $\mathrm{c}$, a linear form $\mathrm{l}$ and an absolute bound $\mathrm{R}$ for the remainder, and we write $\mathrm{e}:=\nr{\mathrm{l}}_1+\mathrm{R}+2^{-38}$, where $\nr{\mathrm{l}}_1$ is the sum of the absolute values of the coefficients of $\mathrm{l}$. The remainder of the product of two such models is bounded by $\snr{\mathrm{c}}\mathrm{R}'+\snr{\mathrm{c}'}\mathrm{R}+\mathrm{e}\mathrm{e}'$. For the reciprocal we retain $1/\mathrm{c}-\mathrm{l}/\mathrm{c}^2$; if $\mathrm{d}:=\mathrm{c}-\mathrm{e}-2^{-38}\geq 1/4$, the remainder is at most $(\mathrm{R}+\mathrm{e}^2/\mathrm{d})/\mathrm{c}^2$, by the exact formula for the first-order remainder of the reciprocal.

The scalar test uses binary64 arithmetic rounded to nearest. Both the absolute value of the centre, and the sum of the magnitudes of the slopes plus the radius, are required to be at most $64$. The allowance for norms and scalar comparisons is $2^{-38}$. After each arithmetic operation on the models, $2^{-30}$ is added to the remainder. For the reciprocal, the largest nonnegative expression of the radius before the inflation is less than $270000$; with $\mathrm{u}=2^{-53}$, its absolute error is bounded by $10\mathrm{u}$ times this bound, up to higher orders and underflow. Rounding the five retained coefficients costs less than $2^{-34}$ in total, so that the inflation suffices. The input constants and the midpoints are dyadic, and cyclic bisection at total depth at most $120$ gives at most thirty halvings per coordinate. An unsuccessful enclosure requires subdivision, and a failure due to the depth limit never constitutes a pass. These estimates concern the scalar test only.

\section{The matrices for bounded exponents}\label{appD}
We describe how the file \code{verify/geometry.h} of the supplement evaluates the forms in \rif{boundedmain}-\rif{boundedmixed}. Two different seven-dimensional spaces are involved in this computation, and it is useful to keep them distinct. The first one records the angular velocities and the displacement, that is, the arguments of the form $\cG$ in \rif{defcG}. The second one records the free entries of the two Hessians and their common homogenizing variable, that is, the coefficients in \rif{param}. The passage from the latter to the former is a random linear map, and taking expectations gives the angular contribution to \rif{boundedmain}.

\subsection{The profile and its derivatives}\label{appD1} Each row of the input gives $2^{20}K$, followed by the six columns $(\pq,\pg,\pt,\pv,\pa,\pw)$ of the table in Appendix \ref{appB1}, each multiplied by $2^{20}$ and padded to length five. Lines 35--41 of \code{verify/main.cpp} interpolate the rows, and store the value at the centre and the slope in the fourth local coordinate; the specialization of \code{Geo<J>::coeff} in \code{jet.h} inserts both in the Taylor model. An index is dropped only when all its coefficients and all their slopes vanish, and the same holds for all the higher indices. At $K=2$ the final row of segment \code{l3} and the initial row of segment \code{a} are used separately, and no interpolation joins these two rows.

In \code{Geo::init}, lines 70--86, the members \code{k}, \code{tau}, \code{p} and \code{root} stand for $K$, $K-1$, $2/K$ and $\sqrt{K}-1$, respectively. In particular, \code{p} is the coefficient $2\gamma$ of the distance term, whereas the equation still has exponent $K+1$. Lines 90--106 evaluate the nine scaled derivatives in \rif{nine}, according to the formulae in \rif{nine2}; for instance, the term $-\pt_ix^{i-1}h^4$ of \rif{cidi} contributes $-4(i-1)\pt_i\al y$ to the summand of $\tE$ with index $i$, after removing the common factor $x^i$, and for $i=0$ this term survives as $+4\pt_0\al y$. Lines 107--117 give $v_{\nu}$, $G_{\nu}$, $z$, the tangent coefficients $q_{\sg},\varpi_{\sg}$ in \rif{grads}, and $v_+,v_-$ in \rif{vsigma}. Lines 121--141 build \code{hess}, which is the matrix of $\cG$ in the coordinates
\eqn{sevencoord}
$$
(t_+,u_+,t_-,u_-,Z'\cdot m,Z'\cdot d,Z'\cdot \ell)\,.
$$
In each coordinate direction, \code{dn} is $P_{\nu}Z'$, while \code{dx}, \code{dh}, \code{dj} are $\delta_x,\delta_h,\delta_j$ in \rif{deltas}. The polarization of the term $-\tA D_+\cdot D_-$ in \rif{LF} gives the two products with coefficient $-\tA/2$ in line 133. Line 136 multiplies the contribution of $F$ by $x$ before adding the distance terms, and lines 137--140 add $L_0$ from \rif{L0}; equal parity of the first four indices selects the two coordinates $t_{\pm}$ or the two coordinates $u_{\pm}$.

\subsection{From angular velocities to the principal block}\label{appD2} We write $H_{\sg i}$, $0\leq i\leq 3$, for the four matrices appearing in \rif{param}, that is, $sN_0$, $P_1\otimes P_1$, $sP_1\odot P_2$ and $sP_2\otimes P_2$ at the endpoint $\sg$. In \code{Side::init} the variables \code{k}, \code{U}, \code{W}, \code{Hstar} at a given endpoint are $b_{\sg}$, $P_1$, $P_2$, $N_0$; in particular, \code{Side::k} is a vector. The columns \code{alpha} and \code{omega} in lines 51--52 are $H_{\sg i}b_{\sg}/s$ and $H_{\sg i}\ell/s$. The only matrix without a visible factor $s$ is $P_1\otimes P_1$, and its columns reduce to $-\sg P_1/\rho_{\sg}$ and zero by \rif{P1b}. The two vectors stored in \code{acc} are these columns multiplied by $B_{\sg}$. Indeed, the symmetry of $B_{\sg}$ and $H_{\sg i}$ gives, for instance
$$
\frac{b_{\sg}\cdot H_{\sg i}X_{\sg}}{s}=\left(\frac{B_{\sg}H_{\sg i}b_{\sg}}{s}\right)\cdot \xi_{\sg}\,.
$$
For each pair $(\sg,i)$ let $\mathrm{f}_{\sg i}$ be the $7\times 3$ array whose two angular rows relative to that endpoint, in the coordinates \rif{sevencoord}, are the transposes of these coefficient vectors; its last three rows are $\sg B_{\sg}$ when $i=0$ and zero otherwise, and all the remaining rows vanish. With $\mathbb{G}$ denoting the matrix \code{hess}, lines 161--170 of \code{Full::form} store $\mathrm{f}_{\sg i}$ and $\mathbb{G}\mathrm{f}_{\sg i}$ in \code{f} and \code{h}. Thus the angular contribution to the entry of $Q_7$ relative to two columns is
$$
\EE\left[(\mathrm{f}_{\sg i}\xi_{\sg})^{T}\, \mathbb{G}\, (\mathrm{f}_{\sg' l}\xi_{\sg'})\right]\,.
$$
At the same endpoint this is a sum of rowwise scalar products. For opposite endpoints, the pairing of a row $\mathrm{v}^{T}$ relative to the endpoint $+$ and of a row $\mathrm{w}^{T}$ relative to the endpoint $-$ is $\mathrm{v}\cdot O\mathrm{w}$, in accordance with \rif{defO}. Lines 182--188 either record the coefficient matrix $\mathrm{v}\otimes \mathrm{w}$, for the search of $O$, or evaluate this expression with the selected $O$. The order matters, as $O$ need not be symmetric.

Two factors of two in the implementation deserve attention. The endpoint index $\mathrm{n}\in \{0,1\}$ of the program corresponds to $\sg=1-2\mathrm{n}$. For $i>0$ the column number is $3\mathrm{n}+i$, but the two columns with $i=0$ both have number zero; hence their cross product contributes twice to the diagonal entry in line 189. Similarly, the term $-2K\sg\lambda_0z\cdot H_{\sg}e_{\sg}$ in \rif{boundedmain} contributes $-K\sg z\cdot H_{\sg i}e_{\sg}$ to the entry $(0,3\mathrm{n}+i)$ for $i>0$, and twice that expression with $i=0$ to the entry $(0,0)$; this is line 173. Line 172 supplies the two squared norms in \rif{boundedmain}.

\subsection{The transversal blocks and the limiting faces}\label{appD3} For $i\in \{1,2\}$ we denote by $P_{\sg i}$ the vector $P_i$ in \rif{basis} relative to the endpoint $\sg$, and set
$$
\mathrm{l}_{\sg i}:=(P_{\sg i}\cdot b_{\sg},P_{\sg i}\cdot \ell)^{T}\,,\qquad \Xi_{\sg i}:=(B_{\sg}P_{\sg i})\cdot \xi_{\sg}\,.
$$
Let $\mathbb{G}_{\sg\sg'}$ be the $2\times 2$ angular submatrix of $\mathbb{G}$ relative to the endpoints $\sg,\sg'$. Lines 193--205 give
$$
(Q_4)_{\sg i,\sg' l}=x\, \delta_{\sg\sg'}P_{\sg i}\cdot P_{\sg' l}+\mathrm{l}_{\sg i}^{T}\mathbb{G}_{\sg\sg'}\mathrm{l}_{\sg' l}+(xM)_{\sg\sg'}\, \EE[\Xi_{\sg i}\Xi_{\sg' l}]\,.
$$
Only the last term depends on $O$. Its multiplier is $1/2+xv_{\sg}$ on the diagonal and $-(1+x\tA)/2$ off the diagonal. The purely transversal block uses instead the identities
$$
v_++v_-=\tA(1-2x)-xv_{\nu}\,,\qquad v_+-v_-=-s(\tB j+x\tC\al)\,,
$$
that give \rif{boundedpure} after the congruence described before it; these are exactly the entries of \code{Md} in lines 118--120.

At the face $s=0$ we have $\rho_{\sg}=1$, $P_1=m$, $P_2=\ell$, $G_{\nu}=0$ and $M_2=\diag (L_*,2)$. For instance, at this face the mixed form reduces to
$$
\frac12\left((Y_+-Y_-)\cdot \ell\right)^2+\frac12\, \EE\left[(Y_+\cdot X_+-Y_-\cdot X_-)^2\right]\,,
$$
and the principal block has the finite columns computed above. These are the values of the extended matrices in the chosen coordinates; there is no claim that the function $\Phi$ in \rif{quotient} itself extends to equal directions. At the other face, $c=0$, we have $j=0$ and $e_+=-e_-$; no step divides by $c$, so that the same formulae apply for any admissible completion of $d$ to a frame. This accounts for both the endpoints of the interval of $\theta$.

\section{The matrices for large exponents}\label{appE}
We give the correspondence between the second variation of Section \ref{larsec} and the file \code{large/geometry.h} of the supplement. The distinction between two bases is useful throughout. Spatial vectors have coordinates in the basis $\{m,d,\ell\}$. A vector of coefficients of a random linear form acts instead on the triple of random coordinates in \rif{Xlarge}, that is, on
$$
\boldsymbol{\xi}_{\sg}:=(\xi_{\sg 0},\xi_{\sg 1},\xi_{\sg 2})^{T}\,,\qquad \mbox{where}\qquad X_{\sg}=\frac{\xi_{\sg 0}}{k}\,e_{\sg}+\xi_{\sg 1}b_{\sg}+\xi_{\sg 2}\ell\,.
$$
Thus the scalar product of two coefficient vectors relative to the same endpoint computes the expectation of the product of the two forms, while for opposite endpoints, with the endpoint $+$ first, the rule is
$$
\EE\left[(\mathrm{v}\cdot \boldsymbol{\xi}_+)(\mathrm{w}\cdot \boldsymbol{\xi}_-)\right]=\mathrm{v}\cdot O\mathrm{w}\,.
$$
This fixes the orientation of $O$, also when $O$ is not symmetric. The array index $\mathrm{n}\in \{0,1\}$ of the program stands for $\sg=1-2\mathrm{n}$.

\subsection{The Hessian in the program coordinates}\label{appE1} Lines 77--110 of \code{Geo::init} evaluate the two charts of Section \ref{lar6}, the profile and its derivatives. In particular, \code{dr2} and \code{dxy} are the contributions of the last four terms of $g$ in \rif{defg} to $g'$ and to $c^2x^2g''$, respectively. The polynomial part of $T_*$ in \rif{defT} is $c^2x(\pp_{23}+4\pp_{24}x+9\pp_{25}x^2)$, since differentiating twice a monomial with $x\, {\rm d}/{\rm d}x$ multiplies it by the square of its degree. The loop over the indices $(i,l)$ of \rif{defPsi} reads each coefficient of $\Psi$ at the position $2+i(i+1)/2+l$, and differentiates the monomial with exponents $(i-l,l)$.

In lines 111--123, \code{gz} is $G_Z$, and the vector passed as \code{G} to \code{Side::init} is $A^*_{\sg}=\eta_{\sg}R-\alpha_{\sg}G_Z$ from \rif{defd0}. Its two tangent components determine the constraint \rif{constrained}. Its radial component is needed, too, since $\code{rad}=kA^*_{\sg}\cdot e_{\sg}=r_{\sg}$ occurs in the curvature term of \rif{acceleration}. The two minus signs in line 122 implement the first and the last relation in \rif{derivatives}.

The symmetric array \code{H} represents the angular and the separation terms along the auxiliary path of Section \ref{lar2}. Its coordinates are, in the order
\eqn{ninecoord}
$$
(t_+,u_+,t_-,u_-,W_0\cdot m,W_0\cdot d,W_0\cdot \ell,\mathfrak{z}_1,\mathfrak{z}_2)\,,
$$
where here $u_{\sg}$ denotes the scalar component along $\ell$. For each of the first four coordinate vectors, let $\mathrm{v}_i$ be the corresponding value of $D_{\sg}$, which is either $sb_{\sg}$ or $s\ell$; then, in the notation of \rif{defgs}, $S=-\alpha_{\sg}\mathrm{v}_i$ and $J=(\mathrm{v}_i\cdot R)\mathfrak{g}_{\sg}$. A coordinate of $W_0$ gives $S=W_0$ and $J=0$, whereas a coordinate of $\mathfrak{z}$ gives $S=0$ and $J=-\mathfrak{z}$. These are the three cases in lines 137--144. In lines 145--150 the arrays \code{Rp}, \code{y0}, \code{yp}, \code{qp} store the resulting columns of $R'$, $y_0'$, $y'$ and $q'$ from \rif{path} and \rif{qder}; in particular, \code{y0} stores a derivative.

For $i<4$, line 155 forms the bilinear expression
$$
\mathrm{aux}_{il}:=\eta_{\sg}\mathrm{v}_i\cdot R'_l-(G_Z\cdot \mathrm{v}_i)(\mathfrak{g}_{\sg}\cdot y'_{0,l})\,,
$$
which is extended by zero for $i\geq 4$. Adding $\mathrm{aux}_{il}+\mathrm{aux}_{li}$ gives exactly the two terms $2R'\cdot \bV'\Gamma-2G_Z\cdot \bV'y_0'$ of \rif{acceleration} in the quadratic form; both summands count on the diagonal. The curvature correction there is $-xr_{\sg}$, since $\snr{\mathrm{v}_i}^2=x$. The remaining terms in lines 163--166 add
$$
\left(T_*-\frac{T}{2}\right)(t_+-t_-)^2+\frac{T}{2}(u_+-u_-)^2-Tx(u_+^2+u_-^2)\,,
$$
as in \rif{largemain}. At this stage the squared norms and the residual radial term still have to be included.

\subsection{The principal block and its common coordinate}\label{appE2} For the $i$-th basis matrix in \rif{basisL} at one endpoint, let $\mathrm{m}_i,\mathrm{t}_i,\mathrm{u}_i$ denote the coefficient vectors, acting on $\boldsymbol{\xi}_{\sg}$, of the radial component of $h_{\sg,i}$ and of the two components of $D_{\sg,i}/s$; see the table in Section \ref{lar4}. In lines 65--69 these are \code{hm[i]}, \code{F[i][0]}, \code{F[i][1]}. For instance, the vector returned by \code{action} on the input $\mathrm{v}$ is
$$
\left(e_{\sg}\cdot N_0\mathrm{v}\,,\ kb_{\sg}\cdot N_0\mathrm{v}\,,\ k\ell\cdot N_0\mathrm{v}\right)\,,
$$
which, by the symmetry of $N_0$, represents the random variable $\mathrm{v}\cdot N_0(kX_{\sg})$. The factor $s$ is retained for $\mathrm{m}_0$ and cancels for $\mathrm{t}_0,\mathrm{u}_0$. For the other columns, the two coefficient vectors stored in \code{rr} are, by \rif{tangential}
$$
\mathbf{r}_1=\left(E_1\,,\ -\frac{\sg as}{\rho_{\sg}}\,,\ 0\right)\,,\qquad \mathbf{r}_2=\left(E_2\,,\ -\frac{\sg sck\, (G_{\sg}\cdot \ell)}{\rho_{\sg}}\,,\ 1\right)\,,
$$
and they give the random variables in \rif{defXi} via $\Xi_i=\mathbf{r}_i\cdot \boldsymbol{\xi}_{\sg}$. For example, for the column with index $2$ we have
$$
\mathrm{t}_2=\frac{P_2\cdot b_{\sg}}{s}\,\mathbf{r}_1+\frac{aP_1\cdot b_{\sg}}{s}\,\mathbf{r}_2\,,\qquad \mathrm{u}_2=\mathbf{r}_1\,,
$$
and this explains the two products in line 68.

In \code{Full::form}, lines 179--189 assemble, for each endpoint and each basis matrix, a $9\times 3$ array $\mathrm{f}_{\sg i}$ of coefficients, in the coordinates \rif{ninecoord}. Its two angular rows relative to that endpoint are $\mathrm{t}_i^{T}$ and $\mathrm{u}_i^{T}$. Only $i=0$ also contributes to $W_0$ and $\mathfrak{z}$: by \rif{W0z}, its last five rows applied to $\boldsymbol{\xi}_{\sg}$ give the coordinates of
$$
\sg X_{\sg}^{\perp}\qquad \mbox{and}\qquad \left(\sg\sqrt{A}\,\xi_{\sg 0},\sqrt{B}\,\xi_{\sg 0}\right)\,.
$$
In particular, the second component of $\mathfrak{z}$ adds the two radial variables. The array \code{h} is the product of \code{H} and $\mathrm{f}_{\sg i}$. For a pair of columns, the program pairs the corresponding rows of $\mathrm{f}_{\sg i}$ and of $\code{H}\mathrm{f}_{\sg' l}$ via the covariance rule above. At the same endpoint, line 191 adds
$$
\mathrm{m}_i\cdot \mathrm{m}_l+x\left(\mathrm{t}_i\cdot \mathrm{t}_l+\mathrm{u}_i\cdot \mathrm{u}_l\right)\,,
$$
which is the full contribution of the squared norm $\EE\snr{h_{\sg}}^2$, after polarization.

The first entry of $\mathrm{m}_i$ equals the contribution of the $i$-th column to $e_{\sg}\cdot \widehat H_{\sg}$. Hence the quantity $-k\sg z^*_{\sg}(\mathrm{m}_i)_1$ stored in \code{drift[i]} is the matrix contribution of the drift term in \rif{largemain}, the one paired with $\lambda_0$. For $i>0$ the off-diagonal entry already occurs twice in the quadratic form, while for $i=0$ line 192 doubles the contribution explicitly. A second instance of the same convention occurs in line 208: both particular solutions share the index zero, so that the cross product of the two columns with $i=l=0$ must be doubled, too.

\subsection{The two transversal blocks}\label{appE3} We write $\mathrm{C}_{\sg 1}:=aP_1$ and $\mathrm{C}_{\sg 2}:=P_2$ at the endpoint $\sg$, and let $\mathrm{l}_{\sg i}:=(\mathrm{C}_{\sg i}\cdot b_{\sg},\mathrm{C}_{\sg i}\cdot \ell)^{T}$. These vectors appear in the program as \code{P} and \code{mix}, respectively. Let $\code{H}_{\sg\sg'}$ be the $2\times 2$ angular submatrix of \code{H} relative to the indicated endpoints. Lines 212--225 give the following entry of the mixed form of Section \ref{lar5}, with the endpoint labels restored on the random variables in \rif{defXi}:
$$
(Q_4)_{\sg i,\sg' l}=x\, \delta_{\sg\sg'}\mathrm{C}_{\sg i}\cdot \mathrm{C}_{\sg' l}+\mathrm{l}_{\sg i}^{T}\code{H}_{\sg\sg'}\mathrm{l}_{\sg' l}+\left(x\mathsf{B}_{\sg\sg'}+\frac{T}{2}\, \sg\sg'\right)\EE[\Xi_{\sg i}\Xi_{\sg' l}]\,,
$$
where $\mathsf{B}_{\sg\sg'}$ is defined in \rif{defBij}. The first term comes from the unprojected norm at one endpoint. The second one survives also across the two endpoints, because the same transversal displacement occurs at both. The third one uses the covariance of the three moving coordinates; in particular, only the last term can depend on $O$. As for the multiplier, the square of the difference in \rif{largemain} contributes $T/2$ on the diagonal and $-T/2$ off the diagonal.

Finally, \code{Fw} stores the matrix $(\mathsf{B}_{\sg\sg'})$ and \code{Om} stores the multiplier of the last expectation. With $\mathrm{J}_s$ denoting the $2\times 2$ matrix with rows $(1,s)$ and $(1,-s)$, lines 131--133 give
$$
\code{Md}=\mathrm{J}_s^{T}\, (\mathsf{B}_{\sg\sg'})\, \mathrm{J}_s+\diag (0,2T)\,,
$$
which is the purely transversal form \rif{largepure}. The verifier uses the same $O$ in the principal and in the mixed block. The choice made in the search only affects the matrix being checked, while the subsequent enclosure uses the original coordinates and all the terms displayed above.

\section{Enclosures and rounding errors}\label{appF}
The search for a good correlation matrix can be carried out at one point of a box, but its output must work at every point of the box. Here we explain how the two C++ programs of the supplement make this distinction, and we prove the bounds on the arithmetic errors that were used in the proof of Proposition \ref{p.6}. In both programs the nine binary numbers returned by the search define an \emph{exact} real matrix $O$. The checker first tests the symmetric matrix with diagonal blocks $\Id$ and off-diagonal blocks $O,O^{T}$, and then uses this same $O$ in the three quadratic forms. None of the eigenvalue estimates or of the intermediate matrices used during the search enters the justification of a successful test.

\subsection{The boxes and their input data}\label{appF1} For bounded exponents, the three angles $\theta,\ab,\ar$ are measured in units of $\pi/2$, and the fourth coordinate interpolates between the two ends of a segment. The initial grid has $16\cdot 8\cdot 8\cdot 4=4096$ boxes. The multiplication by $1967$ modulo $4096$ visits each index once, as $1967$ is odd, and the four coordinates use successive groups of $4,3,3,2$ bits. An unsuccessful test can only be resolved by bisecting one coordinate, in which case \emph{both} the closed children must pass. The stopping rule tests the smallest half-width before splitting; thus all centres and half-widths are dyadic rationals with denominator at most $2^{22}$. If the interpolation variable is $\mathrm{m}+\mathrm{h}t_4$, with $t_4\in [-1,1]$, and $C_a,C_b$ are the values of a coefficient at the two ends, the two numbers
$$
C_a+(C_b-C_a)\mathrm{m}\qquad \mbox{and}\qquad (C_b-C_a)\mathrm{h}
$$
are computed exactly. Indeed, the numerators of the endpoint values over $2^{20}$ have absolute value less than $2^{26}$ and, with denominator $2^{42}$, all the intermediate numerators are smaller than $2^{50}$ in absolute value. The same reasoning applies to $K=K_0+h_0t_4$.

For large exponents, the two charts give $2\cdot 16\cdot 32\cdot 16\cdot 16=2^{18}$ initial boxes per profile. The permutation of the indices uses additions and multiplications by odd integers modulo $2^{18}$, together with operations of the form $\mathrm{j}\mapsto \mathrm{j}\ \mathrm{xor}\ (\mathrm{j}\ \mbox{shifted right by} \ \mathrm{d})$; the latter are inverted one bit at a time, starting from the most significant bit. The low bit of the permuted index selects the chart. Here the minimum half-width must exceed $2^{-41}$ before a split. The radial half-width has the form $13/2^{\mathrm{j}}$, so that $\mathrm{j}\leq 44$ before a split and $\mathrm{j}\leq 45$ afterwards, while the denominators of the angular coordinates are at most $2^{42}$. Consequently, all the midpoints are again exact. The profile coefficients are integers of absolute value less than $2^{30}$, divided by $2^{26}$; differentiation multiplies them by integers of absolute value at most $20$, which still gives exact binary64 numbers.

\subsection{Arithmetic of the Taylor enclosures}\label{appF2} We write $t\in [-1,1]^4$ for the coordinates on a box. As in Section \ref{ver2}, a scalar quantity is represented by
$$
a(t)=a_0+a_1(t)+a_2(t)+r_a(t)\,,\qquad \snr{r_a(t)}\leq R_a\,,
$$
where $a_i$ is homogeneous of degree $i$. We denote by $\mathrm{L}_a,\mathrm{D}_a$ the sums of the absolute values of the coefficients of $a_1,a_2$, and put $\mathrm{T}_a:=\mathrm{D}_a+R_a$ and $\mathrm{N}_a:=\snr{a_0}+\mathrm{L}_a+\mathrm{T}_a$; the latter will be called the mass of the model. The stored coefficients and the radius are interpreted as exact real numbers. In the array \code{p} of \code{jet.h} the fourth variable is the interpolation parameter in \code{verify} and the radial variable in \code{large}; the four linear coefficients have indices $1,2,3,10$, the four squares have indices $4,5,6,11$, and the mixed terms have indices $7,8,9,12,13,14$, in the order $12,23,31,14,24,34$.

We assume IEEE 754 binary64 arithmetic, rounded to nearest, with gradual underflow, no reassociation, no contraction of operations and no excess precision. We use the constants
$$
\mathrm{u}:=2^{-53}\,,\qquad \epsilon:=2^{-43}=1024\mathrm{u}\,,\qquad \mathrm{d}:=2^{-1074}\,,\qquad \mathrm{w}_0:=2^{-800}\,.
$$
For each elementary operation, including the square root, the rounded value of a real number $\mathrm{z}$ has the form $\mathrm{z}(1+\vartheta)+\zeta$, with $\snr{\vartheta}\leq \mathrm{u}$ and $\snr{\zeta}\leq \mathrm{d}$. We retain the absolute error because a coefficient can be arbitrarily close to zero. The executable checks the format and the rounding mode; gradual underflow is also required of the execution environment. Overflow, division by zero and invalid operations invalidate a test.

\emph{Sums and products.} The input guard on the computed mass is $2^{80}$, so that the exact mass is less than $2^{81}$. For the addition of two models, let $\mathrm{W}$ be the sum of the absolute values of the fifteen rounded output coefficients. The error in those coefficients is at most $2\mathrm{u}\mathrm{W}+30\mathrm{d}$, even in the presence of cancellation. The program evaluates the radius
$$
R_a+R_b+\epsilon(R_a+R_b+\mathrm{W})+\mathrm{w}_0\,.
$$
With $\mathrm{M}:=R_a+R_b+\mathrm{W}$, the computed radius is at least
$$
(1-41\mathrm{u})(R_a+R_b+\epsilon\mathrm{M}+\mathrm{w}_0)-2^{-1000}\,.
$$
Indeed, each summand accumulates fewer than forty relative rounding factors, and the absolute errors total less than $2^{-1000}$, even if $\epsilon\mathrm{M}$ underflows. This lower bound exceeds $R_a+R_b+2\mathrm{u}\mathrm{W}+30\mathrm{d}$. Subtraction is addition after an exact change of sign.

For the multiplication, the omitted terms have absolute sum at most
$$
\mathrm{S}:=\snr{a_0}R_b+\snr{b_0}R_a+\mathrm{L}_a\mathrm{T}_b+\mathrm{L}_b\mathrm{T}_a+\mathrm{T}_a\mathrm{T}_b\,,
$$
which is \rif{prodrule}; for example, $\mathrm{L}_a\mathrm{T}_b$ covers the linear part of $a$ multiplied by either the quadratic part or the remainder of $b$. The program computes the radius $\mathrm{S}+\epsilon\mathrm{N}_a\mathrm{N}_b+\mathrm{w}_0$. To see how much of this allowance is needed, we expand the retained coefficients into products. Each of them is a sum of at most four products and, across all the coefficients, the sum of the absolute values of the products is at most $\mathrm{N}_a\mathrm{N}_b$. The total rounding error in these coefficients is thus bounded by $8\mathrm{u}\mathrm{N}_a\mathrm{N}_b+2^{-1000}$. In the nonnegative expression for the radius, each summand, expanded into individual products, accumulates fewer than $64$ rounding factors. Hence the computed radius is at least
$$
(1-65\mathrm{u})(\mathrm{S}+\epsilon\mathrm{N}_a\mathrm{N}_b+\mathrm{w}_0)-2^{-950}\,.
$$
As for the absolute term, an error in a sum of input magnitudes is multiplied by at most one other input mass. The two sums of products, $\mathrm{S}$ and $\epsilon\mathrm{N}_a\mathrm{N}_b$, contain at most $2\cdot 16^2$ expanded products altogether; even allowing $64$ absolute errors per product, each amplified by $2^{83}$, the cost is less than $2^{-950}$. Since $\mathrm{S}\leq \mathrm{N}_a\mathrm{N}_b$, the lower bound for the radius covers the omitted terms and all the errors just estimated.

\emph{Division and inverse square roots.} Let $b=b_0+\ti b$ be the model of a denominator, $\mathrm{E}:=\mathrm{L}_b+\mathrm{D}_b+R_b$, and let $\widehat{\mathrm{E}}$ be the computed sum. The tests require $b_0>2\widehat{\mathrm{E}}$ and $b_0>1/8$ for bounded exponents, or $b_0>1/16$ for large exponents. The sum takes fewer than twenty operations, whence
\eqn{etabound}
$$
\eta:=\frac{\mathrm{E}}{b_0}\leq 0.50000000000001\,.
$$
This proves the positivity of the denominator on the entire box; in particular, it checks the two quantities $\rho_{\sg}$ used to eliminate the constraints on the Hessians. We put $\mathrm{q}:=1/b_0$ and $\mathrm{v}:=1/\sqrt{b_0}$. The routine \code{J::c} encloses each computed constant $\mathrm{w}$ with radius $\epsilon\snr{\mathrm{w}}+\mathrm{w}_0$; this covers the one division for $\mathrm{q}$, and the square root followed by a division for $\mathrm{v}$. In the large-exponent calculation even $\sqrt{A}$ and $\sqrt{B}$ are formed by multiplying the corresponding inverse square roots by $A$ and $B$.

With $\mathrm{z}:=\mathrm{q}\ti b$, the two polynomials and their respective tail bounds are
$$
\mathrm{q}(1-\mathrm{z}+\mathrm{z}^2)\,,\qquad \mathrm{q}\, \frac{\eta^3}{1-\eta}\qquad \mbox{and}\qquad \mathrm{v}\left(1-\frac{\mathrm{z}}{2}+\frac{3\mathrm{z}^2}{8}\right)\,,\qquad \mathrm{v}\, \frac{5\eta^3}{16(1-\eta)}\,.
$$
The latter bound follows from the fact that the absolute values of the coefficients of the binomial series decrease. The polynomials are evaluated using the preceding rules for additions and multiplications. If $R$ is the resulting radius, the final update computes
$$
R+\kappa \mathrm{w}\eta^3+\epsilon R+\mathrm{w}_0\,,\qquad (\kappa,\mathrm{w})=(2.01,\mathrm{q})\quad \mbox{or}\quad (0.63,\mathrm{v})\,,
$$
using the rounded constants and $\widehat{\mathrm{E}}$ in place of $\mathrm{E}$. More precisely, the computed value is bounded from below by
$$
(1-256\mathrm{u})\left((1+\epsilon)R+\kappa \mathrm{w}\eta^3+\mathrm{w}_0\right)-2^{-950}\,.
$$
Indeed, the three copies of the sum for $\widehat{\mathrm{E}}$, the factors in the rounded reciprocals, and the products and the additions in the update use fewer than $128$ rounding factors per expanded term. The absolute errors in $\widehat{\mathrm{E}}$ are multiplied by $\mathrm{q}<16$ before cubing. The argument of the cube has magnitude less than one, so that these errors and those in the calculation of the tail contribute less than $2^{-950}$, even when the computed cube underflows to zero. Now $1/(1-\eta)<2.001$ and $(5/16)/(1-\eta)<0.626$ by \rif{etabound}, and the lower bound suffices for both updates.

\emph{The elementary functions at the centre.} For bounded exponents, the coefficients of the model of $\sqrt{K}-1$ with $K=K_0+h_0t_4$ are
$$
\sqrt{K_0}-1\,,\qquad \frac{h_0}{2\sqrt{K_0}}\,,\qquad -\frac{h_0^2}{8K_0\sqrt{K_0}}\,.
$$
Since $1<K_0-h_0\leq K_0+h_0\leq 8$ and $0<h_0\leq 1/8$, their combined rounding error is less than $10^{-13}$. The third derivative gives the remainder $h_0^3/(16(K_0-h_0)^{5/2})$. Both errors are covered by the computed radius $10^{-12}+0.07h_0^3/(K_0-h_0)^{5/2}$.

The trigonometric routine sums the series of the sine and of the cosine at the centre, through degree $26$. The decimal constant used for $\pi/2$ rounds to its nearest binary64 value. Each term of degree $\mathrm{j}$ contains $\mathrm{j}$ copies of the argument. Counting the rounding of the constant and of its product with the centre for each copy, the divisions and the multiplications in the recurrence, and the final summation, gives fewer than $150$ rounding factors. The absolute error for each series is therefore at most
$$
\left((1+\mathrm{u})^{150}-1\right)e^{1.58}+\frac{1.58^{27}}{27!}+2^{-1000}<9\cdot 10^{-14}\,.
$$
The absolute term covers the underflow in the recurrence, whose successive multipliers have magnitude below one after the first step. For an angular half-width $\mathrm{h}$, in radians, we have $\mathrm{h}<0.1$; the errors in the constant, linear and quadratic coefficients together are therefore below $2\cdot 10^{-13}$. The radius $10^{-12}+0.167\mathrm{h}^3$ also bounds the Taylor remainder $\mathrm{h}^3/6$, including the rounding of $\mathrm{h}$ and of the radius.

\subsection{From entrywise bounds to positive definiteness}\label{appF3} A large-exponent box may be discarded only if one of the three quantities
$$
k-k_{\max}\,,\qquad k_{\min}-k\,,\qquad r^2\sin^2\vartheta-\frac12
$$
is strictly positive throughout the box, where $[k_{\min},k_{\max}]$ is the interval of the profile and $r,\vartheta$ are the coordinates in \rif{chart}. For such a difference, the routine \code{positive} requires the constant term to exceed the computed sum of the remaining absolute coefficients and of the radius, multiplied by $1+\epsilon$ and increased by $\mathrm{w}_0$; the same estimate for nonnegative sums used above justifies this comparison. A box touching the boundary cannot be discarded on the basis of an equality.

For each matrix entry we replace $t_i^2$ by $1/2$ and add half the absolute value of its coefficient to the radius. With $P$ denoting the resulting multiaffine matrix and $R_{il}$ the symmetric entrywise error bounds, inequality \rif{vertexrule} holds, and its right-hand side is the convex combination of its values at the sixteen vertices $\mathrm{s}\in \{-1,1\}^4$ with weights $\prod_{i=1}^{4}(1+\mathrm{s}_it_i)/2$. This is the reason why a finite vertex test works. It remains to bound the error in that test. The computed mass of every entry is less than $1000$, so that its exact mass is less than $1001$. Each vertex entry, including the row correction on the diagonal, involves at most seven such masses; the two half-contributions of a square use its coefficient only once in this count. Fewer than $45$ roundings occur along any summand, so that the absolute error is bounded by
$$
46\mathrm{u}\cdot 7\cdot 1001+2^{-1000}<4\cdot 10^{-11}\,.
$$
Finally, the routine \code{chol} subtracts $5\cdot 10^{-8}$ on the diagonal, requires positive pivots, and checks that the input entries have magnitude below $1000$ and that the computed triangular entries have magnitude below $50$. Let $\mathsf{L}$ be the computed triangular matrix. Each entry calculation subtracts at most six products of magnitude at most $2500$, with intermediate sums of magnitude below $16001$. The crucial estimate concerns the residual: if $\mathrm{v}$ is the last partial sum for an off-diagonal entry, then
$$
\snr{\mathsf{L}_{il}\mathsf{L}_{ll}-\mathrm{v}}\leq \mathrm{u}\snr{\mathrm{v}}+50\mathrm{d}\,.
$$
Thus even a tiny pivot causes no loss here. On the diagonal, $\snr{\mathsf{L}_{ii}^2-\mathrm{v}}\leq 3\mathrm{u}\snr{\mathrm{v}}+101\mathrm{d}$ by the bound for the square root. Including the initial shift, the entrywise error of the factorization is less than
$$
\mathrm{u}\left(6\cdot 2500+7\cdot 16001+3\cdot 16001+1001\right)+2^{-1000}<4\cdot 10^{-11}\,.
$$
For the exact matrix $C$ at a vertex, or for the constant matrix associated with $O$, whose order is at most seven, this proves
$$
\nr{C-5\cdot 10^{-8}\, \Id-\mathsf{L}\mathsf{L}^{T}}_{\rm op}\leq 7\cdot 8\cdot 10^{-11}<5\cdot 10^{-8}\,.
$$
Hence $C$ is positive definite. This last argument only depends on the computed entries and on the residual, and it requires no estimate of the condition number.

\subsection{Rational checks of the individual enclosures}\label{appF4} Since the two calculations of Section \ref{ver3} and of Appendix \ref{appH} use the same Taylor arithmetic, we also checked the intermediate operations on a collection of specified boxes. This is useful, for instance, when cancellation makes one of the computed coefficients much smaller than the operands. Each input number is regarded as its exact dyadic value. Suppose that the program returns the coefficients $b_{\mathrm{j}}$ and the radius $\mathrm{S}$, and that an independent calculation in rational arithmetic gives the coefficients $a_{\mathrm{j}}$ and the radius $R$ for the same operation on the same operands. The test is
$$
\mathrm{S}\geq R+\sum_{\mathrm{j}=0}^{14}\snr{a_{\mathrm{j}}-b_{\mathrm{j}}}\,,
$$
and it suffices because every retained monomial has modulus at most one. In a product, the rational calculation forms all the pairs of monomials and sends the products of degree above two to the remainder. Square roots are bracketed on the mesh $2^{-160}\mathbb{Z}$ by squaring the endpoints. For the trigonometric terms we use Machin's identity for $\pi/2$, the alternating series of the two arctangents, and the Taylor polynomials of degree $48$ at the origin.

The tests in \code{extra/shadow/} cover $24$ boxes for bounded exponents and $14$ boxes for large exponents. The explicit example of Appendix \ref{appG} uses a second correlation on one of the first $24$ boxes. Including this example, there were $252\,183$ local checks and $25\,584$ scalar comparisons with the stored matrix data, and all passed. These checks concern the indicated examples; the general bounds used for the full subdivision are those proved above.

\section{The verification record}\label{appG}
The following table gives the results of re-running the two matrix programs of the supplement. The counts agree with the supplied reference records. The depth counts the subdivisions, starting from zero on each initial box.
\begin{center}
\small\resizebox{.80\linewidth}{!}{%
\begin{tabular}{@{}lrrrr@{}}\toprule
Range & Tests & Accepted & Excluded & Depth \\ \midrule
lx & 2614930 & 1309513 & 0 & 21 \\
l0 & 2985904 & 1495000 & 0 & 22 \\
l1 & 1279070 & 641583 & 0 & 19 \\
l2 & 1147650 & 575873 & 0 & 19 \\
l3 & 851134 & 427615 & 0 & 17 \\
a & 543684 & 273890 & 0 & 13 \\
b & 411980 & 208038 & 0 & 11 \\
c & 763976 & 384036 & 0 & 29 \\
d & 1332242 & 668169 & 0 & 13 \\
e & 1082246 & 543171 & 0 & 11 \\
f & 2969246 & 1486671 & 0 & 14 \\
g & 4792486 & 2398291 & 0 & 15 \\
Large 0 & 820496 & 340500 & 200820 & 7 \\
Large 1 & 727990 & 282237 & 212830 & 9 \\
Large 2 & 5446440 & 2653415 & 200877 & 26 \\
\bottomrule\end{tabular}}
\end{center}
\subsection{Reading the table}\label{appG1} For $\mathrm{J}$ initial boxes, $\mathrm{A}$ accepted leaves and $\mathrm{X}$ exclusions, the number of tests is $2(\mathrm{A}+\mathrm{X})-\mathrm{J}$: each split increases the number of leaves by one and the number of tested boxes by two. The depth column gives the maximum \emph{total} depth of an accepted box. A depth of $29$ on segment \code{c} is compatible with dyadic denominators at most $2^{22}$, since Appendix \ref{appF1} bounds the number of halvings in each individual coordinate. These are checks on the record; the proof of coverage uses the enumeration, the individual tests and the two-child recursion.

\subsection{Reproducing the calculation}\label{appG2} From the root of the companion archive, run the following commands with Python assertions enabled.
\begin{verbatim}
    cd source
    sha256sum -c SHA256SUMS
    OMP_NUM_THREADS=9 sh verify.sh
\end{verbatim}
The script first uses SymPy for the calculation of Section \ref{gau8}. It then compiles the two programs and runs all the fifteen inputs. The run tabulated above used x86-64, GCC 14.2.0, Python 3.12.16 and SymPy 1.14.0. The build scripts use C++17, OpenMP, optimization at level three and native targeting, with \code{-ffp-contract=off} and \code{-fno-fast-math}. The assumptions of Appendix \ref{appF2} are essential. On another machine the search can suggest different matrices and require a different subdivision; the success criteria are full coverage and no unresolved boxes. A run of the large program over a subset of the roots can return successfully with \code{PARTIAL}; the supplied log check requires \code{PASS} and the full root count.

\subsection{Checks on the algebra}\label{appG3} The supplement preserves the supplied source and its reference logs separately from the new run, and the latter re-executes the original matrix verifiers. The additional programs in \code{extra/} use integer arithmetic for Appendix \ref{appA} and for the Bernstein calculation of Section \ref{ver1}, and separate enclosures for the five scalar tests on the two charts.

As a check on the passage from a second variation to matrix entries, we also differentiated the original comparison functions at sample configurations. The tests compare all the entries of the $13\times 13$ matrix of the complete quadratic form, in the seven, four and two variables of the three blocks, including the blocks that should vanish. The largest discrepancy $\snr{\mathrm{a}-\mathrm{b}}/(1+\snr{\mathrm{b}})$ from the independently calculated reference $\mathrm{b}$ was below $6.1\cdot 10^{-15}$ on $60$ configurations in the bounded range, and below $1.2\cdot 10^{-14}$ on $720$ configurations for large exponents. An additional $48$ sample evaluations checked the bounded-range Taylor enclosures directly. These finite samples can detect errors in the implementation; the exhaustive sign argument rests on the enclosures of Appendix \ref{appF}.

Two further tests avoid a tolerance in these comparisons. On the bounded intervals, \code{checks/exact\_six.cpp} differentiates the original expression \rif{quotient} in dimension six, using rational arithmetic. We prescribe first, second and third derivatives satisfying the equation and its first derivatives at the two points, and impose stationarity. The $120$ tests compare the full second variation with the sum in \rif{split}, including the terms with distinct transversal indices. This calculation tests the algebra on jets; no existence assertion for solutions realizing the prescribed data is required. On the large-exponent charts, \code{checks/large\_exact.cpp} differentiates the original profile \rif{distance}, with the spatial separation varying along a straight line. The operations are carried out in three prime fields, with nonzero divisors checked before inversion. The $1800$ configurations include both charts and opposite gradients. All the $1800\cdot 13^2=304\,200$ entries agreed in the corresponding fields. Such equalities at finitely many points are useful checks on a formula; they do not establish an identity or an inequality on a continuum.

\subsection{An example at a prescribed correlation}\label{appG4} For a concrete example take segment \code{c}, which interpolates between $K=3$ and $K=4$. Let $\mathrm{v}:=K-3$ and measure the three angles in units of $\pi/2$. Consider the closed box
$$
\left(\frac{2\theta}{\pi},\frac{2\ab}{\pi},\frac{2\ar}{\pi},\mathrm{v}\right)\in \left[0,\frac{1}{64}\right]^2\times\left[\frac{32}{64},\frac{33}{64}\right]\times\left[\frac{63}{64},1\right]\,.
$$
It meets the face $s=0$ and includes the exponent $p=5$. Throughout this box we can take
$$
O=\frac{1}{256}
\begin{pmatrix}
7&-9&-107\\
-11&255&0\\
-107&-11&-2
\end{pmatrix}\,.
$$
This matrix is not symmetric, so that interchanging the two gradient directions would require its transpose. In the supplement, \code{extra/vertices/worked.cpp} uses this matrix directly. It exports the lower triangles of the three matrix models, with their radii, as hexadecimal floating-point numbers; these are exact dyadic rationals. For each entry one can therefore replace the four squares, form the diagonal correction and evaluate all the sixteen vertices in rational arithmetic. We subtract $\Id/1000$ from each resulting matrix and from the covariance matrix; the $49$ matrices left after this subtraction have positive pivots under exact symmetric elimination. The script \code{extra/vertices/check.py} performs this test using the saved data in \code{fresh/examples/worked.txt}. It also checks $38$ other boxes, using the smaller shift $49\cdot 10^{-9}$. These examples illustrate the last stage of the proof; their enclosures use the same Taylor arithmetic of the exhaustive run.

\section{A second verification of the matrix inequalities}\label{appH}
After the Taylor enclosures have been computed, all the decisions on the positivity of the matrices can be justified by integer inequalities. Here we describe a second exhaustive calculation, starting from the same input coefficients. The routines proposing a correlation, forming the Taylor enclosures and excluding the exterior boxes are shared with the first calculation, while the enumeration, the recursion and the matrix tests are replaced. In particular, this calculation does not use the triangular factorization of Appendix \ref{appF3}. The distinction matters, since an error in the common enclosures could affect both calculations; this is the reason for the third, independent calculation of Appendix \ref{appJ}.

\subsection{Integer lower bounds}\label{appH1} We set $\mathrm{S}:=2^{40}$, $\Lambda:=2\mathrm{S}$ and $\epsilon_*:=2^{-25}$, and use the map $\mathrm{q}(\mathrm{t}):=\textnormal{trunc}\,(\mathrm{S}\mathrm{t})$, which rounds towards zero. The inputs are finite binary64 numbers with $\snr{\mathrm{t}}<1024$, and this is checked before the conversion; then the multiplication by $\mathrm{S}$ is exact and $\snr{\mathrm{q}(\mathrm{t})-\mathrm{S}\mathrm{t}}<1$. For one entry, we write the Taylor enclosure in the form
$$
\sum_{l=0}^{14}a_l\mathrm{m}_l(t)+\mathrm{e}(t)\,,\qquad \snr{\mathrm{e}(t)}\leq R\,,\qquad t\in [-1,1]^4\,,
$$
where the $\mathrm{m}_l$ are the monomials of degrees zero, one and two, in the order of Appendix \ref{appF2}, and we denote by $\mathcal{D}$ the set of the four indices of the squares. Every monomial has modulus at most one. At the scale $\mathrm{S}$, replacing the coefficients by $\mathrm{q}_l:=\mathrm{q}(a_l)$ and the radius by $\mathrm{q}(R)$ therefore costs at most $16$ units, including the rounding of the radius; we require $R\geq 0$. At the doubled scale $\Lambda$, the following centre and error at a vertex $\mathrm{v}\in \{-1,1\}^4$ are integers:
$$
\mathrm{P}(\mathrm{v}):=2\sum_{l\notin \mathcal D}\mathrm{q}_l\mathrm{m}_l(\mathrm{v})+\sum_{l\in \mathcal{D}}\mathrm{q}_l\,,\qquad \mathrm{E}:=2\left(\mathrm{q}(R)+16\right)+\sum_{l\in \mathcal{D}}\snr{\mathrm{q}_l}\,.
$$
Indeed, the square of each coordinate has been replaced by $1/2$. We form the lower triangles and reflect them, subtracting from the diagonal the sum of the errors $\mathrm{E}_{il}$ in each row. As in \rif{vertexrule}, the resulting multiaffine matrix is a lower bound in the sense of quadratic forms, and it is a convex combination of the sixteen vertex matrices. For the covariance matrix, the off-diagonal blocks are $2\mathrm{q}(O)$ and its transpose, entry by entry; each row has three such entries, each with error less than two, and its diagonal is therefore taken equal to $\Lambda-6$. Before testing any of these integer matrices we subtract $\Lambda\epsilon_*\Id$.

\subsection{Elimination}\label{appH2} Suppose that at some stage we have an integer matrix
$$
\begin{pmatrix}\mathrm{a}&\mathrm{b}^{T}\\ \mathrm{b}&\mathrm{C}\end{pmatrix}\,,\qquad \mathrm{a}>0\,,\qquad \mathrm{C}\in \mathbb{Z}^{\mathrm{r}\times \mathrm{r}}\,.
$$
For $i\geq l$ we propose an integer $\mathrm{q}_{il}$ close to $\mathrm{b}_i\mathrm{b}_l/\mathrm{a}$, and require
$$
\snr{\mathrm{q}_{il}}<2^{54}\,,\qquad \snr{\mathrm{b}_i\mathrm{b}_l-\mathrm{a}\mathrm{q}_{il}}\leq 2\mathrm{a}\,.
$$
The second inequality is checked in signed integer arithmetic; floating-point division is only used to propose the integer. We reflect the lower triangle of $\mathrm{Q}:=(\mathrm{q}_{il})$ and continue with $\mathrm{C}-\mathrm{Q}-2\mathrm{r}\Id$. Indeed, each entry of $\mathrm{Q}-\mathrm{b}\otimes \mathrm{b}/\mathrm{a}$ has modulus at most two, so that its operator norm is at most $2\mathrm{r}$, and consequently
$$
\mathrm{C}-\mathrm{Q}-2\mathrm{r}\Id\preceq \mathrm{C}-\frac{\mathrm{b}\otimes \mathrm{b}}{\mathrm{a}}\,.
$$
Starting from the last positive pivot, backward induction and the Schur complement criterion prove the positive definiteness of the shifted matrix. A failed guard cannot certify a matrix: the enclosing box must then be subdivided, or the calculation must stop without success.

The size checks also exclude integer overflow. The integers $\mathrm{q}_l$ and $\mathrm{q}(R)$ have modulus less than $2^{50}$. Each error $\mathrm{E}$ is bounded by $6\cdot 2^{50}+32$, and each vertex entry before the correction by $30\cdot 2^{50}$. There are at most seven entries in a row, so that the initial corrected entries, including the shift, have modulus less than $2^{57}$. At most six updates, each of size at most $2^{54}+12$, keep the entries below $2^{58}$ in modulus, and they fit in signed 64-bit integers. The two products in the residual are formed in signed 128-bit arithmetic before the subtraction, and their difference has modulus less than $2^{117}$.

\subsection{Enumeration and coverage}\label{appH3} The new driver reads the grid indices directly in mixed radix, using $(16,8,8,4)$ for bounded exponents and $(2,16,32,16,16)$ for large exponents, the first digit in the latter case selecting the chart. Division with remainder gives a bijection with the initial boxes. We use the same exact dyadic bisection of Appendix \ref{appF1}. On every worker the program checks that rounding is to nearest, and that neither subnormal inputs nor subnormal outputs are flushed to zero.

Let $\mathrm{D}$ be equal to $30$ or $44$ in the two cases, respectively. At depth $\mathrm{d}$, each accepted or excluded box returns the integer $2^{\mathrm{D}-\mathrm{d}}$. At an internal node both children are visited, and their sum is required to equal $2^{\mathrm{D}-\mathrm{d}}$. The total returned by each root must therefore be $2^{\mathrm{D}}$. We check this again by summing the depth histograms, this time keeping the accepted and the excluded leaves separate; the largest total per input is $2^{18}2^{44}=2^{62}$. These equalities check the accounting. Coverage itself follows because the two closed children have union equal to the parent, and the rejection of a whole box requires a strict exterior inequality.

The following table records the second calculation. Here the depth is the greatest depth of \emph{any} leaf, including the excluded boxes.
\begin{center}
\small
\begin{tabular*}{.92\linewidth}{@{}l@{\extracolsep{\fill}}rrrr@{}}
\toprule
Range & Tests & Accepted & Excluded & Depth \\ \midrule
lx & 2614930 & 1309513 & 0 & 21 \\
l0 & 2985900 & 1494998 & 0 & 22 \\
l1 & 1279070 & 641583 & 0 & 19 \\
l2 & 1147650 & 575873 & 0 & 19 \\
l3 & 851134 & 427615 & 0 & 17 \\
a & 543684 & 273890 & 0 & 13 \\
b & 411980 & 208038 & 0 & 11 \\
c & 763976 & 384036 & 0 & 29 \\
d & 1332240 & 668168 & 0 & 13 \\
e & 1082246 & 543171 & 0 & 11 \\
f & 2969246 & 1486671 & 0 & 14 \\
g & 4792482 & 2398289 & 0 & 15 \\
Large 0 & 820496 & 340500 & 200820 & 7 \\
Large 1 & 727988 & 282236 & 212830 & 9 \\
Large 2 & 5445960 & 2653175 & 200877 & 26 \\
\bottomrule
\end{tabular*}
\end{center}
Altogether, $27\,768\,982$ tests on $835\,584$ roots gave $13\,687\,756$ certified and $614\,527$ excluded leaves. No box remained unresolved. The two calculations use different sufficient conditions for positivity, so that the subdivision need not agree with the one of Appendix \ref{appG}; for instance, on segment \code{d} one fewer split is needed here, accounting for two fewer tests and one fewer leaf. To repeat this calculation, run the following command from the top directory of the supplement.
\begin{verbatim}
    OMP_NUM_THREADS=9 sh cross/run.sh "$PWD/source"
\end{verbatim}
The script uses the supplied C++ code up to the end of the single-box test, replacing the inclusion of \code{interval.h} by \code{integer.h}; it then includes \code{driver.h}. The archived records are in \code{second/}, and a fresh run writes to \code{cross/reports/}.

\section{An exponent from the original margins}\label{appI}
The soft argument in the proof of Proposition \ref{p.7} can be made quantitative using only the margins left by the proof of Proposition \ref{p.6}. In this appendix we show that it allows for the choice
$$
\delta=10^{-100}\,.
$$
All the perturbations considered here are in exact real arithmetic: the two exhaustive runs of Section \ref{ver3} and of Appendix \ref{appH} use $\fa=1$ and never have to distinguish $1+10^{-100}$ from $1$ in binary64. The small size of the gain reflects the use of very rough bounds in the estimates below; a much better value is obtained in Appendix \ref{appJ} by a direct verification. We use the correlations already found for $\fa=1$.

We fix a point of one of the prescribed parameter sets and an accepted box containing it, and we keep the corresponding correlation $O$ fixed. In the coordinates used for the verification, each of the three quadratic forms is bounded from below by $2^{-25}$ on its unit sphere; indeed, the residual estimate of Appendix \ref{appF3} leaves a margin of $5\cdot 10^{-8}-7\cdot 8\cdot 10^{-11}>2^{-25}$. Appendix \ref{appF2} also gives a separate lower bound for the denominators: at each division by $\rho_{\sg}$ the constant term exceeds $1/16$, and the remaining terms together have modulus at most $0.50000000000001$ times that constant, see \rif{etabound}. Thus
$$
\rho_{\sg}\geq \frac{1-0.50000000000001}{16}>0.03\,.
$$
These bounds hold for $\fa=1$. As in the proof of Proposition \ref{p.7}, in the bounded range we replace $\gamma$ by $\fa/K$, and on the two charts for large exponents we replace $F$ by $\fa F$ in \rif{distance}; in particular, $K$, the covariances and the change of the spatial coordinates remain fixed.

For a real unit vector $\lambda$ of coefficients, including the homogenizing coordinate when present, we denote by $Q(\lambda,\fa)$ any of the three forms in the appropriate range, with the particular solution and the basis recomputed at $\fa$. We claim that $\fa \mapsto Q(\lambda,\fa)$ extends holomorphically to a neighbourhood of the closed disc of the complex plane centred at $1$ with radius $10^{-12}$, and that
\eqn{holobound}
$$
\snr{Q(\lambda,\fa)}\leq 10^{70}\qquad \mbox{whenever}\quad \snr{\fa-1}\leq 10^{-12}\,.
$$
Only the regular expressions for the entries are continued in $\fa$. In particular, a scalar product is extended bilinearly, so that a square $\snr{\mathrm{v}}^2$ becomes $\mathrm{v}\cdot \mathrm{v}$, whose modulus is at most the squared Euclidean norm of the complex vector. The expectations are finite contractions with the fixed covariance. For an expression which is homogeneous of degree two in the random coordinates, it is sufficient to bound its modulus when the concatenated vector $\boldsymbol{\xi}$ of these coordinates has norm one, and then multiply by seven: indeed, $\EE\snr{\boldsymbol{\xi}}^2\leq 7$, since there are two triples with unit covariance and at most one common transversal coordinate. All the estimates before taking expectations will be made for $\snr{\boldsymbol{\xi}}=1$.

\subsection{The two denominators}\label{appI1} In the bounded range, the six coefficients of each summand of \rif{profile} have modulus at most $64$ throughout the interpolation intervals. Each of the nine scaled derivatives in \rif{nine} has modulus less than $10^6$. For instance, in the notation of \rif{cidi}, for $0\leq i\leq 4$ we have
$$
\snr{c_i},\snr{d_i}\leq 192\,,\qquad \snr{c_i'}\leq 384\,,\qquad \snr{d_i'}\leq 128\,,\qquad \snr{c_i''}\leq 896\,,\qquad \snr{d_i''}\leq 128\,,
$$
and substitution in \rif{nine2} gives the bound, by summing at most five terms for each derivative. Thus each of the quantities $v_{\nu},v_{\sg},q_{\sg},\varpi_{\sg}$ in \rif{grads}-\rif{vsigma} is bounded by $10^7$. Here $\snr{G_{\nu}}\leq 2\cdot 10^6+10^7$, while $a_{\sg}$, and hence $\rho_{\sg}$, are independent of $\fa$.

On the large-exponent charts, the data of Appendix \ref{appB2} give $1/2<A,B<3$, $1/2<\tau<1$ and $\snr{\pp_i}\leq 16$. In particular, $\snr{a},\snr{b}\leq 2$ and $\snr{\hat c},\snr{\hat s}\leq 1$ in \rif{factors}. Both $R$ and $y$ in \rif{Zuvw} have norm at most one. The identities $Aa^2+\hat c^{\,2}=Bb^2+\hat s^{\,2}=1$ show that $\bP,\bC,\bL$ have operator norm at most one. Each first or second partial derivative of $\Psi$ is bounded by $20\cdot 20\cdot 16<10^4$. The expressions of $g'$ and $c^2x^2g''$ in Section \ref{lar6} give
$$
\snr{T},\snr{T_*}\leq 1+16(14+4\cdot 2^2+6\cdot 3\cdot 2^4)<10^6\,.
$$
Before the perturbation, this yields
$$
\snr{d_0}\leq 21000\,,\qquad \snr{d^*},\snr{\Gamma}\leq 40000\,,\qquad \snr{G_Z}\leq 10^5\,.
$$
Since $\snr{\mathfrak{g}_{\sg}}\leq 1$, formula \rif{derivatives} bounds $A^*_{\sg},G_{\sg},z,z^*_{\sg}$ by $10^7$, even after the multiplication by $\fa$; the last bound uses the regular expression of $z^*_{\sg}$. By \rif{constrained} we obtain
$$
\snr{\rho_{\sg}(\fa)-\rho_{\sg}(1)}\leq 10^7\snr{\fa-1}\leq 10^{-5}\,.
$$
In both ranges, the only possible poles in the variable $\fa$ are the zeros of $\rho_{\sg}$, and the above estimates rule them out. Throughout the disc we have
\eqn{discbounds}
$$
\left|\frac{1}{\rho_{\sg}}\right|\leq 100\,,\qquad \snr{a_{\sg}},\snr{z}\leq 10^8\,,\qquad \snr{P_i}\leq 10^{11}\,,\qquad \snr{N_0}\leq 10^{21}\,,
$$
where $P_1,P_2,N_0$ are those in \rif{basis}; for instance, \rif{basis} gives $\snr{N_0}\leq 2\cdot 10^8\cdot 100+10^{16}\cdot 100^2$ in the Euclidean norm.

\subsection{The quadratic forms}\label{appI2} In the bounded case, by \rif{param} and \rif{discbounds} we have $\snr{H_{\sg}}\leq 10^{23}$, and $\snr{X_{\sg}}\leq 3$. The identity in \rif{P1b} deals with the only column lacking a factor $s$, and gives $\snr{D_{\sg}}\leq 10^{25}$, including at $s=0$ by continuity. Moreover, $\snr{Z'}\leq 6$, so that $\snr{\delta_x},\snr{\delta_h},\snr{\delta_j}\leq 10^{26}$ in \rif{deltas}. In the mixed block, $\snr{Y_{\sg}}\leq 2\cdot 10^{11}$ and the entries of $xM$ are bounded by $10^8$. For example, the six terms in the last line of \rif{LF} together are bounded by $9\cdot 10^6\cdot 10^{52}$. Substituting these bounds in \rif{boundedmain}-\rif{boundedmixed}, and using the expression of $\cG$ in \rif{defcG}, bounds all the three forms by $10^{65}$.

For large exponents, \rif{tangential} gives $\snr{E_i}\leq 10^{11}$ and hence $\snr{\Xi_i}\leq 10^{12}$ in \rif{defXi}. The four columns of the table in Section \ref{lar4}, and the two mixed columns of Section \ref{lar5}, give, after summation
$$
\snr{h_{\sg}}\,,\ \left|\frac{D_{\sg}}{s}\right|\leq 10^{25}\,.
$$
Indeed, each sum is bounded by $2\cdot 10^{21}+(5\cdot 10^{11}+100)10^{12}$. The coefficient of $\xi_{\sg 0}$ in $h_{\sg}$ has the same bound, as it is seen by taking this coordinate equal to one and all the others equal to zero. Moreover, $\snr{W_0},\snr{\mathfrak{z}}\leq 10$ in \rif{W0z}, so that $\snr{\bV'}\leq 2\cdot 10^{25}$ and $\snr{S},\snr{J}\leq 10^{26}$ in \rif{defgs}. It follows from \rif{path} and \rif{qder} that
$$
\snr{R'},\snr{y_0'},\snr{y'},\snr{q'}\leq 10^{27}\,,\qquad \snr{\mathrm{d}_i},\snr{\mathrm{a}_i}\leq 10^{28}\,.
$$
The right-hand side of \rif{acceleration}, computed with the perturbed velocities and multiplied by $\fa$, is then bounded by $10^{63}$; for example, the sum involving the second derivatives $f_{il}$ contributes at most $2\cdot 4\cdot 10^4\cdot 10^{56}$. Formula \rif{largemain} now gives the claimed bound for both the principal and the mixed form, including the factor seven for the expectations. In the purely transversal case we use \rif{largepure} directly, since $D_{\sg}/s$ need not be bounded there. In \rif{defBij} it is $d_0,\eta_{\sg},r_{\sg}$ that acquire the factor $\fa$, while $\alpha_{\sg}$ and $1-T$ remain fixed; hence $\snr{\mathsf{B}_{\sg\sg'}}\leq 10^9$. This proves \rif{holobound}.

\subsection{Conclusion}\label{appI3} With $\lambda$ fixed, we write $Q(\lambda,\fa)=\sum_{l\geq 0}\mathrm{b}_l(\fa-1)^l$. By \rif{holobound}, Cauchy's inequalities on the circle of radius $10^{-12}$ give $\snr{\mathrm{b}_l}\leq 10^{70}10^{12l}$. Hence, for $\delta=10^{-100}$ we have
$$
\snr{Q(\lambda,1+\delta)-Q(\lambda,1)}\leq 10^{70}\, \frac{\delta}{10^{-12}-\delta}<2\cdot 10^{-18}<2^{-25}\,.
$$
The denominators remain positive for this real perturbation. Moreover, $1+\delta<K$ on the bounded interval and $\tau>(1+\delta)k^2$ on the two charts. Thus every original witness $O$ works for this same $\delta$, in every dimension, and Proposition \ref{p.7} holds with $\delta=10^{-100}$. Together with the estimate \rif{betagap} near $p=2$, this allows to take $c_0=10^{-100}$ in \rif{sigp}, without using the verification of the next appendix.

\section{Direct verification at a larger exponent}\label{appJ}
The loss in Appendix \ref{appI} comes largely from bounding the variation of every entry by the same constant, and it can be avoided. Here we choose the exponent \emph{before} computing the second variation, and we ask for the four matrix inequalities at this one value. In the notation of Section \ref{hom1}, we set
$$
\fa_*:=1+2^{-30}\,,\qquad \gamma_*:=\frac{\fa_*}{K}\,.
$$
Both $1$ and $\fa_*$ are represented exactly in binary64. We use the profiles of Appendix \ref{appB} throughout. On the bounded interval $K\geq 1457520/2^{20}>\fa_*$. On the large-exponent charts every $\tau$ exceeds $1/2$, whereas $\fa_*(371196/2^{20})^2<1/2$. These are the strict inequalities needed for the maximum argument of Lemma \ref{l.8}, including at the outer endpoints of the computational intervals.
\begin{proposition}\label{p.9}
Let $K\geq 139/100$. In the coordinates of Sections \ref{bousec} and \ref{larsec}, with the changes described in the proof of Proposition \ref{p.7} for $\fa=\fa_*$, at every point of the prescribed parameter sets it holds that $\rho_{\pm}>0$, and there is a single matrix $O$ for which the covariance matrix in \trif{positive}, the main form $Q_7$, the mixed form $Q_4$ and the purely transversal matrix $(M_2$ or $Q_2)$ are all larger than $2^{-27}\, \Id$, in the sense of quadratic forms. Consequently, for every $p\geq 239/100$ and $N\geq 3$, every $p$-harmonic function $U$ in $\erN$ such that $[DU]_{0,\gamma_*;\erN}<\infty$ is affine.
\end{proposition}
The rest of this appendix is devoted to the verification of Proposition \ref{p.9}; the last assertion then follows from Proposition \ref{p.3}, as in the proofs of Propositions \ref{p.4} and \ref{p.5}. We first spell out which parts of the earlier calculations enter it. From the centre of a box, the original program proposes nine numbers, the entries of $O$, using the exponent $1/K$. We may throw away everything else it computes; in particular, we do not use any bound on its objective function, nor any assertion of optimality. With these nine numbers fixed, a separate program builds the three forms at $\gamma_*$ and checks them on the entire box; it also checks the covariance matrix and all the denominators. The separation between the two calculations is explicit in the files \code{proposal.cpp} and \code{cover.cpp} in the directory \code{independent/} of the supplement: they are compiled as separate translation units, and only the former includes the original geometry and search headers.

\subsection{The two second variations}\label{appJ1} \emph{Bounded exponents.} The file \code{bounded.hpp} evaluates the nine scaled derivatives in \rif{nine2} by descending powers of $x$; for instance, the update for $\tE$ at step $i$, before the final multiplication by $2\al$, adds $id_i-2(i-1)\pt_iy$ to $x$ times the preceding value. With $\pi_1:=P_1\cdot d$ and $\pi_2:=P_2\cdot d$, in the basis $\{m,d,\ell\}$ the particular solution in \rif{basis} is evaluated as
$$
N_0=\frac{1}{\rho}
\begin{pmatrix}
0&z_m&0\\
z_m&z_d+\pi_1z_m+\pi_2z_{\ell}&z_{\ell}\\
0&z_{\ell}&0
\end{pmatrix}\,,\qquad z=2\gamma_*\nu-G_{\nu}\,,
$$
where $z_m,z_d,z_{\ell}$ are the coordinates of $z$. Indeed, $a=\rho(d-\pi_1m-\pi_2\ell)$, so that the middle entry follows at once from $N_0a=z$. This is one of the two places where the exponent enters, the other one being the last term of $\cG$ in \rif{defcG}.

The array \code{ang} is indexed by the seven coordinates in \rif{sevencoord}. For each such basis vector, let $\Delta_i$ be the triple $(\delta_x,\delta_h,\delta_j)$ from \rif{deltas}. The contribution of the ordinary Hessian of $F$ to the entry $(i,l)$ is
$$
x\, \Delta_i^{T}
\begin{pmatrix}\tD&\tE&\tG\\ \tE&\tF&\tH\\ \tG&\tH&\tI\end{pmatrix}\Delta_l\,.
$$
The curvature, mixed and distance terms of \rif{L0}-\rif{defcG} are then added to the appropriate blocks; for example, the last three rows and columns receive, in addition to the previous expression
$$
-xv_{\nu}P_{\nu}-\nu\otimes G_{\nu}-G_{\nu}\otimes \nu+2\gamma_*(2\nu\otimes \nu-\Id)\,.
$$
For each of the four Hessian columns on each side, the rows of \code{row} give the coefficients of the corresponding random triple in the seven velocities. The separation rows only occur for the particular column, and they are the rows of $\sg B_{\sg}$. Pairing rows on the same side gives ordinary scalar products; across the two sides the pairing is $\mathrm{v}_+\cdot O\mathrm{v}_-$. The two particular columns share the index zero, so that their mutual pairing is counted twice in the entry $(0,0)$. The trace and the drift terms of \rif{boundedmain} are added separately. The mixed block uses just the first four rows and columns of the angular form, with the additional transversal terms of Section \ref{bou5}.

\emph{Large exponents.} The file \code{large.hpp} first evaluates the partial derivatives of $\Psi$ by triangular sums in the variables $2y_i^2-1$, and multiplies the derivatives of both orders by $\fa_*$. With $\ti f_i,\ti f_{il}$ denoting the resulting values, the replacements in the formulae of Section \ref{lar2} include
$$
\ti d_0=-\fa_*-2\sum_{i}\ti f_iy_i^2\qquad \mbox{and}\qquad (q')^2\mapsto \fa_*(q')^2\,,
$$
the second one coming from differentiating $-\fa_*\log q$ twice before setting $q=1$. All the quantities depending on the first derivatives, in particular the two constraints \rif{constrained} and their null spaces, are then formed anew, while $T$ and $T_*$ are left unchanged. The array \code{kernel} acts on the nine coordinates in \rif{ninecoord}. For each coordinate it computes $R',y_0',y',q',\mathrm{d}_i,\mathrm{a}_i$ via \rif{path}, \rif{qder} and the formulae preceding \rif{acceleration}. For two such columns, labelled by $\mathrm{v}$ and $\mathrm{w}$, the first part of the symmetric bilinear form is
$$
\fa_*q'_{\mathrm{v}}q'_{\mathrm{w}}+4\sum_{i}\ti f_i\mathrm{d}_{i,\mathrm{v}}\mathrm{d}_{i,\mathrm{w}}+\sum_{i,l}\ti f_{il}\mathrm{a}_{i,\mathrm{v}}\mathrm{a}_{l,\mathrm{w}}+2\ti d_0\left(R'_{\mathrm{v}}\cdot R'_{\mathrm{w}}+y'_{\mathrm{v}}\cdot y'_{\mathrm{w}}\right)\,.
$$
For an angular column $\mathrm{v}$ at the endpoint $\sg$ we add
$$
\eta_{\sg}D_{\sg,\mathrm{v}}\cdot R'_{\mathrm{w}}+(z\cdot D_{\sg,\mathrm{v}})(\mathfrak{g}_{\sg}\cdot y'_{0,\mathrm{w}})
$$
in both orders, including twice on the diagonal; here $z$ and $\eta_{\sg}$ already contain the factor $\fa_*$. This accounts for the two terms with $\bV'$ in \rif{acceleration}. The diagonal correction is $-xr_{\sg}$ on the two angular coordinates of that endpoint, and the last line of \rif{largemain} completes the array.

The arrays \code{radial}, \code{theta} and \code{height} give the coefficients of $e_{\sg}\cdot h_{\sg}$, $t_{\sg}$ and $u_{\sg}$ on the four columns of the table in Section \ref{lar4}. Thus the norm term pairs the first rows with weight one and the other two with weight $x$. The coefficient of $\xi_{\sg 0}$ in the first row is $e_{\sg}\cdot \widehat H_{\sg}$, and this gives the radial drift in \rif{largemain}. For the mixed form, the factor multiplying the covariance of two transversal coefficients $\Xi_i,\Xi_l$ at the endpoints $\sg,\sg'$ is $x\mathsf{B}_{\sg\sg'}+\sg\sg'T/2$, as in Appendix \ref{appE3}. The purely transversal matrix is obtained from \rif{largepure}. All the apparent divisions by $s$ and $k$ have already been removed by \rif{tangential} and by the two charts.

\subsection{Bounds for the new implementation}\label{appJ2} We give the error bounds for \code{model.hpp}, since its enclosures differ from those of Appendix \ref{appF}. A model consists of the constant, the four linear coefficients, the four pure squares, the six mixed products in lexicographic order, and an absolute error radius; the four variables range over $[-1,1]$. We assume binary64 arithmetic rounded to nearest, with gradual underflow and correctly rounded square root, and we disallow contraction, reassociation and excess precision. We write
$$
\mathrm{u}:=2^{-53}\,,\quad \mathrm{d}:=2^{-1074}\,,\quad \mathrm{P}:=2^{-44}\,,\quad \mathrm{T}_0:=2^{-500}\,,\quad \mathrm{l}_j:=(1-\mathrm{u})^j\,,\quad \mathrm{h}_j:=(1+\mathrm{u})^j\,,
$$
where $\mathrm{P}$ denotes a rounding allowance. An elementary operation with exact value $\mathrm{v}$ has stored value $\mathrm{v}(1+\vartheta)+\zeta$, with $\snr{\vartheta}\leq \mathrm{u}$ and $\snr{\zeta}\leq \mathrm{d}$; in additions and subtractions we can use $\zeta=0$, since a subnormal sum of two binary64 operands is exact. A nonfinite result, overflow, an invalid operation or a division by zero cannot lead to a successful sign test. The rational inequalities used below can be checked by \code{independent/budget.py}.

\emph{Initial data.} We use the grids of Appendix \ref{appH3}. All cuts bisect one coordinate, and a further cut is forbidden if the smallest half-width is at most $2^{-22}$ in the bounded range, or $2^{-41}$ on the two charts. Thus the bounded coordinates have at most $22$ fractional bits. The integers defining their interpolated data have modulus less than $2^{26}$; even after taking differences, multiplying by the interpolation variable and adding the left endpoint, at most $27+22+1$ significant bits suffice. The radial half-widths $13/2^j$ on the charts have $j\leq 45$, and every other coordinate there has at most $41$ fractional bits. The large-exponent profile data have integer numerators of modulus less than $2^{30}$, and the integer factors in their first and second derivatives are at most $20$. All these operations on the input data are exact.

For an angular coordinate $\mathrm{c}+\mathrm{h}t$, in units of $\pi/2$ and with $t\in [-1,1]$, we put $\mathrm{a}:=\pi\mathrm{c}/2$ and $\mathrm{b}:=\pi\mathrm{h}/2$, so that $\snr{\mathrm{a}}<1.58$ and $0<\mathrm{b}<0.1$. We evaluate the sine and the cosine of $\mathrm{a}$ by their polynomials of degrees $25$ and $24$, in nested form; for example, the sine starts with $\mathrm{s}=1$ and uses $\mathrm{s}\leftarrow 1-\mathrm{a}^2\mathrm{s}/[(2j)(2j+1)]$ for $j=12,\ldots,1$, followed by a multiplication by $\mathrm{a}$. The stored value of $\pi/2$ differs from the true one by less than $\mathrm{u}$, as it is seen from the alternating series for $8\arctan(1/5)-2\arctan(1/239)$. In an expanded term there are at most $50$ rounding factors for the angle, $12$ for the squaring, $36$ for the nested operations and one for the last multiplication. The sum of the absolute values of the terms is less than $\exp(1.58)<5$. The absolute rounding errors can be amplified by at most $2^{20}$, since each of the twelve successive multipliers has modulus less than two. Hence the error at the centre, for either function, is bounded by
$$
5(\mathrm{h}_{120}-1)+\frac{1.58^{25}}{25!}+2^{-950}<8\cdot 10^{-14}\,.
$$
The coefficients of the model of the sine are $\sin \mathrm{a}$, $\mathrm{b}\cos \mathrm{a}$, $-\mathrm{b}^2\sin \mathrm{a}/2$, with the corresponding differentiated coefficients for the cosine. The sum of their errors is below $2\cdot 10^{-13}$, since the two extra weights sum up to at most $0.105$ and use at most eight further roundings per term. A common radius is computed as $2^{-41}+0.168\,\mathrm{b}^3$; indeed, $\mathrm{l}_{16}2^{-41}>2\cdot 10^{-13}$ and $\mathrm{l}_{16}\, 0.168>1/6$, allowing also for the rounding of $\mathrm{b}$ and of the decimal coefficient.

For $K=\mathrm{c}+\mathrm{h}t$, the coefficients of the model of $\sqrt{K}-1$ are
$$
\sqrt{\mathrm{c}}-1\,,\qquad \frac{\mathrm{h}}{2\sqrt{\mathrm{c}}}\,,\qquad -\frac{\mathrm{h}^2}{8\mathrm{c}\sqrt{\mathrm{c}}}\,.
$$
Here $1<\mathrm{c}-\mathrm{h}$, $\mathrm{c}+\mathrm{h}\leq 8$ and $0<\mathrm{h}\leq 1/8$. The sum of the magnitudes before the subtraction is below five, and ten rounding factors per term cover the square root, the products, the divisions and the subtraction; their total error is at most $5(\mathrm{l}_{10}^{-1}-1)<\mathrm{l}_{16}2^{-43}$. The third derivative gives the tail $\mathrm{h}^3/[16(\mathrm{c}-\mathrm{h})^{5/2}]$. The computed radius $2^{-43}+0.064\, \mathrm{h}^3/(\mathrm{c}-\mathrm{h})^{5/2}$ suffices, since $\mathrm{l}_{16}\, 0.064>1/16$ and $\mathrm{h}\geq 2^{-42}$.

\emph{Polynomial arithmetic.} In additions and subtractions the two radii are added; in the multiplication by a scalar, its absolute value multiplies the radius. If $\mathrm{w}$ is the maximum of the absolute values of the sixteen rounded entries so obtained, the preliminary radius is increased by $\mathrm{P}\mathrm{w}+\mathrm{T}_0$. The total local error of the entries is at most $32\mathrm{u}\mathrm{w}+32\mathrm{d}$, as it is seen by expressing the rounding error in terms of the stored value. The final three roundings are covered, since $\mathrm{l}_3\mathrm{P}>32\mathrm{u}+1-\mathrm{l}_3$ and $\mathrm{l}_3\mathrm{T}_0>36\mathrm{d}$.

For the product of two models $a,b$ we use the notation $\mathrm{L}_a,\mathrm{T}_a$ of Section \ref{ver2}, with $\mathrm{T}_a$ including the error radius $R_a$, and denote by $\mathrm{m}:=\snr{a_0}+\mathrm{L}_a+\mathrm{T}_a$ and $\mathrm{n}:=\snr{b_0}+\mathrm{L}_b+\mathrm{T}_b$ the exact masses. Their computed values must be less than $2^{110}$; at most six additions lie on any path, so that $\mathrm{m},\mathrm{n}<2^{111}$. The discarded part is bounded by the quantity $\mathrm{S}$ in \rif{prodrule}, and $\mathrm{S}\leq \mathrm{m}\mathrm{n}$. There are $45$ retained products, each followed by at most two additions, and the sum of their absolute values is at most $\mathrm{m}\mathrm{n}$; their total rounding error is thus bounded by $(\mathrm{h}_3-1)\mathrm{m}\mathrm{n}+90\mathrm{d}$. The program evaluates $\mathrm{S}+\mathrm{P}\mathrm{m}\mathrm{n}+\mathrm{T}_0$, using the rounded sums. Along any expanded term there are fewer than $20$ operations, allowing six in each mass, two multiplications and four additions. Only the absolute error in $\mathrm{P}\mathrm{m}$ can be amplified by a full mass $\mathrm{n}$. A lower bound for the computed radius is consequently
$$
\mathrm{l}_{20}(\mathrm{S}+\mathrm{P}\mathrm{m}\mathrm{n}+\mathrm{T}_0)-(2^{113}+32)\mathrm{d}\,.
$$
Since $\mathrm{l}_{20}(1+\mathrm{P})>\mathrm{h}_3$ and $\mathrm{l}_{20}\mathrm{T}_0>(2^{113}+128)\mathrm{d}$, this covers both the discarded part and the errors in the retained coefficients.

\emph{Division and inverse square root.} We write a denominator as $b=b_0(1+\mathrm{e})$ and set $\eta:=(\mathrm{L}_b+\mathrm{T}_b)/b_0$. We require $2^{-5}<b_0<2^{110}$, and twice the computed spread $\mathrm{L}_b+\mathrm{T}_b$ to be less than $b_0$. The latter sum has at most five additions along a path, whence $\eta<1/(2\mathrm{l}_5)<0.50000000000001=:\eta_*$. For $\mathrm{f}:=1/b_0$, and for $\mathrm{g}:=\mathrm{f}$ or $\mathrm{g}:=1/\sqrt{b_0}$, the rounded centres $\widehat{\mathrm{f}},\widehat{\mathrm{g}}$ with radii $\mathrm{P}\snr{\widehat{\mathrm{f}}}+\mathrm{T}_0$ and $\mathrm{P}\snr{\widehat{\mathrm{g}}}+\mathrm{T}_0$ enclose the exact constants; this follows from $\mathrm{l}_2\mathrm{P}>\mathrm{l}_2^{-1}-1$. Ordinary model operations now enclose
$$
\mathrm{g}\left[1+\mathrm{e}(\mathrm{A}\mathrm{e}-\mathrm{B})\right]\,,\qquad (\mathrm{A},\mathrm{B})=(1,1)\quad \mbox{or}\quad \left(\frac38,\frac12\right)\,,
$$
using $\mathrm{e}=\mathrm{f}(b-b_0)$. If $R$ is the resulting radius, it is replaced by the computed value of
$$
(1+\mathrm{P})R+\kappa \widehat{\mathrm{g}}\, \mathrm{t}^3+\mathrm{T}_0\,,\qquad \kappa=2.02\quad \mbox{or}\quad 0.64\,,
$$
where $\mathrm{t}$ is the product of $\widehat{\mathrm{f}}$ and of the computed spread, so that $\mathrm{l}_7\eta-\mathrm{d}\leq \mathrm{t}<1$. A lower bound for the new radius is
$$
\mathrm{l}_{40}\left[(1+\mathrm{P})R+\kappa \mathrm{g}\eta^3+\mathrm{T}_0\right]-2048\mathrm{d}\,.
$$
Indeed, the three factors $\mathrm{t}$ account for at most $21$ roundings, the computation of $\mathrm{g}$ and the decimal constant for three, and the remaining products and sums for at most six. As $\mathrm{g}\leq 32$ and $\mathrm{t}<1$, the absolute errors in the factors of the cube cost less than $1024\mathrm{d}$ altogether. Finally, $\mathrm{l}_{40}(1+\mathrm{P})>1$, $\mathrm{l}_{40}\mathrm{T}_0>2048\mathrm{d}$ and
$$
\mathrm{l}_{40}\, 2.02>\frac{1}{1-\eta_*}\,,\qquad \mathrm{l}_{40}\, 0.64>\frac{5}{16(1-\eta_*)}\,.
$$
This proves both the tail bounds of Section \ref{ver2}. In particular, the two divisions by $\rho_{\sg}$ certify that the denominators are positive on every accepted box.

\subsection{Signs and coverage}\label{appJ3} The integer argument of Appendix \ref{appH} applies with three changes: the shift is $2^{-27}$, the elimination starts at the last index, and the bound on each residual is $4\mathrm{a}$ at a positive pivot $\mathrm{a}$; accordingly, we subtract $4\mathrm{r}\Id$ from the remaining block of order $\mathrm{r}$. The same Schur complement argument proves the assertion. The integer scale is still $2^{41}$. The bound for an update is now $2^{54}+24$, so that the entries remain below $2^{58}$ in modulus, and the signed $128$-bit residuals still fit. This step is implemented in \code{sign.hpp}.

Only the large-exponent calculation can discard exterior boxes. Writing $k_-,k_+$ for the endpoints of the interval of the profile, it requires a strictly positive lower bound for one of
$$
k-k_+\,,\qquad k_--k\,,\qquad (r\sin\vartheta)^2-\frac12\,.
$$
For a model with constant $a_0$ and computed spread $\mathrm{w}$ we require $a_0>(1+\mathrm{P})\mathrm{w}+\mathrm{T}_0$, with the right-hand side evaluated in binary64; this is sufficient by $\mathrm{l}_7(1+\mathrm{P})>1$ and $\mathrm{l}_2\mathrm{T}_0>2\mathrm{d}$. In particular, touching a boundary never suffices for an exclusion.

For $\mathrm{N}$ initial boxes, the program visits the residue classes $359\, i$ modulo $\mathrm{N}$, $0\leq i<\mathrm{N}$, and reads their mixed radix digits as in Appendix \ref{appH3}. Since $\mathrm{N}$ is a power of two and $359$ is odd, every root occurs once. The depth limits $\mathrm{D}$ are $36$ and $44$. A terminal box at depth $j$ returns $2^{\mathrm{D}-j}$; at each split the two returned masses must be equal and add up to the mass of the parent. A failed test at the depth or width limit terminates the calculation unsuccessfully. Finally, if $\mathrm{A}_j,\mathrm{E}_j$ count the accepted and the excluded leaves at depth $j$, the program checks both the identities
$$
\sum_{j}(\mathrm{A}_j+\mathrm{E}_j)2^{\mathrm{D}-j}=\mathrm{N}2^{\mathrm{D}}\,,\qquad \#\{\mbox{tests}\}=2\sum_{j}(\mathrm{A}_j+\mathrm{E}_j)-\mathrm{N}\,.
$$
The first identity is also checked for each root by the recursion; the second one counts the vertices of a forest of full binary trees. All the counts fit in $64$ bits, since $\mathrm{N}2^{\mathrm{D}+1}\leq 2^{63}$. The results are in the following table, whose last column includes both kinds of leaves.
\begin{center}
\small
\begin{tabular*}{.92\linewidth}{@{}l@{\extracolsep{\fill}}rrrr@{}}
\toprule
Range & Tests & Accepted & Excluded & Depth \\ \midrule
lx & 2436000 & 1220048 & 0 & 21 \\
l0 & 2774794 & 1389445 & 0 & 22 \\
l1 & 1078312 & 541204 & 0 & 18 \\
l2 & 935090 & 469593 & 0 & 19 \\
l3 & 707412 & 355754 & 0 & 17 \\
a & 442896 & 223496 & 0 & 13 \\
b & 334636 & 169366 & 0 & 11 \\
c & 642968 & 323532 & 0 & 29 \\
d & 819778 & 411937 & 0 & 13 \\
e & 645518 & 324807 & 0 & 11 \\
f & 1435898 & 719997 & 0 & 13 \\
g & 2086184 & 1045140 & 0 & 15 \\
Large 0 & 589956 & 236590 & 189460 & 7 \\
Large 1 & 581668 & 215084 & 206822 & 9 \\
Large 2 & 5074144 & 2472385 & 195759 & 26 \\
\bottomrule
\end{tabular*}
\end{center}
The calculation used $20\,585\,254$ tests on $835\,584$ roots. It proved the signs on $10\,118\,378$ leaves and excluded $592\,041$ exterior leaves. No box remained unresolved. By induction on the trees, the signs hold on the prescribed closed sets, and this proves Proposition \ref{p.9}.

\subsection{Consequence for the exponent}\label{appJ4} We apply the argument of Lemma \ref{l.8} to the function $\Phi$ with exponent $\gamma_*$ from the outset. Its maximum point satisfies the corresponding stationarity conditions, and the strictly positive second variation just proved gives the contradiction at that point. Proposition \ref{p.1} then gives \rif{apriori} at an exponent larger than $\gamma_*$, hence also at $\gamma_*$. For $2<p\leq 239/100$ the Gaussian argument gives $(p-1)\beta(p-2)-1\geq 173\cdot 10^{-6}(p-2)$, see \rif{betagap}. Therefore the two arguments allow for
$$
(p-1)\sigma-1=\min\left\{\frac{173}{10^{6}}\,(p-2)\,,\ 2^{-30}\right\}
$$
in the whole range $p>2$, and, in particular, $c_0=2^{-30}$ is admissible in \rif{sigp}. Note that this argument uses no estimate on how an optimizing correlation moves as the exponent varies.

\subsection{Reproduction and additional checks}\label{appJ5} Run the following commands from the top directory of the supplement.
\begin{verbatim}
    OMP_NUM_THREADS=9 sh independent/run.sh "$PWD/source"
    python3 check-third.py independent/out
\end{verbatim}
The program requires the arithmetic specified in Appendix \ref{appJ2}. A run must finish with exit status zero for all the fifteen inputs. The command \code{python3 check-third.py}, with no argument, checks the stored depth histograms in \code{third/} against the table above. The histograms record the coverage; to verify the signs one has to execute the program.

Several shorter calculations help to distinguish errors in the differentiation from errors in the numerical enclosures. At $\fa=1$ we compared the two implementations on $60\,000$ configurations in the bounded range and on $14\,400$ configurations for large exponents, including the limiting faces; the discrepancy in every entry, divided by one plus the absolute value of the original entry, was below $3\cdot 10^{-14}$. At $\fa_*$, the direct differentiation tests of Appendix \ref{appG3} used $120$ rational configurations in six dimensions, and $304\,200$ comparisons of individual entries over three prime fields; the latter check algebraic identities only. Finally, the rational calculation of Appendix \ref{appF4} was adapted to the new model operations. It verified $156\,531$ local error bounds on the $38$ example boxes, including a second calculation with the explicit correlation of Appendix \ref{appG4} for $p=5$; all the $39$ sets of vertex tests passed. These checks are reproduced by \code{sh independent/checks.sh "\$PWD"}.

\subsection{A second way to check the Hermite polynomials}\label{appJ6} There is a short alternative to expanding the numerator in Appendix \ref{appA}. In the notation of Section \ref{gau7}, we write $\mathrm{B}:=\mu+\delta$, $\mathrm{V}_*:=\mu+V_k(k-2)$ and $\mathrm{e}:=\tx a-k$. Completing the square first in $W_k$ and then in $m_k$, the loss in the quadratic minimum of Section \ref{gau7}, for $P_k=a$ and $Z_k=k$, is
$$
\frac{\mathrm{e}^2}{4\mathrm{B}}+\frac{(\tb k+2\delta\mathrm{e}/\mathrm{B})^2}{4(D_k-4\delta^2/\mathrm{B})}\,.
$$
The program \code{independent/hermite/grid.py} evaluates this expression in rational arithmetic. We set $\mathrm{H}:=1/t$ in the second case of Section \ref{gau8} and $\mathrm{H}:=1$ in the first one, and we multiply $Q_k(a)-k/1000$ by
$$
(\tx+1)^2(2\mathrm{V}_*)\mathrm{J}\,,\qquad \mathrm{J}:=\frac{2(\tx+1)^2\Delta_k}{\tx}=2\tx(2\tx+1)+(\tx^2+4\tx+2)\rho k\,.
$$
In the second case, at $k=2$ we also multiply by $\mathrm{H}^4$, and initially omit the summand $\mathfrak{g}$ in $a$. The resulting polynomial has degrees at most $4$ and $2$ in $j$ and $z$, and at most $18$ in $\mathrm{H}$ ($20$ in the exceptional case). Indeed, $(\tx+1)^2$, $2\mathrm{V}_*$ and $\mathrm{J}$ have degrees in $\mathrm{H}$ at most $4$, $2$ and $6$, respectively, $\lambda F=\tx^2+4\tx+2$ and $F/(4\Delta_k)=(\tx^2+4\tx+2)/\mathrm{J}$, while the factor $2\mathrm{V}_*$ absorbs the denominator $\mathrm{H}^2$ of $C_k$. Consecutive integer samples, beginning at $j=z=0$ and $\mathrm{H}=1$, therefore determine the polynomial by forward differences. In the second case the coefficients below degree four in $\mathrm{H}$ vanish; we divide by $\mathrm{H}^4$ and translate $\mathrm{H}=3+\mathrm{w}$, where $\mathrm{w}>0$. At $k=2$ we now restore $\mathfrak{g}$, by replacing $z$ by $z+\mathfrak{g}$ and using $\mathfrak{g}^2=1-\mathfrak{g}$. This gives the same seven counts of positive coefficients of Appendix \ref{appA}, with a strictly positive constant term in every family. Here the constant refers to the variable $\mathrm{w}$: indeed, $\mathrm{H}=3+\mathrm{w}$ gives $\mathrm{w}=3/\tau$ in terms of the variable $\tau$ of Section \ref{gau8}, so that the order of the coefficients in this variable is reversed. This explains why the last column of the table in Appendix \ref{appA} need not vanish.


\begin{thebibliography}{99}

\bibitem{ART} D. J. Ara\'ujo, G. Ricarte, E. V. Teixeira, \emph{Geometric gradient estimates for solutions to degenerate elliptic equations}, Calc. Var. Partial Differential Equations \textbf{53} (2015), 605--625.

\bibitem{ATU1} D. J. Ara\'ujo, E. V. Teixeira, J. M. Urbano, \emph{A proof of the $C^{p'}$-regularity conjecture in the plane}, Adv. Math. \textbf{316} (2017), 541--553. Corrected version: arXiv:1901.03827.

\bibitem{ATU2} D. J. Ara\'ujo, E. V. Teixeira, J. M. Urbano, \emph{Towards the $C^{p'}$-regularity conjecture in higher dimensions}, Int. Math. Res. Not. IMRN \textbf{2018} (2018), 6481--6495.

\bibitem{AZ} D. J. Ara\'ujo, L. Zhang, \emph{Optimal $C^{1,\alpha}$ estimates for a class of elliptic quasilinear equations}, Commun. Contemp. Math. \textbf{22} (2020), no. 5; arXiv:1507.06898.

\bibitem{AKM} B. Avelin, T. Kuusi, G. Mingione, \emph{Nonlinear Calder\'on-Zygmund theory in the limiting case}, Arch. Ration. Mech. Anal. \textbf{227} (2018), 663--714.

\bibitem{BK} A. Baernstein II, L. V. Kovalev, \emph{On H\"older regularity for elliptic equations of non-divergence type in the plane}, Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{4} (2005), 295--317.

\bibitem{BBDS} A. Kh. Balci, L. Behn, L. Diening, J. Storn, \emph{Examples of $p$-harmonic maps}, preprint (2025), arXiv:2502.12059.

\bibitem{BDW} A. Kh. Balci, L. Diening, M. Weimar, \emph{Higher order Calder\'on-Zygmund estimates for the $p$-Laplace equation}, J. Differential Equations \textbf{268} (2020), 590--635.

\bibitem{Bo} V. I. Bogachev, \emph{Gaussian measures}, Math. Surveys Monogr. \textbf{62}, Amer. Math. Soc., Providence, RI, 1998.

\bibitem{BCDKS} D. Breit, A. Cianchi, L. Diening, T. Kuusi, S. Schwarzacher, \emph{Pointwise Calder\'on-Zygmund gradient estimates for the $p$-Laplace system}, J. Math. Pures Appl. \textbf{114} (2018), 146--190.

\bibitem{CM1} A. Cianchi, V. G. Maz'ya, \emph{Global Lipschitz regularity for a class of quasilinear elliptic equations}, Comm. Partial Differential Equations \textbf{36} (2011), 100--133.

\bibitem{CM3} A. Cianchi, V. G. Maz'ya, \emph{Second-order two-sided estimates in nonlinear elliptic problems}, Arch. Ration. Mech. Anal. \textbf{229} (2018), 569--599.

\bibitem{dS} G. da Silva, \emph{A new proof of the $C^{p'}$-conjecture in the plane via a priori estimates}, J. Differential Equations \textbf{460} (2026), 114058.

\bibitem{DKM} C. De Filippis, T. Kuusi, G. Mingione, \emph{Nonlinear Calder\'on-Zygmund theorems}, preprint (2026), arXiv:2612.00590.

\bibitem{DiB} E. DiBenedetto, \emph{$C^{1+\alpha}$ local regularity of weak solutions of degenerate elliptic equations}, Nonlinear Anal. \textbf{7} (1983), 827--850.

\bibitem{DKS} L. Diening, P. Kaplick\'y, S. Schwarzacher, \emph{BMO estimates for the $p$-Laplacian}, Nonlinear Anal. \textbf{75} (2012), 637--650.

\bibitem{DPZZ} H. Dong, F. Peng, Y. R.-Y. Zhang, Y. Zhou, \emph{Hessian estimates for equations involving $p$-Laplacian via a fundamental inequality}, Adv. Math. \textbf{370} (2020), 107212.

\bibitem{DuM2} F. Duzaar, G. Mingione, \emph{Gradient estimates via non-linear potentials}, Amer. J. Math. \textbf{133} (2011), 1093--1149.

\bibitem{Ev} L. C. Evans, \emph{A new proof of local $C^{1,\alpha}$ regularity for solutions of certain degenerate elliptic p.d.e.}, J. Differential Equations \textbf{45} (1982), 356--373.

\bibitem{GT} D. Gilbarg, N. S. Trudinger, \emph{Elliptic partial differential equations of second order}, Reprint of the 1998 edition, Classics in Mathematics, Springer, Berlin, 2001.

\bibitem{GS} J. G\'omez-Serrano, \emph{Computer-assisted proofs in PDE: a survey}, SeMA J. \textbf{76} (2019), 459--484.

\bibitem{GuMo} U. Guarnotta, S. Mosconi, \emph{A general notion of uniform ellipticity and the regularity of the stress field for elliptic equations in divergence form}, Anal. PDE \textbf{16} (2023), 1955--1988.

\bibitem{Iw} T. Iwaniec, \emph{Projections onto gradient fields and $L^p$-estimates for degenerate elliptic operators}, Studia Math. \textbf{75} (1983), 293--312.

\bibitem{IM} T. Iwaniec, J. J. Manfredi, \emph{Regularity of $p$-harmonic functions on the plane}, Rev. Mat. Iberoamericana \textbf{5} (1989), 1--19.

\bibitem{KS} E. Kauranen, J. Siltakoski, \emph{Entire $p$-harmonic functions with an isolated critical point and failure of $C^1$-regularity of the natural gradient}, preprint (2026), arXiv:2609.29122.

\bibitem{Kru} S. N. Kruzhkov, \emph{Nonlinear parabolic equations with two independent variables}, Trudy Moskov. Mat. Ob\v{s}\v{c}. \textbf{16} (1967), 329--346 (Russian).

\bibitem{KM3} T. Kuusi, G. Mingione, \emph{A nonlinear Stein theorem}, Calc. Var. Partial Differential Equations \textbf{51} (2014), 45--86.

\bibitem{KM4} T. Kuusi, G. Mingione, \emph{Guide to nonlinear potential estimates}, Bull. Math. Sci. \textbf{4} (2014), 1--82.

\bibitem{KM5} T. Kuusi, G. Mingione, \emph{Vectorial nonlinear potential theory}, J. Eur. Math. Soc. (JEMS) \textbf{20} (2018), 929--1004.

\bibitem{LL} S.-C. Lee, T. Lee, \emph{The $C^{p'}$-regularity conjecture near $p=2$}, preprint (2026), arXiv:2609.09966.

\bibitem{LLYZ} S.-C. Lee, Y. Lian, H. Yun, K. Zhang, \emph{Time derivative estimates for parabolic $p$-Laplace equations and applications to optimal regularity}, preprint (2025), arXiv:2503.04384.

\bibitem{Le3} J. L. Lewis, \emph{Regularity of the derivatives of solutions to certain degenerate elliptic equations}, Indiana Univ. Math. J. \textbf{32} (1983), 849--858.

\bibitem{Lie} G. M. Lieberman, \emph{The natural generalization of the natural conditions of Ladyzhenskaya and Ural'tseva for elliptic equations}, Comm. Partial Differential Equations \textbf{16} (1991), 311--361.

\bibitem{LiLi} E. Lindgren, P. Lindqvist, \emph{Regularity of the $p$-Poisson equation in the plane}, J. Anal. Math. \textbf{132} (2017), 217--228.

\bibitem{Lin} P. Lindqvist, \emph{Notes on the stationary $p$-Laplace equation}, SpringerBriefs in Mathematics, Springer, Cham, 2019.

\bibitem{LR} T. Lindvall, L. C. G. Rogers, \emph{Coupling of multidimensional diffusions by reflection}, Ann. Probab. \textbf{14} (1986), 860--872.

\bibitem{LP} H. Luiro, M. Parviainen, \emph{Regularity for nonlinear stochastic games}, Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire \textbf{35} (2018), 1435--1456.

\bibitem{MWZ1} D. Ma, P. Wang, H. Zhu, \emph{The $C^{p'}$-regularity conjecture at large exponents}, preprint (2026), arXiv:2612.05326.

\bibitem{MWZ2} D. Ma, P. Wang, H. Zhu, \emph{The $C^{p'}$-regularity conjecture and the strict H\"older exponent gap}, preprint (2026), arXiv:2612.14421.

\bibitem{Ma1} J. J. Manfredi, \emph{Regularity for minima of functionals with $p$-growth}, J. Differential Equations \textbf{76} (1988), 203--212.

\bibitem{MSTU} J. J. Manfredi, A. Sobral, E. V. Teixeira, J. M. Urbano, \emph{Higher-order estimates for $p$-harmonic functions in the plane}, preprint (2026), arXiv:2611.24842.

\bibitem{MW} J. J. Manfredi, A. Weitsman, \emph{On the Fatou theorem for $p$-harmonic functions}, Comm. Partial Differential Equations \textbf{13} (1988), 651--668.

\bibitem{MRS} C. Mercuri, G. Riey, B. Sciunzi, \emph{A regularity result for the $p$-Laplacian near uniform ellipticity}, SIAM J. Math. Anal. \textbf{48} (2016), 2059--2075.

\bibitem{Oh1} J. Oh, \emph{The $C^{p'}$-regularity conjecture under axial symmetry}, preprint (2026), arXiv:2612.09332.

\bibitem{Oh2} J. Oh, \emph{Sharp regularity of $p$-harmonic functions near $p=2$}, preprint (2026), arXiv:2612.13058.

\bibitem{PRS} E. A. Pimentel, G. C. Rampasso, M. S. Santos, \emph{Improved regularity for the $p$-Poisson equation}, Nonlinearity \textbf{33} (2020), 3050--3061.

\bibitem{Sar} S. Sarsa, \emph{Note on an elementary inequality and its application to the regularity of $p$-harmonic functions}, Ann. Fenn. Math. \textbf{47} (2022), 139--153.

\bibitem{STU} A. Sobral, E. V. Teixeira, J. M. Urbano, \emph{Qualitative-to-quantitative regularity for degenerate equations}, preprint (2026), arXiv:2610.13137.

\bibitem{Te2} E. V. Teixeira, \emph{Regularity for quasilinear equations on degenerate singular sets}, Math. Ann. \textbf{358} (2014), 241--256.

\bibitem{Te3} E. V. Teixeira, \emph{On the critical point regularity for degenerate diffusive equations}, Arch. Ration. Mech. Anal. \textbf{244} (2022), 293--316.

\bibitem{To2} P. Tolksdorf, \emph{Regularity for a more general class of quasilinear elliptic equations}, J. Differential Equations \textbf{51} (1984), 126--150.

\bibitem{Uh} K. Uhlenbeck, \emph{Regularity for a class of non-linear elliptic systems}, Acta Math. \textbf{138} (1977), 219--240.

\bibitem{Ur} N. N. Ural'tseva, \emph{Degenerate quasilinear elliptic systems}, Zap. Nau\v{c}n. Sem. Leningrad. Otdel. Mat. Inst. Steklov. (LOMI) \textbf{7} (1968), 184--222 (Russian).

\end{thebibliography}
\end{document}